\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,bm,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Mean Curvature Flow Never Fattens Compactly Separating 2-Spheres or Generic Orientable Surfaces in Bounded-Geometry 3-Manifolds},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\allowdisplaybreaks

\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\Sec}{Sec}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\genus}{genus}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\cl}{cl}

\newcommand{\bR}{\mathbb{R}}
\newcommand{\bN}{\mathbb{N}}
\newcommand{\bZ}{\mathbb{Z}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\reg}{\mathrm{reg}}
\newcommand{\sing}{\mathrm{sing}}
\newcommand{\loc}{\mathrm{loc}}

\newcommand{\mon}{\mathrm{mon}}
\newcommand{\cut}{\mathrm{cut}}

\newcommand{\gen}{\mathrm{gen}}
\newcommand{\ngsub}{\mathrm{ng}}
\newcommand{\Eucl}{\mathrm{Eucl}}

\newcommand{\conv}{\mathrm{conv}}

\newcommand{\sm}{\mathrm{sm}}

\newcommand{\dt}{\partial_t}
\newcommand{\dtamb}{\partial_t^{\mathrm{amb}}}
\newcommand{\Boxg}{\Box_g}
\newcommand{\Boxgs}{\Box_g^*}
\newcommand{\rloc}{r_{\mathrm{loc}}}

\newcommand{\Thhat}{\widehat{\Theta}}
\newcommand{\Thtil}{\widetilde{\Theta}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Non-Fattening and Generic Regularity in Curved 3-Manifolds]{Mean Curvature Flow Never Fattens Compactly Separating 2-Spheres or Generic Orientable Surfaces in Bounded-Geometry 3-Manifolds}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25627322}{December 25, 2026, 11:10 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GNBQQ.BSWVH}{mathpreprints.org/GNBQQ.BSWVH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Building on the curved multiplicity-one, compactness, local-scale, and tangent-flow-uniqueness framework established in the companion paper~\cite{CompI}, we prove global non-fattening well-posedness, curved Huisken genericity, almost-regularity of innermost and outermost flows, and equality of the fattening and discrepancy times for compactly separating closed surfaces evolving by mean curvature flow in any connected complete smooth Riemannian three-manifold $(N^3, g)$ of bounded geometry (Theorems~1.1--1.3 below). Specifically: (i)~for every smoothly embedded two-sphere bounding a compact smooth domain in $(N^3, g)$, the level-set flow on $[0, \infty)$ is non-fattening, coincides with the innermost and outermost flows $\cM^\pm$, is bounded almost-regular on every finite $[0, T)$, is the unique bounded almost-regular flow starting from $\Sigma$, and has only multiplicity-one round spherical or round cylindrical finite-time singularities; (ii)~for every smooth nested one-parameter normal foliation of compactly separating closed orientable surfaces in $(N^3, g)$, all but at most countably many slices have non-fattening, uniquely determined bounded almost-regular flows on $[0, \infty)$ with only multiplicity-one spherical or cylindrical finite-time singularities, and the corresponding generic sets are open and dense on every finite horizon $[0, T]$ and comeager (dense $G_\delta$) on $[0, \infty)$; and (iii)~for every compactly separating closed orientable surface in $(N^3, g)$ of arbitrary genus, both $\cM^+$ and $\cM^-$ are bounded almost-regular on every finite $[0, T)$ (so all multiplicity-one, end-structure, stratification, and tangent-flow-uniqueness theorems of~\cite{CompI} apply unconditionally to $\cM^\pm$), and the fattening and discrepancy times satisfy $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ on $[0, \infty)$. Our proof avoids global Euclidean entropy, finite extinction, compactness, and orientability of $(N^3, g)$ via intrinsic curved $\bZ_2$-cyclic elliptic regularization with a canonical open BV representative and $4$-dimensional product quartic-kernel clearing-out, quantitative buffered neck transitions and homological genus monotonicity up to the first nongeneric time $T_{\gen}$, a curved transfer of the one-sided density drop along smooth nested normal foliations, and an open-slab BV extinction estimate for compact ambient components.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/GNBQQ.BSWVH}{mathpreprints.org/GNBQQ.BSWVH} and \href{https://github.com/david44hello/paper_curved-mcf-generic-nonfattening/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-25, 11:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25627322}{doi:10.5281/zenodo.25627322} (latest \href{https://doi.org/10.5281/zenodo.25627321}{25627321}) \textperiodcentered{} \href{https://github.com/david44hello/paper_curved-mcf-generic-nonfattening/tree/v1}{GitHub v1}
\item \textbf{2026-12-27, 09:55 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25680862}{doi:10.5281/zenodo.25680862} (latest \href{https://doi.org/10.5281/zenodo.25627321}{25627321}) \textperiodcentered{} \href{https://github.com/david44hello/paper_curved-mcf-generic-nonfattening/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_curved-mcf-generic-nonfattening/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold of \emph{bounded geometry}, meaning that there exist constants $r_{\mathrm{inj}} \in (0, \infty]$ and $K_k \in [0, \infty)$ ($k = 0, 1, 2, \dots$) such that
\begin{equation}\label{eq:bgeom}
  \inj(N^3, g) \ge 2 r_{\mathrm{inj}} > 0, \qquad
  \sup_{N^3} |\Sec_g| \le K_0, \qquad
  \sup_{N^3} |\nabla^k \Rm_g|_g \le K_k \quad (\forall\, k \ge 0)
\end{equation}
(where $|\cdot|_g$ denotes the tensor Frobenius norm induced by $g$, with $|\Sec_g| \le K_0$ listed explicitly alongside $|\Rm_g|_g \le K_0$). In particular, every closed connected smooth Riemannian three-manifold satisfies~\eqref{eq:bgeom}. (If an ambient manifold satisfying~\eqref{eq:bgeom} is disconnected, any mean curvature flow decomposes componentwise across its connected components without interaction, so all results below apply immediately component by component.) Fix the ambient geometric scale
\begin{equation}\label{eq:r0}
  r_0 := \min\!\left\{\frac{r_{\mathrm{inj}}}{4},\; \frac{1}{10\sqrt{K_0}}\right\} \in (0, \infty),
\end{equation}
with the convention $(10\sqrt{0})^{-1} = +\infty$ (and $K_0^{-1/2} := +\infty$ whenever $K_0 = 0$; in the flat Euclidean case $K_0 = 0$, $r_{\mathrm{inj}} = \infty$, we fix $r_0 := 1$, or any chosen $r_0 \in (0, \infty)$). Thus $K_0 r_0^2 \le \frac{1}{100}$ and $4 r_0 \le r_{\mathrm{inj}} \le \frac{1}{2}\inj(N^3, g)$.

In flat $\bR^3$, combining Ilmanen's level-set and elliptic-regularization theory~\cite{Ilm93,Ilm94}, White's size and mod-$2$ closure theory~\cite{Whi00,Whi09}, mean-convex neighborhood and non-fattening results~\cite{HW20,CHH22,CHHW22}, and generic perturbation methods~\cite{CCMS24a,CCMS24b} with the resolution of Ilmanen's Multiplicity One Conjecture~\cite{BK24} yielded non-fattening well-posedness for embedded two-spheres, Huisken genericity for arbitrary closed embedded surfaces, bounded almost-regularity of innermost and outermost flows $\cM^\pm$, and exact equality $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ of the fattening and discrepancy times~\cite[Theorems~1.1, 1.8 and Corollaries~1.3, 1.4]{BK24}. In the companion paper~\cite{CompI}, we established the curved-manifold Multiplicity One Conjecture, local-scale integral lower bound, compactness of bounded almost-regular flows, finite separated conical or cylindrical ends for every tangent flow, parabolic Minkowski dimension bounds and backward isolation of nongeneric singularities, and unconditional all-singular-times uniqueness of backward tangent flows over arbitrary finite time intervals $[0, T)$ in any connected bounded-geometry Riemannian three-manifold $(N^3, g)$.

In the present paper we build on~\cite{CompI} to establish the full curved-ambient theory of non-fattening, generic regularity, outermost/innermost almost-regularity, and $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ (Theorems~\ref{thm:spheres}--\ref{thm:fat-disc}) in every connected complete smooth Riemannian three-manifold $(N^3, g)$ of bounded geometry, without assuming compactness or orientability of $(N^3, g)$, global Euclidean entropy bounds, or finite-time extinction. Overcoming the curved-ambient obstructions requires three main constructions:
\begin{enumerate}
  \item \emph{Intrinsic curved $\bZ_2$-cyclic closure and elliptic regularization on $(N^3, g)$.} Working on compact Riemannian doubles of finite-propagation exhaustions without requiring orientability of $(N^3, g)$ or of the enclosed compact domain $K^+ \Subset N^3$, we construct unit-regular $\bZ_2$-cyclic integral Brakke flows $\cB^\pm$ supporting the outermost and innermost level-set flows $\cM^\pm$ via elliptic regularization on a canonical open BV representative, an explicit curved calibrated paraboloid barrier, an $L^1$-slicing volume estimate, and a $4$-dimensional product quartic-kernel clearing-out estimate (Section~\ref{sec:spheres}).
  \item \emph{Curved generic-time continuation and topological genus monotonicity up to $T_{\gen}$.} We prove the curved analogue of~\cite[Lemma~7.8]{BK24} up to the first nongeneric singular time $T_{\gen}(\Sigma) \in (0, \infty]$: non-fattening, strict phase nesting, local mean-convexity and $L^1$-integrability of $\rloc^{-2}$ near generic singularities, quantitative buffered neck transitions and extended bowl-chart graphicality, and intrinsic homological monotonicity $\genus(\cM_t) \le \genus(\Sigma)$ at every regular time $t \in [0, T_{\gen})$ (Section~\ref{sec:spheres}). Together with~\cite{CompI} and Brendle's genus-$0$ shrinker classification~\cite{Bre16}, this closes Theorem~\ref{thm:spheres}.
  \item \emph{Curved one-sided density drop and open-slab BV extinction.} Along any smooth nested normal foliation $\{\Sigma_s\}_{s \in [-\varepsilon_0, \varepsilon_0]}$ of compactly separating surfaces, we transfer the flat one-sided density drop~\cite[Proposition~4.1]{CCMS24b} to $(N^3, g)$ via fixed-slice localized Gaussian monotonicity and arbitrary-center entropy bounds, proving countable bad slices, open-dense finite-horizon genericity, and comeager global genericity (Theorem~\ref{thm:generic}). Approximating an arbitrary compactly separating surface from both sides by generic foliation slices then yields bounded almost-regularity of $\cM^\pm$ on every finite $[0, T)$, and combining weak-set-flow empty-ball avoidance with the open-slab BV extinction estimate closes $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ including compact-component extinction (Theorem~\ref{thm:fat-disc}, Section~\ref{sec:generic}).
\end{enumerate}

\medskip
\noindent\textbf{Organization of the paper.}
Section~\ref{sec:prelim} summarizes the notation and the exact curved-ambient definitions, kernel estimates, Brakke compactness, barrier lemmas, and main multiplicity-one, compactness, and tangent-flow-uniqueness theorems imported from the companion paper~\cite{CompI}. Section~\ref{sec:spheres} constructs the unit-regular $\bZ_2$-cyclic Brakke flows $\cB^\pm$, establishes the curved generic-time characterization up to $T_{\gen}$, and proves Theorem~\ref{thm:spheres}. Section~\ref{sec:generic} proves the curved one-sided density drop along smooth nested normal foliations and establishes Theorems~\ref{thm:generic} and~\ref{thm:fat-disc}.

\subsection{Statements of the Main Theorems}\label{subsec:main-theorems}

Throughout, $(N^3, g)$ is a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom} with geometric scale $r_0$ as in~\eqref{eq:r0}.

\begin{theorem}[Non-fattening and well-posedness for compactly separating embedded two-spheres]\label{thm:spheres}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom}, and let $\Sigma \subset N^3$ be a smoothly embedded two-sphere that bounds a compact smooth domain $K^+ \Subset N^3$ (automatic whenever $N^3$ is compact with $H_2(N^3; \bZ_2) = 0$, e.g.\ for closed simply connected $N^3$, or in $\bR^3$). Then on $[0, \infty)$, the level-set flow $\cM$ starting from $\Sigma$ is non-fattening, coincides with the innermost and outermost flows $\cM^-$ and $\cM^+$, is bounded almost-regular on every finite $[0, T)$, is the unique bounded almost-regular mean curvature flow starting from $\Sigma$ (on $[0, \infty)$ as well as on every finite $[0, T)$), and at every finite-time singular spacetime point $(x_0, t_0) \in \cM_\sing$ ($t_0 \in (0, \infty)$) has only a multiplicity-one round spherical or round cylindrical tangent flow (with unique axis and no fattening).
\end{theorem}

\begin{theorem}[Curved Huisken genericity for compactly separating surfaces; curved~{\cite[Corollary~1.4]{BK24}}]\label{thm:generic}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom}, and let $\mathcal{S}_{\mathrm{sep}}(N^3)$ denote the space of all compact smoothly embedded orientable surfaces $\Sigma = \partial K^+ \subset N^3$ bounding a compact smooth domain $K^+ \Subset N^3$ (note $(N^3, g)$ need not be compact or orientable; orientability of $\Sigma$ is automatic whenever $N^3$ is orientable), equipped with the $C^\infty$ topology.
\begin{enumerate}
  \item \emph{(Countable bad-slice foliation theorem)} Fix any $\Sigma = \partial K^+ \in \mathcal{S}_{\mathrm{sep}}(N^3)$ with smooth outward unit normal $\nu$, and choose $\varepsilon_0 > 0$ small enough that $\Sigma_s := \exp_\Sigma^g(s\nu)$ ($s \in [-\varepsilon_0, \varepsilon_0]$) forms a smooth nested normal foliation of compactly separating surfaces bounding $K^+_s$ with $K^+_{s_1} \Subset \Int(K^+_{s_2})$ for $s_1 < s_2$. Then for all but at most countably many $s \in [-\varepsilon_0, \varepsilon_0]$, the level-set flow $\cM(\Sigma_s)$ on $[0, \infty)$ is non-fattening, satisfies $\cM(\Sigma_s) = \cM^-(\Sigma_s) = \cM^+(\Sigma_s)$, is bounded almost-regular on every finite $[0, T)$ ($0 < T < \infty$) with $\genus(\cM(\Sigma_s)_t) \le \genus(\Sigma)$ at every regular time $t \ge 0$, is the unique bounded almost-regular flow starting from $\Sigma_s$ on $[0, T)$ for every $T \in (0, \infty]$, and at every finite-time singular spacetime point $(x_0, t_0)$ ($t_0 \in (0, \infty)$) has only a multiplicity-one round spherical or round cylindrical tangent flow.
  \item \emph{(Open-dense finite-horizon and comeager global genericity)} For every finite $T \in (0, \infty)$, the subset $\mathcal{G}_T := \{\Sigma \in \mathcal{S}_{\mathrm{sep}}(N^3) : T_{\gen}(\Sigma) > T\}$ (equivalently, surfaces whose flow satisfies $\cM_{[0, T]} = \cM^-_{[0, T]} = \cM^+_{[0, T]}$ with only multiplicity-one planar, spherical, or cylindrical backward tangent flows of $\cB^+(\Sigma)$ on $(0, T]$---i.e.\ only multiplicity-one spherical or cylindrical tangent flows at singular spacetime points---and by Theorem~\ref{thm:fat-disc}\textup{(2)} equivalent to non-fattening on $[0, T]$ with only generic singularities on $(0, T]$) is open and dense in $\mathcal{S}_{\mathrm{sep}}(N^3)$. Consequently, the global generic set $\mathcal{G}_\infty := \bigcap_{k=1}^\infty \mathcal{G}_k$ (whose flows satisfy all conclusions of Assertion~\textup{(1)} on $[0, \infty)$) is a dense $G_\delta$ (comeager) subset of $\mathcal{S}_{\mathrm{sep}}(N^3)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Bounded almost-regularity of $\cM^\pm$ and equality $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ in curved $(N^3, g)$; curved~{\cite[Theorems~1.1 and~1.8]{BK24}}]\label{thm:fat-disc}
Let $(N^3, g)$ be a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom}, let $\Sigma = \partial K^+ \in \mathcal{S}_{\mathrm{sep}}(N^3)$ be any compactly separating closed orientable smooth embedded surface in $(N^3, g)$ (of arbitrary genus), and let $\cM, \cM^-, \cM^+$ be the level-set flow and innermost/outermost flows starting from $\Sigma$ on $[0, \infty)$ (Section~\ref{sec:spheres}). Then:
\begin{enumerate}
  \item \emph{(Almost-regularity of outermost and innermost flows)} For every finite $T \in (0, \infty)$, both $\cM^+_{[0, T)}$ and $\cM^-_{[0, T)}$ are bounded almost-regular mean curvature flows in $(N^3, g)$ starting from $\Sigma$ with $\genus(\cM^\pm_t) \le \genus(\Sigma)$ at every regular time $t \in [0, \infty)$. In particular, Theorems~1.1--1.5 of~\cite{CompI} (recalled as Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} below) apply unconditionally to $\cM^+_{[0, T)}$ and $\cM^-_{[0, T)}$ for every finite $T < \infty$.
  \item \emph{(Non-fattening intervals and $T_{\mathrm{fat}} = T_{\mathrm{disc}}$)} At every common regular time $t \in (0, \infty)$ of $\cM^+$ and $\cM^-$, the spatial time-slice $\cM_t \subset N^3$ has empty interior in $N^3$ if and only if $\cM_t = \cM^+_t = \cM^-_t$. On every open interval $I \subset [0, \infty)$ (or half-open interval $[0, T)$) over which $\cM$ is non-fattening (i.e.\ $\Int_{N^3}(\cM_t) = \emptyset$ for all $t \in I$), we have $\cM_I = \cM^+_I = \cM^-_I$, so (when $I = [0, T)$) $\cM_{[0, T')}$ is bounded almost-regular for every finite $T' \in (0, T]$. Defining the fattening time $T_{\mathrm{fat}} := \sup\{T > 0 : \Int_{N^3}(\cM_t) = \emptyset\ \forall\, t \in [0, T)\} \in (0, \infty]$ and the discrepancy time $T_{\mathrm{disc}} := \sup\{T > 0 : \cM^+_{[0, T)} = \cM^-_{[0, T)}\} \in (0, \infty]$, we have $T_{\mathrm{fat}} = T_{\mathrm{disc}}$.
\end{enumerate}
\end{theorem}

\section{Preliminaries from the Companion Paper~\texorpdfstring{\cite{CompI}}{[CompI]}}\label{sec:prelim}

To make this paper self-contained for the reader without duplicating proofs, we collect here the exact curved notation, definitions, kernel and barrier lemmas, and main multiplicity-one, compactness, and uniqueness theorems proved in the companion paper~\cite{CompI}. Throughout this section, $(N^3, g)$ is a connected complete smooth Riemannian three-manifold satisfying~\eqref{eq:bgeom} with geometric scale $r_0$ as in~\eqref{eq:r0}.

\subsection{Curved Notation, Capped Local Scale, and Bounded Almost-Regular Flows}\label{subsec:prelim-setup}

For $(x, t) \in N^3 \times I$ and $r > 0$, we write $B_g(x, r) := \{y \in N^3 : d_g(x, y) < r\}$, $\overline{B}_g(x, r)$, $S_g(x, r) := \partial B_g(x, r)$, $A_g(x, r_1, r_2) := B_g(x, r_2) \setminus \overline{B}_g(x, r_1)$, and the parabolic cylinders $P_g(x, t, r) := B_g(x, r) \times [t - r^2, t + r^2]$ and $P_g^-(x, t, r) := B_g(x, r) \times [t - r^2, t]$. For a smooth embedded hypersurface $M_t \subset (N^3, g)$, $A_g$ denotes its second fundamental form and $H_g = \tr_{M_t} \mathrm{II}_g$ its mean curvature vector (so smooth mean curvature flow obeys $\partial_t x = H_g$). Along $\cM_\reg$, $\dt$ denotes the normal time derivative ($\dt u = \dtamb u + \langle \nabla^g u, H_g\rangle_g$), and $\Boxg := \dt - \Delta_{M_t}$, $\Boxgs := -\dt - \Delta_{M_t} + |H_g|_g^2$. For a closed smooth embedded surface $M$, $\genus(M) := \sum_{M_c} (1 - \frac{1}{2}\chi(M_c)) \in \frac{1}{2}\bZ_{\ge 0}$ summed over its connected components; for a noncompact smooth surface $\Sigma$, $\genus(\Sigma) := \sup\{\genus(K) : K \subset \Sigma \text{ compact smooth subsurface with boundary}\}$; and for a complete properly embedded surface $\Sigma \subset \bR^3$, $\Theta(\Sigma) := \sup_{(x_0, t_0),\, \tau > 0} (4\pi\tau)^{-1}\int_\Sigma e^{-|x - x_0|^2/(4\tau)}\, d\cH^2(x)$ denotes its Huisken entropy.

By standard Hessian comparison under~\eqref{eq:bgeom}--\eqref{eq:r0} (see~\cite[(2.1)]{CompI}), for any $x_0 \in N^3$ and $r(x) := d_g(x, x_0)$ on $B_g(x_0, 2r_0)$,
\begin{equation}\label{eq:hess-comp}
  2 - K_0 r^2 \le \Hess_g(r^2)(e, e) \le 2 + K_0 r^2
  \qquad \forall\, x \in B_g(x_0, 2 r_0),\; |e|_g = 1.
\end{equation}

\begin{definition}[Capped local scale function $\rloc$;~{\cite[Definition~2.1]{CompI}}]\label{def:rloc}
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ and fix $r_0$ as in~\eqref{eq:r0}. Set $\rloc(x, t) := 0$ if $(x, t) \in \cM_\sing$; otherwise define $\rloc(x, t) \in [0, r_0]$ to be the supremum of all $r \in (0, r_0]$ such that for every $t' \in [t - r^2, t + r^2] \cap I$:
\begin{enumerate}
  \item $[t - r^2, t + r^2] \cap I$ is compact;
  \item $P_g(x, t, r) \cap \cM_\sing = \emptyset$;
  \item $|A_{\cM_{\reg, t'}}|_g \le 10^{-2} r^{-1}$ on $B_g(x, r) \cap \cM_{t'}$;
  \item $B_g(x, r) \cap \cM_{t'}$ is connected (possibly empty if $x \notin \cM_{t'}$).
\end{enumerate}
Under parabolic rescaling $(N^3, g, r_0) \mapsto (N^3, \lambda^2 g, \lambda r_0)$ ($\lambda > 0$), $\rloc^{\lambda\cM, \lambda^2 g, \lambda r_0}(x, \lambda^2 t) = \lambda\,\rloc^{\cM, g, r_0}(x, t)$.
\end{definition}

\begin{lemma}[Curved spacetime regularity of $\rloc$;~{\cite[Lemma~2.2]{CompI}}]\label{lem:rloc-lip}
If $P_g(x', t', r') \subset P_g(x, t, \rloc(x, t))$ with $r' > 0$, then $\rloc(x', t') \ge r'$. Globally on $N^3 \times I$, $|\rloc(x, t) - \rloc(x', t')| \le d_g(x, x') + |t - t'|^{1/2}$, so $\rloc$ is jointly continuous on $N^3 \times I$ (and $\rloc^2(x, \cdot)$ is $1$-Lipschitz in $t$).
\end{lemma}

\begin{definition}[Almost-regular and bounded almost-regular flows;~{\cite[Definition~2.3]{CompI}}]\label{def:almost-reg}
A weak set flow $\cM \subset N^3 \times I$ in $(N^3, g)$ is \emph{almost-regular} if:
\begin{enumerate}
  \item For almost all $t \in I$ and every $t \in \partial I \cap I$, $\cM_t = \cM_{\reg, t}$ is a smooth properly embedded surface without boundary in $(N^3, g)$ (such times form the regular-time set $\cT_\reg$).
  \item For every compact $[t_1, t_2] \subset I$ and precompact open $U \Subset N^3$, $\int_{t_1}^{t_2} \int_{U \cap \cM_{\reg, t}} \rloc^{-2}\, d\cH^2_g\, dt < \infty$.
  \item There is $G \in [0, \infty)$ such that $\genus(\cM_t) \le G$ for a.e.\ $t \in \cT_\reg$; the least such $G$ is $\genus(\cM)$.
  \item There exists a unit-regular integral Brakke flow $(\mu_t)_{t \in I}$ in $(N^3, g)$~\cite{Bra78,Ilm94} with $\mu_t = \cH^2_g \llcorner \cM_t$ for a.e.\ $t \in I$ and every $t \in \partial I \cap I$.
\end{enumerate}
It is \emph{bounded almost-regular} if in addition every compact time-slab $\cM_{[t_1, t_2]}$ ($[t_1, t_2] \subset I$) is compact in $N^3 \times I$ (in which case $\genus(\cM_t) \le \genus(\cM)$ holds at every regular time $t \in \cT_\reg$).
\end{definition}

\begin{lemma}[No mass drop and exact Brakke equality;~{\cite[Lemma~2.4]{CompI}}]\label{lem:brakke-exact}
If $\cM \subset N^3 \times I$ is a bounded almost-regular flow in $(N^3, g)$, its associated Brakke flow is uniquely $\mu_t = \cH^2_g \llcorner \cM_{\reg, t}$ for every $t \in I$. For every compact $[t_1, t_2] \subset I$ and every $u \in C_c^1(N^3 \times [t_1, t_2])$, $t \mapsto \int_{N^3} u(\cdot, t)\, d\mu_t$ is continuous and obeys exact Brakke equality:
\begin{equation}\label{eq:brakke-exact}
  \left.\int_{N^3} u(\cdot, t)\, d\mu_t \right|_{t=t_1}^{t=t_2}
  = \int_{t_1}^{t_2} \int_{N^3} \Big(\dtamb u + \langle \nabla^g u, H_g \rangle_g - u |H_g|_g^2\Big)\, d\mu_t\, dt.
\end{equation}
In particular, taking $u \equiv 1$ near $\cM_{[t_1, t_2]}$ yields exact area monotonicity:
\begin{equation}\label{eq:area-mono}
  \cH^2_g(\cM_{\reg, t_2}) + \int_{t_1}^{t_2} \int_{\cM_{\reg, t}} |H_g|_g^2\, d\cH^2_g\, dt = \cH^2_g(\cM_{\reg, t_1}).
\end{equation}
\end{lemma}

\subsection{Curved Supersolution Kernel, Monotone Gaussian Area, Brakke Compactness, and Barriers}\label{subsec:prelim-kernel}

Fix $(x_0, t_0) \in N^3 \times \bR$ and write $r(x) := d_g(x, x_0)$, $\tau := t_0 - t > 0$, $f(r) := r^2 - K_0 r^4$, and $V_{(x_0, t_0)} := \frac{f'(r)\partial_r^\perp}{4\tau}$ on $B_g(x_0, r_0) \times (-\infty, t_0)$. As in~\cite[\S 2.2]{CompI}, define the curved supersolution kernel and quartic cutoff
\[
  w_{(x_0, t_0)}(x, t) := \frac{1}{4\pi\tau}\exp\!\left(-\frac{f(r(x))}{4\tau} + 16 K_0 \tau\right),
  \qquad
  \psi_{x_0}(x) := \phi\!\left(\frac{r(x)}{r_0}\right)^4,
\]
where $\phi \in C_c^\infty([0, 1); [0, 1])$ is a fixed smooth nonincreasing cutoff with $\phi \equiv 1$ on $[0, 1/2]$, $\phi \equiv 0$ on $[3/4, 1)$, $|\phi'| \le 10$, and $|\phi''| \le 200$.

\begin{proposition}[Pointwise conjugate-heat supersolution and cutoff absorption;~{\cite[Proposition~2.5 and~(2.12)]{CompI}}]\label{prop:supersol}
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}, and let $(x_0, t_0) \in N^3 \times \bR$. Along $\cM_{\reg, <t_0} \cap B_g(x_0, r_0)$, for any $g$-orthonormal basis $\{e_1, e_2\}$ of $T_x \cM_{\reg, t}$, $w := w_{(x_0, t_0)}$ satisfies the exact identity
\begin{equation}\label{eq:boxstar-exact}
  \frac{\Boxgs w}{w}
  = \big|H_g + V_{(x_0, t_0)}\big|_g^2
    + \frac{4 f(r) - (f'(r))^2}{16\tau^2} + 16 K_0
    + \frac{1}{4\tau}\left(\sum_{a=1}^2 \Hess_g f(e_a, e_a) - 4\right),
\end{equation}
and pointwise everywhere on $\cM_{\reg, <t_0} \cap B_g(x_0, r_0)$:
\begin{enumerate}
  \item $\Boxgs w_{(x_0, t_0)} \ge \big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)} \ge 0$.
  \item There exists a universal constant $C_\cut \ge 1$ (independent of $r_0$ and $(N^3, g)$) such that for all $\tau = t_0 - t \in (0, r_0^2]$, pointwise on $\cM_{\reg, t}$,
  \[
    \Boxgs\big(\psi_{x_0} w_{(x_0, t_0)}\big)
    \ge \frac{1}{2}\psi_{x_0}\big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}
        - \frac{C_\cut}{\tau^2}\exp\!\left(-\frac{r_0^2}{20\tau}\right)\mathbf{1}_{A_g(x_0, r_0/2, r_0)}.
  \]
\end{enumerate}
\end{proposition}

For a bounded almost-regular flow $\cM \subset N^3 \times I$ with area ceiling $\cA_0 := \sup_{t \in I} \cH^2_g(\cM_{\reg, t}) < \infty$ (and identically for any integral Brakke flow $\cB = (\mu_t)$ with $\sup_t \mu_t(N^3) \le \cA_0$), define for $(x_0, t_0) \in N^3 \times \bR$ and $\tau \in (0, r_0^2]$ with $t_0 - \tau \in I$:
\[
\begin{aligned}
  \Thtil_{(x_0, t_0)}(\tau) &:= \int_{\cM_{\reg, t_0 - \tau}} \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_0 - \tau)\, d\cH^2_g, \\
  \Thhat_{(x_0, t_0)}(\tau) &:= \Thtil_{(x_0, t_0)}(\tau) + C_\mon\,\cA_0\, r_0^{-2} e^{-r_0^2/(25\tau)},
\end{aligned}
\]
where $C_\mon := 25 C_\cut$, and set $\Thhat(\cM) := \sup\{\Thhat_{(x_0, t_0)}(\tau) : (x_0, t_0) \in N^3 \times \bR,\; 0 < \tau \le r_0^2,\; t_0 - \tau \in I\}$.

\begin{proposition}[Scale-invariant curved monotonicity and global ceiling;~{\cite[Proposition~2.6]{CompI}}]\label{prop:mono}
Let $\cM \subset N^3 \times I$ be a bounded almost-regular flow in $(N^3, g)$ with $\cA_0 < \infty$.
\begin{enumerate}
  \item For every $(x_0, t_0) \in N^3 \times \bR$ and $0 < \tau_1 < \tau_2 \le r_0^2$ with $[t_0 - \tau_2, t_0 - \tau_1] \subset I$,
  \begin{align}
    \Thhat_{(x_0, t_0)}(\tau_2) - \Thhat_{(x_0, t_0)}(\tau_1)
    &\ge \frac{1}{2}\int_{t_0 - \tau_2}^{t_0 - \tau_1}\int_{\cM_{\reg, t}} \psi_{x_0}\big|H_g + V_{(x_0, t_0)}\big|_g^2\, w_{(x_0, t_0)}\, d\cH^2_g\, dt \nonumber\\
    &\qquad + \frac{1}{200}\, C_\mon\,\cA_0\, r_0^{-2}\Big(e^{-r_0^2/(25\tau_2)} - e^{-r_0^2/(25\tau_1)}\Big) \ge 0. \label{eq:theta-mon}
  \end{align}
  \item For $(x_0, t_0) \in N^3 \times (\overline{I} \setminus \{\inf I\})$, $\lim_{\tau \downarrow 0} \Thhat_{(x_0, t_0)}(\tau) = \Theta_g(\cM, (x_0, t_0))$. Moreover, $\Thhat$ is strictly invariant under parabolic rescaling $(g, r_0, \tau) \mapsto (\lambda^2 g, \lambda r_0, \lambda^2 \tau)$, and along any blow-up sequence with uniform local area-ratio bound~\eqref{eq:area-ratio} and slice weak convergence $\mu^i_t \rightharpoonup \mu^\infty_t$, $\Thtil^{\cM_i}_{(y, s)}(\tau) \to \Theta^{\bR^3}_{(y, s)}(\cM_\infty, \tau)$.
  \item If $I = [0, T)$ ($0 < T < \infty$) and $\cM$ starts from a smooth compact embedded surface $M_0 \subset N^3$, there exists $A_0 = A_0(M_0, r_0, r_{\mathrm{inj}}, K_0) < \infty$ (depending continuously on $M_0$ in $C^2$, independent of $T$) such that $\Thhat(\cM) \le A_0$, and for every $x \in N^3$, $t \in [0, T)$, and $\rho \in (0, r_0/2]$,
  \begin{equation}\label{eq:area-ratio}
    \cH^2_g\big(\cM_{\reg, t} \cap B_g(x, \rho)\big) \le 4\pi e^{1/4} A_0\, \rho^2.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{lemma}[Curved-metric unit-regular Brakke compactness and local regularity;~{\cite[Lemma~2.8]{CompI}}]\label{lem:brakke-compact}
Let $(M_i, g_i)$ be either (i)~coordinate balls $(B^{\bR^3}(0, R_i), g_i)$ with $R_i \to \infty$ and $g_i \to g_\infty$ in $C^\infty_\loc(\bR^3)$ (writing $M_\infty := \bR^3$), or (ii)~a fixed connected complete smooth bounded-geometry Riemannian three-manifold $(N^3, g)$ (writing $M_\infty := N^3$, $g_\infty := g$). Let $I_i \to I_\infty$ be time intervals (with $I_\infty$ open, or $I_\infty = [0, T_\infty)$ with $I_i = [0, T_i)$), and let $(\mu^i_t)_{t \in I_i}$ be unit-regular integral Brakke flows in $(M_i, g_i)$ with uniformly locally bounded mass on every compact $K \subset M_\infty$ and $[a, b] \subset I_\infty$. Then:
\begin{enumerate}[label=(\alph*)]
  \item Passing to a subsequence, $(\mu^i_t)$ converges weakly as Brakke flows in $(M_\infty, g_\infty)$ to a unit-regular integral Brakke flow $(\mu^\infty_t)_{t \in I_\infty}$ ($\mu^i_t \rightharpoonup \mu^\infty_t$ for every $t \in I_\infty$, and $\mu^i \rightharpoonup \mu^\infty$ in spacetime), with upper semicontinuous Gaussian density: $\Theta_{g_\infty}(\mu^\infty, X) \ge \limsup_{i\to\infty} \Theta_{g_i}(\mu^i, X_i)$ whenever $X_i \to X \in M_\infty \times (I_\infty \setminus \{\inf I_\infty\})$.
  \item If $X = (x, t) \in \supp(\mu^\infty)$ ($t \in I_\infty \setminus \{\inf I_\infty\}$) has $\Theta_{g_\infty}(\mu^\infty, X) = 1$, there exists $\rho > 0$ such that on $P_{g_\infty}^-(x, t, \rho)$ (and on $P_{g_\infty}(x, t, \rho)$ if $t \in \Int I_\infty$), $\supp(\mu^\infty)$ and $\supp(\mu^i)$ (for all large $i$) are smooth multiplicity-one graphical mean curvature flows with no additional support, and $\supp(\mu^i) \to \supp(\mu^\infty)$ in $C^\infty$ on the half-ball. Likewise, any compact $K \Subset M_\infty \times (I_\infty \setminus \{\inf I_\infty\})$ disjoint from $\supp(\mu^\infty)$ misses $\supp(\mu^i)$ for all large $i$; and for any single unit-regular integral Brakke flow $(\mu_t)$ with $\mu_{t_0}(U) = 0$, $\supp(\mu) \cap (U' \times (t_0, t_0 + \delta)) = \emptyset$ for every $U' \Subset U$ and small $\delta > 0$ (curved clearing-out).
  \item If $\cM \subset M_\infty \times I$ is an almost-regular flow with associated Brakke flow $(\mu_t)$, then~\eqref{eq:brakke-exact} holds and $t \mapsto \int u(\cdot, t)\, d\mu_t$ is continuous on $[t_1, t_2]$ for every $[t_1, t_2] \subset I$ and $u \in C_c^1(M_\infty \times [t_1, t_2])$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Curved geodesic-sphere barriers, finite propagation, and dust extinction;~{\cite[Lemma~7.1]{CompI}}]\label{lem:barriers}
Let $\cM \subset N^3 \times I$ be a weak set flow in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0}, and let $p \in N^3$, $[t_1, t_2] \subset I$, and $R_0 \in (0, r_0]$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Empty-ball barrier)} If $\cM_{t_1} \cap \overline{B}_g(p, R_0) = \emptyset$, then for every $t \in [t_1, t_2]$ with $4.1(t - t_1) < R_0^2$, $\cM_t \cap B_g(p, \sqrt{R_0^2 - 4.1(t - t_1)}) = \emptyset$.
  \item \emph{(Finite speed of propagation)} If $I = [0, T)$ ($0 < T < \infty$) and $\cM_0 = M_0 \subset N^3$ is compact, then $\cM_t \subset \overline{B}_g(M_0, (1 + \lceil 6t / r_0^2 \rceil) r_0) \Subset N^3$ for all $t \in [0, T)$, so every compact time-slab $\cM_{[0, T']}$ ($T' < T$) is compact.
  \item \emph{(Isolated dust extinction)} If $0 < \varepsilon < \frac{1}{4}\delta_p$ with $3\delta_p \le r_0$ and $\cM_{t_1} \cap B_g(p, 3\delta_p) \subset B_g(p, \varepsilon)$, then $\cM_t \cap B_g(p, \delta_p) = \emptyset$ for all $t \in [t_1, t_2]$ with $\frac{4\varepsilon^2}{3.9} < t - t_1 < \frac{\delta_p^2}{4.2}$.
\end{enumerate}
\end{lemma}

\subsection{Main Curved Multiplicity-One, Compactness, and Uniqueness Theorems of~\texorpdfstring{\cite{CompI}}{[CompI]}}\label{subsec:prelim-main}

We recall the five main theorems of the companion paper~\cite{CompI} used in Sections~\ref{sec:spheres}--\ref{sec:generic}.

\begin{theorem}[Curved local-scale integral lower bound;~{\cite[Theorem~1.1]{CompI}}]\label{thm:main-log}
Let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be a bounded almost-regular flow in $(N^3, g)$ starting from a smooth compact embedded surface $M_0 \subset N^3$. There exists a finite constant $C = C(M_0, T, \genus(\cM); N^3, g) < \infty$ (depending continuously on $M_0$ in $C^2$, continuously on $T \in (0, \infty)$, and monotonically on $(r_0^{-1}, r_{\mathrm{inj}}^{-1}, \{K_k r_0^{2+k}\}_{k \ge 0})$) such that for all $x_0 \in N^3$, $t_0 \in (0, T]$, and $t \in [0, t_0)$,
\[
  \int_{\cM_{\reg, t}} \left(\log\frac{\rloc(\cdot, t)}{\sqrt{t_0 - t}}\right)_- \psi_{x_0}(\cdot)\, w_{(x_0, t_0)}(\cdot, t)\, d\cH^2_g \ge -C.
\]
\end{theorem}

\begin{theorem}[Curved compactness and $L^1$ local-scale bound;~{\cite[Theorem~1.2]{CompI}}]\label{thm:compactness}
Let $\cM_i \subset N^3 \times I_i$ be bounded almost-regular flows in $(N^3, g)$ satisfying either:
\begin{enumerate}
  \item \emph{(Blow-up sequence)} Global parabolic rescalings of a fixed bounded almost-regular flow $\cM \subset N^3 \times [0, T)$ ($T < \infty$) by $\lambda_i \to \infty$ centered at $(x_i, t_i) \in K \times [\delta_0, T]$ ($K \Subset N^3$, $\delta_0 > 0$), viewed locally in $g$-geodesic normal coordinates on $(B^{\bR^3}(0, \lambda_i r_{\mathrm{inj}}), g_i)$ with $g_i \to g_\Eucl$ smoothly on $\bR^3$ and $r_{0, i} = \lambda_i r_0 \to \infty$; or
  \item \emph{(Fixed-ambient sequence)} $g_i := g$ on $N^3$, $I_i = [0, T_i)$ with $T_i \to T_\infty \in (0, \infty]$, $\cM_{i, 0} \to M_\infty \subset N^3$ smoothly to a compact embedded surface $M_\infty$, and $\sup_i \genus(\cM_i) < \infty$.
\end{enumerate}
Assume $I_i \to I_\infty$ ($I_\infty$ open in Case~(1), $I_\infty = [0, T_\infty)$ in Case~(2)). Then:
\begin{enumerate}[label=(\alph*)]
  \item For every compact $[T_1, T_2] \subset I_\infty$ and precompact open $U$, $\int_{T_1}^{T_2}\int_{U \cap \cM_{i, \reg, t}} (\rloc^{\cM_i})^{-2}\, d\cH^2_{g_i}\, dt \le C(T_1, T_2, U)$ for all sufficiently large $i$.
  \item Passing to a subsequence, the associated unit-regular Brakke flows converge weakly to the unit-regular Brakke flow of an almost-regular flow $\cM_\infty$ (bounded on every finite $[0, T'] \subset [0, T_\infty)$ in Case~(2)), with local smooth multiplicity-one convergence $\cM_{i, t} \to \cM_{\infty, t}$ at every regular time $t \in I_\infty$ of $\cM_\infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Curved multiplicity one, no minimal blow-ups, and finite separated ends;~{\cite[Theorem~1.3]{CompI}}]\label{thm:mult-one}
Let $\cM \subset N^3 \times [0, T)$ ($0 < T < \infty$) be a bounded almost-regular flow in $(N^3, g)$ starting from a smooth compact embedded surface $M_0 \subset N^3$. Then:
\begin{enumerate}
  \item Every blow-up limit of $\cM$ along $(x_i, t_i) \in K \times [\delta_0, T]$ ($K \Subset N^3$, $\delta_0 > 0$, $\lambda_i \to \infty$)---in particular, every tangent flow at any finite $t_0 \in (0, T]$---is associated with an almost-regular flow in $\bR^3$ of multiplicity one.
  \item No blow-up limit of $\cM$ is the static flow $\Sigma \times \bR$ of a nonempty nontrivial complete minimal surface $\Sigma \subset \bR^3$.
  \item At every $(x_0, t_0) \in \cl_{N^3 \times [0, T]}(\cM)$ with $t_0 \in (0, T]$, every backward tangent flow $\{(\sqrt{-s}\, S, s)\}_{s < 0}$ is modeled on a smooth connected properly embedded self-shrinker $S \subset T_{x_0} N^3 \cong \bR^3$ of finite genus and bounded geometry with finitely many pairwise separated conical or round cylindrical ends.
\end{enumerate}
\end{theorem}

\begin{theorem}[Curved singular set dimension and backward isolation;~{\cite[Theorem~1.4]{CompI}}]\label{thm:sing-dim}
Under the hypotheses of Theorem~\ref{thm:mult-one}, $\cS := \cM_\sing \cap (N^3 \times (0, T))$ has parabolic Hausdorff dimension $\le 1$ (and local upper parabolic Minkowski dimension $\le 1$), while the set $\cS_\ngsub \subset \cS$ of nongeneric singular points is closed in $N^3 \times (0, T)$, countable, has parabolic Hausdorff and local upper parabolic Minkowski dimension $0$, and consists entirely of backward-isolated points.
\end{theorem}

\begin{theorem}[Unconditional all-singular-times tangent flow uniqueness;~{\cite[Theorem~1.5]{CompI}}]\label{thm:uniqueness}
Under the hypotheses of Theorem~\ref{thm:mult-one}, at every singular spacetime point $(x_0, t_0) \in \cl_{N^3 \times [0, T]}(\cM)$ with $t_0 \in (0, T]$ (i.e.\ $\Theta_g(\cM, (x_0, t_0)) > 1$; at regular points with $\Theta_g = 1$, curved and end-time local regularity~\cite{Whi05,SW20,Whi21} as in~\cite[Theorem~1.5]{CompI} yields smooth graphicality and a unique multiplicity-one tangent plane):
\begin{enumerate}
  \item There exists a unique smooth connected properly embedded multiplicity-one self-shrinker $S \subset T_{x_0} N^3 \cong \bR^3$ such that $\cM^\lambda \to \{(\sqrt{-s}\, S, s)\}$ in $C^\infty_\loc(\bR^3 \times (-\infty, 0))$ with multiplicity one as $\lambda \to \infty$, and every backward integral Brakke tangent flow coincides with $\cH^2 \llcorner (\sqrt{-s}\, S)$ at every $s < 0$.
  \item In rescaled logarithmic time $\tau = -\log(t_0 - t)$, $M(\tau) := e^{\tau/2}\exp_{x_0}^{-1}(\cM_{t_0 - e^{-\tau}})$ is a smooth multiplicity-one normal graph over $S$ on $B_{c_0\sqrt{\log\tau}}(0)$ for all large $\tau$ and obeys the explicit polynomial convergence rates of~\cite[Theorem~1.4]{Goe26} for every $p \in (0, \theta)$.
  \item If $S$ is compact, $(x_0, t_0)$ is two-sidedly isolated in spacetime (locally a single shrinking smooth compact flow on $(t_0 - \delta_0, t_0)$ and empty on $(t_0, t_0 + \delta_0)$ when $t_0 < T$).
\end{enumerate}
\end{theorem}

\section{Non-Fattening and Global Well-Posedness for Separating Embedded Two-Spheres}
\label{sec:spheres}

In this section we prove Theorem~\ref{thm:spheres} (the curved three-manifold analogue of~\cite[Corollary~1.3]{BK24}). Because the Euclidean results~\cite{HW20, CHH22, CHHW22} are formulated in flat $\bR^3$, we give a complete curved-manifold proof of the generic-time characterization (Proposition~\ref{prop:Tgen}, curved~\cite[Lemma~7.8]{BK24}) relying only on curved-manifold foundations~\cite{Ilm93, Ilm94, Whi97, Whi00, Whi05, Whi09, SW20, Whi21, HW20, HW23}, Euclidean classification theorems applied strictly to flat-$\bR^3$ blow-up limits~\cite{CIMW13, Bre16, BW17, CHH22, CHHW22}, and Theorems~\ref{thm:main-log}--\ref{thm:uniqueness}.

\subsection{Separating surfaces, outermost/innermost flows, and unit-regular cyclic Brakke flows}

Let $(N^3, g)$ satisfy~\eqref{eq:bgeom}--\eqref{eq:r0}, and let $\Sigma \subset N^3$ be a compact smoothly embedded \emph{compactly separating} surface: $\Sigma = \partial K^+$ for a compact smooth domain $K^+ \Subset N^3$, with complementary closed domain $K^- := \overline{N^3 \setminus K^+}$. (This compact-domain hypothesis is our standing setup for defining the innermost and outermost flows $\cM^\pm$ via $K^+$ and $K^-$ with a compact enclosed region---excluding non-separating spheres such as $S^2 \times \{0\} \subset S^2 \times S^1$ as well as separating surfaces with two noncompact sides such as $S^2 \times \{0\} \subset S^2 \times \bR$---and holds automatically whenever $N^3$ is compact with $H_2(N^3; \bZ_2) = 0$, e.g.\ for closed simply connected $N^3$, or in $\bR^3$.)

By Ilmanen~\cite{Ilm93} (see also~\cite{HW23}), choosing a smooth function $u_0 \in C^\infty(N^3)$ (constant outside a compact set) with $K^+ = \{u_0 \ge 0\}$, $K^- = \{u_0 \le 0\}$, and $\Sigma = \{u_0 = 0\}$, the unique continuous viscosity solution $u \in C^0(N^3 \times [0, \infty))$ of the level-set mean curvature flow equation defines the level-set flows
\[
\cK^+ := \{u \ge 0\}, \qquad \cK^- := \{u \le 0\}, \qquad \cM := \{u = 0\} = \cK^+ \cap \cK^-,
\]
with $\cK^+ \cup \cK^- = N^3 \times [0, \infty)$, together with the outermost and innermost weak set flows
\[
\cM^+ := \partial \cK^+ \subset \cM, \qquad \cM^- := \partial \cK^- \subset \cM
\]
(boundaries taken in $N^3 \times [0, \infty)$). By Lemma~\ref{lem:barriers}(2), for every finite $T < \infty$ the time-slab $\cK^+_{[0, T]} \Subset N^3$ remains inside a bounded geodesic ball of $(N^3, g)$.

\begin{lemma}[Local $\bZ_2$-cyclic closure under curved limits, blow-ups, and product slicing]
\label{lem:cyclic-closure}
Let $m \in \{2, 3\}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Curved and varying-metric $\bZ_2$-cyclic closure)} Let $B$ be a precompact open domain with smooth compact closure $\overline{B}$ in an $(m+1)$-manifold, and let $g_i \to g_\infty$ be smooth Riemannian metrics on $\overline{B}$ admitting smooth isometric embeddings $\iota_i : (\overline{B}, g_i) \hookrightarrow \bR^N$ converging in $C^\infty(\overline{B}; \bR^N)$ to a smooth isometric embedding $\iota_\infty : (\overline{B}, g_\infty) \hookrightarrow \bR^N$ (in particular, $\iota_i \equiv \iota$ whenever $g_i \equiv g$ is fixed on $\overline{B}$, and $\iota_i(y) := \lambda_i O_i(\iota(\exp_{x_i}^g(\lambda_i^{-1} y)) - \iota(x_i))$ with $O_i \in O(N)$ mapping the $d\iota(x_i)$-image of the chosen orthonormal normal-coordinate frame of $(T_{x_i} N^3, g)$ to the standard basis of $\bR^3 \times \{0\}^{N-3}$ whenever $g_i$ are parabolic blow-ups of a fixed metric $g$ around $x_i \to x_0$ with $\lambda_i \to \infty$, constructed from a single fixed Nash isometric embedding $\iota$ near $x_0$). Let $I_i \nearrow I_\infty$ be time intervals, and let $(\mu^i_t)_{t \in I_i}$ be a sequence of $\bZ_2$-cyclic integral $m$-dimensional Brakke flows on $(B, g_i)$ converging weakly as integral Brakke flows to an integral Brakke flow $(\mu^\infty_t)_{t \in I_\infty}$ on $(B, g_\infty)$ (meaning $\mu^i_t \rightharpoonup \mu^\infty_t$ on $B$ for every $t \in I_\infty$), with uniform local mass bounds $\sup_i \sup_{t \in [a, b]} \mu^i_t(K) < \infty$ on every compact $K \times [a, b] \Subset B \times I_\infty$. Then $(\mu^\infty_t)_{t \in I_\infty}$ is $\bZ_2$-cyclic in $B \times I_\infty$ (i.e.\ for a.e.\ $t \in I_\infty$, the associated integer $m$-rectifiable varifold $V^\infty_t$ has mod-$2$ flat chain $[V^\infty_t] \in \mathcal{F}_m^{\loc}(B; \bZ_2)$ obeying $\partial[V^\infty_t] = 0$ in $B$).
  \item \emph{(Product slicing for $m = 3$)} Let $(W_0, g)$ be a smooth Riemannian three-manifold, and let $(\bar{\mu}_t)_{t \in I}$ be a $\bZ_2$-cyclic integral $3$-dimensional Brakke flow on $(W_0 \times (0, \infty), g \oplus dz^2)$ such that for a.e.\ $t \in I$, $\bar{\mu}_t = \mu_t \otimes \mathcal{L}^1_{(0, \infty)}$ for a Radon measure $\mu_t$ on $W_0$. Then for a.e.\ $t \in I$, $\mu_t$ is a $\bZ_2$-cyclic integer $2$-rectifiable varifold $V(\mu_t)$ on $(W_0, g)$ satisfying $\partial[V(\mu_t)] = 0$ in $W_0$, with horizontal $L^2$-generalized mean curvature $H = \bar{H}$ (independent of $z$, obeying $\bar{H} \cdot \partial_z = 0$ a.e.).
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Exhaust $B$ by countably many precompact open sets $B_1 \Subset B_2 \Subset \dots \nearrow B$ and $\Int I_\infty$ by countably many compact intervals $[a_r, b_r] \nearrow \Int I_\infty$. Fix one triple $B_0 \Subset B_1 \Subset B' \Subset B$ and one compact $[a, b] \subset \Int I_\infty$ (so $[a, b] \subset I_i$ for all sufficiently large $i$). It suffices to prove $\partial[V^\infty_t] = 0$ in $B_0$ for a.e.\ $t \in [a, b]$.

\emph{Step~1 (Uniform spacetime $L^2$-curvature bound and a.e.\ slice selection with uniform Euclidean first variation).}
Choose a smooth cutoff $\varphi \in C_c^\infty(B; [0, 1])$ with $\varphi \equiv 1$ on $B'$. Testing the Brakke inequality of $(\mu^i_t)$ on $[a, b]$ against the nonnegative test function $\varphi^2 \in C_c^2(B)$ and applying Young's inequality $\langle \nabla^{g_i}(\varphi^2), H_{g_i}\rangle_{g_i} = 2\varphi \langle \nabla^{g_i}\varphi, H_{g_i}\rangle_{g_i} \le \frac{1}{2}\varphi^2 |H_{g_i}|_{g_i}^2 + 2|\nabla^{g_i}\varphi|_{g_i}^2$ (dropping the nonpositive term $-\int_B \varphi^2\, d\mu^i_b \le 0$) yields
\[
  \frac{1}{2}\int_a^b \int_{B'} |H_{g_i}|_{g_i}^2\, d\mu^i_t\, dt
  \le \int_B \varphi^2\, d\mu^i_a + 2\int_a^b \int_B |\nabla^{g_i}\varphi|_{g_i}^2\, d\mu^i_t\, dt
  \le C(B', a, b) < \infty
\]
uniformly in all sufficiently large $i$ (since $g_i \to g_\infty$ smoothly on $\supp\varphi \Subset B$ and $\sup_i \sup_{t \in [a, b]} \allowbreak \mu^i_t(\supp\varphi) < \infty$).

Because $\iota_\infty : \overline{B} \hookrightarrow \bR^N$ is a smooth embedding of a compact manifold-with-boundary and $\iota_i \to \iota_\infty$ in $C^\infty(\overline{B}; \bR^N)$, the compact sets $\iota_\infty(\overline{B_1})$ and $\iota_\infty(\overline{B} \setminus B')$ are disjoint in $\bR^N$; fix $\delta_0 \in (0, \frac{1}{2}\dist_\Eucl(\iota_\infty(\overline{B_1}), \iota_\infty(\overline{B} \setminus B')))$ small enough that the open neighborhood $W := \{z \in \bR^N : d_\Eucl(z, \iota_\infty(\overline{B_1})) < \delta_0\}$ satisfies $\iota_i^{-1}(\overline{W}) \Subset B'$ for all sufficiently large $i$, and shrink a smaller open tubular neighborhood $W' \Subset W$ of $\iota_\infty(\overline{B_0})$ so that $\iota_\infty^{-1}(\overline{W'}) \Subset B_1$ and the smooth nearest-point projection $\pi_\infty : \overline{W'} \to \iota_\infty(B_1)$ is well-defined and smooth with $\rho_\infty := \iota_\infty^{-1} \circ \pi_\infty : \overline{W'} \to B_1$ Lipschitz and $\rho_\infty \circ \iota_\infty = \mathrm{id}$ on $\iota_\infty^{-1}(\overline{W'}) \Supset B_0$. By $C^\infty$ convergence $\iota_i \to \iota_\infty$ on $\overline{B}$, the second fundamental forms $\mathrm{II}_{\iota_i}$ of the embedded submanifolds $\iota_i(B') \subset \bR^N$ obey a uniform bound $\sup_i \sup_{B'} |\mathrm{II}_{\iota_i}| \le \Lambda < \infty$.

At a.e.\ $t \in [a, b]$, every $V^i_t$ (for all large $i$) is a $\bZ_2$-cyclic integer $m$-rectifiable varifold in $(B, g_i)$ with $L^2$-intrinsic mean curvature $H_{g_i}$. Consider the pushed-forward Euclidean integral $m$-varifold $\widetilde{V}^i_t := (\iota_i)_\# V^i_t \llcorner W$ in $W \subset \bR^N$ (whose weight measure is $\tilde{\mu}^i_t := (\iota_i)_\# \mu^i_t \llcorner W$). For any ambient vector field $Y \in C_c^1(W; \bR^N)$, restricting $Y$ to $\iota_i(B')$ and decomposing $Y \circ \iota_i = d\iota_i(Y^\top) + Y^\perp$ (with $Y^\top \in C_c^1(B'; TB')$ since $\iota_i^{-1}(\supp Y) \Subset B'$, and $Y^\perp \perp d\iota_i(TB')$), Gauss's formula along any $g_i$-orthonormal basis $\{e_1, \dots, e_m\}$ of the approximate tangent $m$-plane $P = T_x V^i_t$ gives
\[
  \operatorname{div}_{d\iota_i(P), \Eucl}(Y)
  = \operatorname{div}_{P, g_i}(Y^\top) - \sum_{a=1}^m \langle Y^\perp, \mathrm{II}_{\iota_i}(e_a, e_a)\rangle_\Eucl.
\]
Integrating against $d\mu^i_t$ shows that $\widetilde{V}^i_t$ has locally bounded Euclidean first variation in $W$ with Euclidean generalized mean curvature $\widetilde{H}^i_t = d\iota_i(H_{g_i}) + \sum_{a=1}^m \mathrm{II}_{\iota_i}(e_a, e_a)$, obeying $|\widetilde{H}^i_t|_\Eucl \le |H_{g_i}|_{g_i} + m\Lambda$ and hence
\[
  \|\delta_\Eucl \widetilde{V}^i_t\|(W)
  = \int_W |\widetilde{H}^i_t|_\Eucl\, d\tilde{\mu}^i_t
  \le \mu^i_t(B')^{1/2}\!\left(\int_{B'} |H_{g_i}|_{g_i}^2\, d\mu^i_t\right)^{1/2} + m\Lambda\,\mu^i_t(B').
\]
Integrating over $t \in [a, b]$ and applying Cauchy--Schwarz and Fatou's lemma yields
\[
  \int_a^b \liminf_{i\to\infty} \|\delta_\Eucl \widetilde{V}^i_t\|(W)\, dt
  \le \liminf_{i\to\infty} \int_a^b \|\delta_\Eucl \widetilde{V}^i_t\|(W)\, dt
  \le C'(B', a, b, \Lambda) < \infty.
\]
Thus for a.e.\ $t \in [a, b]$, simultaneously: (i)~$\mu^\infty_t$ is an integer $m$-rectifiable varifold $V^\infty_t$ on $(B, g_\infty)$; (ii)~for every large $i$, $V^i_t$ is integer $m$-rectifiable with $\partial[V^i_t] = 0$ in $B$; and (iii)~$\liminf_{i\to\infty} \|\delta_\Eucl \widetilde{V}^i_t\|(W) < \infty$.

\emph{Step~2 (Identification of the limiting integral varifold on a.e.\ slice).}
Fix any such $t \in [a, b]$, and pick a subsequence $i_k$ (depending on $t$) with $\sup_k (\tilde{\mu}^{i_k}_t(W) + \|\delta_\Eucl \widetilde{V}^{i_k}_t\|(W)) < \infty$. Having passed the uniform intrinsic mass and $L^2$-curvature bounds through the Nash embeddings $\iota_{i_k}$ on the compact closure $\overline{B'}$ to obtain uniform Euclidean mass and first-variation bounds on $W$, by Allard's compactness theorem for integral varifolds in the Euclidean open set $W \subset \bR^N$~\cite[\S 6.4]{All72}, passing to a further subsequence, $\widetilde{V}^{i_k}_t \llcorner W$ converges in the varifold sense on $W$ to an integral $m$-varifold $\widetilde{V}_*$ on $W$ with bounded Euclidean first variation. For every $\psi \in C_c^0(W)$, since $\iota_{i_k}^{-1}(\supp\psi) \Subset B'$ uniformly for large $k$, $\psi \circ \iota_{i_k} \to \psi \circ \iota_\infty$ uniformly on $\overline{B'}$, while $\mu^{i_k}_t \rightharpoonup \mu^\infty_t$ on $B$ (by weak Brakke convergence at every $t \in I_\infty$); hence
\[
  \int_W \psi\, d\mu_{\widetilde{V}_*}
  = \lim_{k\to\infty} \int_{B'} (\psi \circ \iota_{i_k})\, d\mu^{i_k}_t
  = \int_{B'} (\psi \circ \iota_\infty)\, d\mu^\infty_t
  = \int_W \psi\, d\big((\iota_\infty)_\# \mu^\infty_t\big).
\]
Thus $\widetilde{V}_*$ and $(\iota_\infty)_\# V^\infty_t \llcorner W$ are two integer $m$-rectifiable varifolds on $W$ having the identical weight Radon measure; by uniqueness of approximate tangent $m$-planes and $m$-densities for a rectifiable Radon measure, $\widetilde{V}_* = (\iota_\infty)_\# V^\infty_t \llcorner W$ as integral $m$-varifolds on $W$.

\emph{Step~3 (Euclidean mod-$2$ flat-chain closure and pullback).}
Because $\iota_{i_k}|_{\iota_{i_k}^{-1}(W)} : \iota_{i_k}^{-1}(W) \to W$ is a smooth proper embedding into $W$ with $\iota_{i_k}^{-1}(W) \subset B'$ and $\partial[V^{i_k}_t] = 0$ in $B$, the pushed-forward mod-$2$ flat chain $[\widetilde{V}^{i_k}_t \llcorner W] = (\iota_{i_k})_\# [V^{i_k}_t] \llcorner W$ satisfies $\partial[\widetilde{V}^{i_k}_t \llcorner W] = 0$ in $W$ for every $k$. Applying White's mod-$2$ varifold closure theorem~\cite[Theorem~3.3]{Whi09} purely in the Euclidean open set $W \subset \bR^N$ (where $\widetilde{V}^{i_k}_t \llcorner W \to \widetilde{V}_*$ as integral varifolds with uniformly bounded Euclidean first variation and $\partial[\widetilde{V}^{i_k}_t \llcorner W] = 0$) yields mod-$2$ flat-chain convergence $[\widetilde{V}^{i_k}_t \llcorner W] \to (\iota_\infty)_\# [V^\infty_t] \llcorner W$ in $\mathcal{F}_m^{\loc}(W; \bZ_2)$ and $\partial((\iota_\infty)_\# [V^\infty_t] \llcorner W) = 0$ in $W$. Set $T := (\iota_\infty)_\# [V^\infty_t] \llcorner W$, which has finite mass on $W' \Subset W$ and obeys $\partial T = 0$ in $W$. Slicing $T$ by the $1$-Lipschitz function $f(z) := d_\Eucl(z, \iota_\infty(\overline{B_0}))$ at a good small radius $r > 0$ such that $U_r := \{z \in \bR^N : f(z) < r\} \Subset W'$ (using the standard slicing property for mod-$2$ flat chains of finite mass) yields a \emph{compactly supported} mod-$2$ flat chain $T_r := T \llcorner U_r$ supported in $\overline{U_r} \subset \overline{W'}$ with $\supp(\partial T_r) \subset \partial U_r \cap \supp(T) \subset \partial U_r \cap \iota_\infty(B_1 \setminus \overline{B_0})$. Pushing the compactly supported flat chain $T_r$ forward by the smooth map $\rho_\infty : \overline{W'} \to B_1$ (where $\rho_\infty \circ \iota_\infty = \mathrm{id}$ on $\iota_\infty^{-1}(\overline{W'}) \Supset B_0$) gives $(\rho_\infty)_\# T_r = [V^\infty_t] \llcorner \iota_\infty^{-1}(U_r)$ (coinciding with $[V^\infty_t]$ on $B_0$) with $\supp(\partial((\rho_\infty)_\# T_r)) = \supp((\rho_\infty)_\#(\partial T_r)) \subset \rho_\infty(\partial U_r \cap \iota_\infty(B_1 \setminus \overline{B_0})) \subset B_1 \setminus \overline{B_0}$ disjoint from $B_0$, forcing $\partial[V^\infty_t] = 0$ in $B_0$. Taking the countable intersection over the exhaustions $B_\ell \nearrow B$ and $[a_r, b_r] \nearrow \Int I_\infty$ proves~\textup{(1)}.

\smallskip
\noindent\textup{(2)} At a.e.\ $t \in I$, $\bar{\mu}_t = \mu_t \otimes \mathcal{L}^1_{(0, \infty)}$ is an integer $3$-rectifiable varifold $\bar{V}_t$ on $(W_0 \times (0, \infty), g \oplus dz^2)$ with $L^2$-generalized mean curvature $\bar{H}$ and $\partial[\bar{V}_t] = 0$ in $W_0 \times (0, \infty)$. Because $\bar{\mu}_t$ is invariant under vertical translations $T_h(x, z) = (x, z + h)$, at $\bar{\mu}_t$-a.e.\ $(x, z)$ its unique blow-up tangent $3$-plane $T_{(x, z)} \bar{V}_t$ is vertically translation-invariant and therefore contains $\partial_z$. Hence the height projection $\pi_z(x, z) = z$ has tangential Jacobian $|\partial_z^\top| = 1$ at $\bar{\mu}_t$-a.e.\ $(x, z)$. By the coarea formula on the $3$-rectifiable support of $\bar{V}_t$ and Fubini's theorem against $\bar{\mu}_t = \mu_t \otimes \mathcal{L}^1_{(0, \infty)}$, for $\mathcal{L}^1$-a.e.\ $z_0 \in (0, \infty)$ the horizontal slice of $\bar{\mu}_t$ at $z = z_0$ is an integer $2$-rectifiable Radon measure coinciding identically with $\mu_t$; thus $\mu_t$ defines an integer $2$-rectifiable varifold $V(\mu_t)$ on $(W_0, g)$ with $\bar{V}_t = V(\mu_t) \times (0, \infty)$ and product mod-$2$ flat chain $[\bar{V}_t] = [V(\mu_t)] \times [(0, \infty)]$ (taking multiplicities mod~$2$, independent of $z$). On every precompact coordinate ball $B \Subset W_0$, slicing the mod-$2$ flat $3$-chain $[\bar{V}_t]$ by the smooth coordinate function $\pi_z(x, z) = z$ (using commutation of slicing and boundary for mod-$2$ flat chains; cf.~\cite[\S 8.9]{Ilm94},~\cite[\S 2]{Whi09}) yields, for $\mathcal{L}^1$-a.e.\ $z_0 \in (0, \infty)$,
\[
  \partial\big([V(\mu_t)] \times \delta_{z_0}\big)
  = \partial\langle [\bar{V}_t], \pi_z, z_0\rangle
  = \langle \partial[\bar{V}_t], \pi_z, z_0\rangle
  = 0 \qquad \text{in } B \times \{z_0\},
\]
forcing $\partial[V(\mu_t)] = 0$ in $B$ and hence in all of $W_0$. Finally, testing the first variation of $\bar{V}_t$ against compactly supported vertical vector fields $\eta(x)\chi(z)\partial_z$ ($\eta \in C_c^1(W_0)$, $\chi \in C_c^1((0, \infty))$, using $\operatorname{div}_{\bar{V}_t}(\eta\chi\partial_z) = \eta(x)\chi'(z)$ since $\partial_z \in T_{(x, z)}\bar{V}_t$ and $\nabla\eta \perp \partial_z$) gives $0 = \int \eta(x)\chi'(z)\, d\bar{\mu}_t = -\int \eta(x)\chi(z)\langle \bar{H}, \partial_z\rangle\, d\bar{\mu}_t$ (so $\bar{H} \cdot \partial_z = 0$ a.e.), and testing against $\chi(z) X(x)$ ($X \in C_c^1(W_0; TW_0)$, $\chi \ge 0$, $\int_0^\infty \chi\, dz = 1$, using $\operatorname{div}_{\bar{V}_t}(\chi X) = \chi \operatorname{div}_{V(\mu_t)}(X)$ since $\partial_z \in T_{(x, z)}\bar{V}_t$ and $\langle X, \partial_z\rangle = 0$) gives $\delta V(\mu_t)(X) = \delta \bar{V}_t(\chi X) = -\int_{W_0} \langle H(x), X(x)\rangle_g\, d\mu_t(x)$ with $H(x) = \bar{H}(x, z)$ ($\mathcal{L}^1$-a.e.\ $z$) and $\int_K |H|_g^2\, d\mu_t = \int_{K \times (1, 2)} |\bar{H}|^2\, d\bar{\mu}_t < \infty$ for every compact $K \Subset W_0$.
\end{proof}

\begin{lemma}[Unit-regular cyclic Brakke flows for $\cM^\pm$ in $(N^3, g)$]
\label{lem:cyclic-brakke}
There exist unit-regular, $\bZ_2$-cyclic integral Brakke flows $\cB^+ = (\mu^+_t)_{t \ge 0}$ and $\cB^- = (\mu^-_t)_{t \ge 0}$ in $(N^3, g)$ starting from $\mu^\pm_0 = \cH^2_g \llcorner \Sigma$ such that $\supp(\cB^+) = \cM^+$ and $\supp(\cB^-) = \cM^-$ on $N^3 \times [0, \infty)$. Moreover, defining for any integral Brakke flow $\cB = (\mu_t)_{t \ge 0}$ with $\mu_0 = \cH^2_g \llcorner \Sigma$ the measure-based functionals
\[
\begin{aligned}
  \Thtil^{\cB}_{(x_0, t_0)}(\tau) &:= \int_{N^3} \psi_{x_0}\, w_{(x_0, t_0)}(\cdot, t_0 - \tau)\, d\mu_{t_0 - \tau}, \\
  \Thhat^{\cB}_{(x_0, t_0)}(\tau) &:= \Thtil^{\cB}_{(x_0, t_0)}(\tau) + C_\mon\,\cH^2_g(\Sigma)\, r_0^{-2} e^{-r_0^2/(25\tau)},
\end{aligned}
\]
both $\cB^+$ and $\cB^-$ obey the curved monotonicity inequality~\eqref{eq:theta-mon} (for $\Thhat^{\cB^\pm}$) and the local area-ratio bound~\eqref{eq:area-ratio} (with $\mu^\pm_t$ in place of $\cH^2_g \llcorner \cM_{\reg, t}$) on every finite $[0, T)$.
\end{lemma}

\begin{proof}
Let $K^+_1 \supset \Int K^+_1 \supset K^+_2 \supset \dots$ be a smooth strictly decreasing outer approximation by compact smooth domains with $\bigcap_j K^+_j = K^+$ and $\Sigma_j := \partial K^+_j \to \Sigma$ smoothly. For each integer horizon $T_k := k \in \bN$, by Lemma~\ref{lem:barriers}(2) there exists $R_k > 0$ such that every $\cK^+_{j, [0, T_k]}$ and $\cF(\Sigma_j)_{[0, T_k]}$ remains inside $B_g(K^+_1, R_k) \Subset N^3$. Choose a precompact smooth open domain $U_k \Subset N^3$ with $\overline{B_g(K^+_1, R_k + 4r_0)} \Subset U_k$, and embed $\overline{U}_k$ smoothly into a \emph{closed} (compact, boundaryless) smooth Riemannian three-manifold $(\widetilde{N}_k, \tilde{g}_k)$ (the smooth Riemannian double of $\overline{U}_k$ along $\partial U_k$, with $\tilde{g}_k \equiv g$ on $\overline{B_g(K^+_1, R_k + 2r_0)}$).

We first construct, for any smooth compact domain $D \subset \widetilde{N}_k$ with smooth boundary $\Sigma_D := \partial D \subset U_k$ (requiring no orientability of $D$ or $\widetilde{N}_k$), a unit-regular $\bZ_2$-cyclic integral Brakke flow $\cB_{D, k} = (\mu^{D, k}_t)_{t \ge 0}$ on $(\widetilde{N}_k, \tilde{g}_k)$ starting from $\mu^{D, k}_0 = \cH^2_{\tilde{g}_k} \llcorner \Sigma_D$ together with an open enhanced-motion region $E_{D, k} \subset \widetilde{N}_k \times [0, \infty)$ obeying $\partial E_{D, k} \subset \supp(\cB_{D, k}) \subset \cF_{\widetilde{N}_k}(\Sigma_D)$, $E_{D, k, 0} = \Int(D)$, and $\cK_{\widetilde{N}_k}(D') \subset E_{D, k} \subset \cK_{\widetilde{N}_k}(D)$ for every smooth compact domain $D' \Subset \Int(D)$ (where $\cK_{\widetilde{N}_k}(D)$ denotes the level-set flow of $D$ in $(\widetilde{N}_k, \tilde{g}_k)$). Formulate Ilmanen's elliptic regularization~\cite[\S\S 6--8]{Ilm94} via \emph{sets of finite perimeter (Caccioppoli/BV sets)} on the positive half-cylinder $\widetilde{N}_k \times (0, \infty)$ with the exact $\{z = 0\}$ trace-jump penalty: for each $\varepsilon > 0$ and each finite-energy locally finite-perimeter subset $F \subset \widetilde{N}_k \times (0, \infty)$ (for which the $L^1$-trace $\mathrm{tr}_0(F) \subset \widetilde{N}_k$ of $\mathbf{1}_F$ at $z = 0^+$ is well-defined), put $\widetilde{F} := (D \times (-\infty, 0)) \cup F \subset \widetilde{N}_k \times \bR$ and minimize
\[
  \mathcal{I}_\varepsilon(F)
  := \int_{\partial^* \widetilde{F} \cap (\widetilde{N}_k \times [0, \infty))} e^{-z/\varepsilon}\, d\cH^3_{\tilde{g}_k \oplus dz^2}
  = \int_{\partial^* F \cap (\widetilde{N}_k \times (0, \infty))} e^{-z/\varepsilon}\, d\cH^3_{\tilde{g}_k \oplus dz^2}
    + \cH^3_{\tilde{g}_k}\big(\mathrm{tr}_0(F) \triangle D\big).
\]
The vertical cylinder competitor $F_0 := D \times (0, \infty)$ has $\mathrm{tr}_0(F_0) = D$ and finite energy $\mathcal{I}_\varepsilon(F_0) = \varepsilon \cH^2_{\tilde{g}_k}(\Sigma_D) < \infty$. Since $\mathcal{I}_\varepsilon(F)$ is the weighted perimeter of $\widetilde{F}$ on $\widetilde{N}_k \times (-1, \infty)$ restricted to $z \ge 0$ with prescribed trace on $z < 0$, $\mathrm{BV}_\loc$-compactness and lower semicontinuity yield a minimizer $F^\varepsilon \subset \widetilde{N}_k \times (0, \infty)$ with $\mathcal{I}_\varepsilon(F^\varepsilon) \le \varepsilon \cH^2_{\tilde{g}_k}(\Sigma_D)$ (equivalently minimizing weighted perimeter on $\widetilde{N}_k \times (-1, \infty)$ subject to $\widetilde{F} \cap (\widetilde{N}_k \times (-1, 0)) = D \times (-1, 0)$, so compactly supported perturbations on $\widetilde{N}_k \times (0, \infty)$ preserve the fixed $z < 0$ boundary condition), whence in particular $\cH^3_{\tilde{g}_k}(\mathrm{tr}_0(F^\varepsilon) \triangle D) \le \varepsilon \cH^2_{\tilde{g}_k}(\Sigma_D) \to 0$. Because $F^\varepsilon$ minimizes area in the smooth conformal metric $e^{-2z/(3\varepsilon)}(\tilde{g}_k \oplus dz^2)$ on the $4$-manifold $\widetilde{N}_k \times (0, \infty)$ ($\dim = 4 < 8$), De Giorgi--Tamanini interior regularity shows that $\Gamma^\varepsilon := \partial^* F^\varepsilon \cap (\widetilde{N}_k \times (0, \infty)) = \overline{\partial^* F^\varepsilon} \cap (\widetilde{N}_k \times (0, \infty))$ is a smooth properly embedded hypersurface solving the translator equation $H_{\Gamma^\varepsilon} = -\frac{1}{\varepsilon}(\partial_z)^\perp$ in $(\widetilde{N}_k \times (0, \infty), \tilde{g}_k \oplus dz^2)$. Replacing $F^\varepsilon$ by its \emph{canonical open representative} $(F^\varepsilon)^{(1)} \cap (\widetilde{N}_k \times (0, \infty))$ (the set of Lebesgue density-$1$ points in $\widetilde{N}_k \times (0, \infty)$, which agrees with $F^\varepsilon$ a.e.\ and is open because every point of $(\widetilde{N}_k \times (0, \infty)) \setminus \Gamma^\varepsilon$ admits an open ball disjoint from $\partial^* F^\varepsilon$ on which $\mathbf{1}_{F^\varepsilon}$ is a.e.\ constant~$0$ or~$1$), we henceforth fix $F^\varepsilon \subset \widetilde{N}_k \times (0, \infty)$ to be an open set with exact topological boundary $\partial F^\varepsilon \cap (\widetilde{N}_k \times (0, \infty)) = \Gamma^\varepsilon$ (and $\Int(F^\varepsilon) = F^\varepsilon$).

We first establish a non-circular paraboloid barrier directly on the $\mathcal{I}_\varepsilon$-minimizer $F^\varepsilon$ (before sending $\varepsilon \downarrow 0$). Let $\tilde{r}_{0, k} := \min\{\frac{1}{4}\inj(\widetilde{N}_k, \tilde{g}_k),\, (10\sqrt{\widehat{K}_{0, k}})^{-1}\} > 0$ be the sectional-curvature scale of the closed manifold $(\widetilde{N}_k, \tilde{g}_k)$ with $\widehat{K}_{0, k} := \sup_{\widetilde{N}_k} |\Sec_{\tilde{g}_k}|$ (so $\widehat{K}_{0, k} \tilde{r}_{0, k}^2 \le 1/100$, all that Hessian comparison requires below), and fix any geodesic ball $\overline{B}_{\tilde{g}_k}(x_0, R) \subset \widetilde{N}_k \setminus \Sigma_D$ with $R \in (0, \tilde{r}_{0, k}]$, so either $\overline{B}_{\tilde{g}_k}(x_0, R) \subset \Int(D)$ or $\overline{B}_{\tilde{g}_k}(x_0, R) \subset \widetilde{N}_k \setminus D$. Define the bounded translating paraboloid region
\[
  G_\varepsilon := \left\{(x, z) \in \widetilde{N}_k \times (0, \infty) : 0 < z < \frac{R^2}{7\varepsilon},\; r(x)^2 + 7\varepsilon z < R^2\right\},
  \qquad r(x) := d_{\tilde{g}_k}(x, x_0),
\]
together with the smooth unit vector field $\nu(x, z) := \frac{\nabla_{\tilde{g}_k}(r^2) + 7\varepsilon \partial_z}{L}$ on $\overline{G}_\varepsilon$, where $L := \sqrt{4r^2 + 49\varepsilon^2} \ge 7\varepsilon > 0$ (which is $C^\infty$ across the axis $r = 0$ and coincides with the outward unit normal $\nu_{\mathrm{out}}$ along the entire smooth curved boundary $\partial_{\mathrm{lat}} G_\varepsilon = \{r^2 + 7\varepsilon z = R^2,\; z > 0\}$). By Hessian comparison~\eqref{eq:hess-comp} on $B_{\tilde{g}_k}(x_0, \tilde{r}_{0, k})$, $\Delta_{\tilde{g}_k}(r^2) \le 6.02$, so everywhere on $\overline{G}_\varepsilon$:
\[
  \operatorname{div}_{\tilde{g}_k \oplus dz^2}\!\big(e^{-z/\varepsilon}\nu\big)
  = e^{-z/\varepsilon}\!\left(\frac{\Delta_{\tilde{g}_k}(r^2)}{L} - \frac{8r^2}{L^3} - \frac{7}{L}\right)
  \le e^{-z/\varepsilon}\frac{-2.98\cdot 4r^2 - 0.98\cdot 49\varepsilon^2}{L^3} < 0.
\]
If $\overline{B}_{\tilde{g}_k}(x_0, R) \subset \Int(D)$, set $W := G_\varepsilon \setminus F^\varepsilon$. Integrating $\operatorname{div}(e^{-z/\varepsilon}\nu) < 0$ over $W$ (noting $\langle \nu, \nu_W\rangle = +1$ on $\partial_{\mathrm{lat}} G_\varepsilon \setminus F^\varepsilon$ and $\langle \nu, \nu_W\rangle \ge -1$ on $(G_\varepsilon \cap \partial^* F^\varepsilon) \cup ((\overline{B}_{\tilde{g}_k}(x_0, R) \setminus \mathrm{tr}_0(F^\varepsilon)) \times \{0\})$) and comparing $F^\varepsilon$ with the competitor $F^\varepsilon \cup G_\varepsilon$ (which removes $\overline{B}_{\tilde{g}_k}(x_0, R) \setminus \mathrm{tr}_0(F^\varepsilon)$ from $\mathrm{tr}_0(F^\varepsilon) \triangle D$ since $\overline{B}_{\tilde{g}_k}(x_0, R) \subset D$) yields
\[
  \mathcal{I}_\varepsilon(F^\varepsilon \cup G_\varepsilon) - \mathcal{I}_\varepsilon(F^\varepsilon)
  \le \int_W \operatorname{div}_{\tilde{g}_k \oplus dz^2}\!\big(e^{-z/\varepsilon}\nu\big)\, d\Vol_{\tilde{g}_k \oplus dz^2} < 0
\]
whenever $\Vol(W) > 0$, contradicting minimality of $F^\varepsilon$. Hence $G_\varepsilon \subset F^\varepsilon$ literally (since $G_\varepsilon$ is open and $F^\varepsilon$ is our canonical open representative, so $\Gamma^\varepsilon \cap G_\varepsilon = \emptyset$); symmetrically, if $\overline{B}_{\tilde{g}_k}(x_0, R) \subset \widetilde{N}_k \setminus D$, integrating $\operatorname{div}(e^{-z/\varepsilon}\nu) < 0$ over $W' := G_\varepsilon \cap F^\varepsilon$ and comparing $F^\varepsilon$ with $F^\varepsilon \setminus G_\varepsilon$ gives $G_\varepsilon \cap F^\varepsilon = \emptyset$ literally, so again $\Gamma^\varepsilon \cap G_\varepsilon = \emptyset$.

Testing the first variation of $\mathcal{I}_\varepsilon$ at $F^\varepsilon$ against vertical Killing variations $X = \eta(z)\partial_z$ ($\eta \in C_c^1((0, \infty))$) gives $\int_{\Gamma^\varepsilon} \eta'(z)|\partial_z^\top|^2 e^{-z/\varepsilon}\, d\cH^3 = \frac{1}{\varepsilon}\int_{\Gamma^\varepsilon} \eta(z) e^{-z/\varepsilon}\, d\cH^3$. Setting $\zeta(z) := \eta(z) e^{-z/\varepsilon}$ and using $1 - |\partial_z^\top|^2 = |\partial_z^\perp|^2 = \varepsilon^2 |H_{\Gamma^\varepsilon}|^2$ yields the exact dissipation identity
\[
  \int_{\Gamma^\varepsilon} \zeta'(z)\, |\partial_z^\top|^2\, d\cH^3
  = \varepsilon \int_{\Gamma^\varepsilon} \zeta(z)\, |H_{\Gamma^\varepsilon}|^2\, d\cH^3
  \qquad \forall\, \zeta \in C_c^1((0, \infty)).
\]
By coarea in $z$, the weighted slice area $a_\varepsilon(z) := \int_{\Gamma^\varepsilon \cap \{z\}} |\partial_z^\top|\, d\cH^2_{\tilde{g}_k}$ is nonincreasing on $(0, \infty)$ and satisfies $a_\varepsilon(z_1) - a_\varepsilon(z_2) = \varepsilon \int_{\Gamma^\varepsilon \cap \{z_1 < z < z_2\}} |H_{\Gamma^\varepsilon}|^2\, d\cH^3$ for a.e.\ $0 < z_1 < z_2$. Taking $\eta(z) = \chi_\delta(z)\xi_R(z)$ where $\chi_\delta \in C^\infty([0, \infty); [0, 1])$ rises from $0$ to $1$ on $(0, \delta)$ and $\xi_R \in C_c^\infty([0, \infty); [0, 1])$ cuts off from $1$ to $0$ on $[R, R + 1]$, sending $R \to \infty$ (using $\mathcal{I}_\varepsilon(F^\varepsilon) < \infty$) and then $\delta \downarrow 0$ gives $a_\varepsilon(0^+) = \frac{1}{\varepsilon}\int_{\Gamma^\varepsilon} e^{-z/\varepsilon}\, d\cH^3 \le \frac{1}{\varepsilon}\mathcal{I}_\varepsilon(F^\varepsilon) \le \cH^2_{\tilde{g}_k}(\Sigma_D)$. Integrating $1 = |\partial_z^\top|^2 + \varepsilon^2 |H_{\Gamma^\varepsilon}|^2$ over $\{z_1 < z < z_2\}$ yields the uniform slab area bound $\cH^3(\Gamma^\varepsilon \cap (\widetilde{N}_k \times (z_1, z_2))) \le (z_2 - z_1 + \varepsilon)\cH^2_{\tilde{g}_k}(\Sigma_D)$. Moreover, by BV slicing of our canonical open representative $F^\varepsilon$ and Cauchy--Schwarz, for \emph{almost every} height $z_0 = t/\varepsilon > 0$ (and in fact every $z_0 > 0$ by $L^1$-continuity of horizontal slices, since $\Delta_{\Gamma^\varepsilon} z = -\varepsilon^{-1}|\partial_z^\perp|^2$ rules out any horizontal level set of positive $\cH^3$-measure in $\Gamma^\varepsilon$),
\begin{align*}
  \big\|\mathbf{1}_{F^\varepsilon_{t/\varepsilon}} - \mathbf{1}_D\big\|_{L^1(\widetilde{N}_k)}
  &\le \cH^3_{\tilde{g}_k}(\mathrm{tr}_0(F^\varepsilon) \triangle D) + \int_{\Gamma^\varepsilon \cap \{0 < z < t/\varepsilon\}} |\partial_z^\perp|\, d\cH^3\\
  &\le \varepsilon\cH^2_{\tilde{g}_k}(\Sigma_D) + \left(\varepsilon\int_{\Gamma^\varepsilon \cap \{0 < z < t/\varepsilon\}} |H_{\Gamma^\varepsilon}|^2\, d\cH^3\right)^{1/2}\!\left(\varepsilon\cH^3(\Gamma^\varepsilon \cap \{0 < z < t/\varepsilon\})\right)^{1/2}\\
  &\le \big(\varepsilon + \sqrt{t + \varepsilon^2}\big)\,\cH^2_{\tilde{g}_k}(\Sigma_D).
\end{align*}

For each $t \ge 0$, define the downward-shifted open region $E^\varepsilon_t := \{(x, z) \in \widetilde{N}_k \times (-t/\varepsilon, \infty) : (x, z + t/\varepsilon) \in F^\varepsilon\}$ and its smooth boundary $\Gamma^\varepsilon_t := \{(x, z) \in \widetilde{N}_k \times (-t/\varepsilon, \infty) : (x, z + t/\varepsilon) \in \Gamma^\varepsilon\}$. Restricting to the \emph{open positive half-cylinder} $\widetilde{N}_k \times (0, \infty)$ (matching~\cite[Theorem~14.1, pp.~29--30]{Whi21}), for \emph{every} $t \ge 0$ (including $t = 0$) and every $\varepsilon > 0$ the seam $\{z = -t/\varepsilon\} \le 0$ lies outside $\widetilde{N}_k \times (0, \infty)$, so $(\cH^3 \llcorner \Gamma^\varepsilon_t)_{t \ge 0}$ is a smooth $\bZ_2$-cyclic classical mean curvature flow on $\widetilde{N}_k \times (0, \infty) \times [0, \infty)$ with uniform positive-slab area bound $\cH^3(\Gamma^\varepsilon_t \cap (\widetilde{N}_k \times (z_1, z_2))) \le (z_2 - z_1 + \varepsilon)\cH^2_{\tilde{g}_k}(\Sigma_D)$ ($0 < z_1 < z_2$) and vanishing vertical tilt integral on every $[t_1, t_2] \subset [0, \infty)$:
\[
  \int_{t_1}^{t_2}\int_{\Gamma^\varepsilon_t \cap (\widetilde{N}_k \times (z_1, z_2))} |\partial_z^\perp|^2\, d\cH^3\, dt
  = \varepsilon^2 \int_{t_1}^{t_2}\int_{\Gamma^\varepsilon_t \cap (\widetilde{N}_k \times (z_1, z_2))} |H_{\Gamma^\varepsilon_t}|^2\, d\cH^3\, dt
  \le (z_2 - z_1)\varepsilon^2\,\cH^2_{\tilde{g}_k}(\Sigma_D) \longrightarrow 0.
\]
Sending $\varepsilon \downarrow 0$ on $\widetilde{N}_k \times (0, \infty) \times [0, \infty)$ via intrinsic Riemannian integral Brakke compactness and unit-regularity~\cite[\S 7.1]{Ilm94},~\cite[Theorem~4.2]{SW20},~\cite[Theorems~10.1, 10.2, 13.1, and~14.1, pp.~29--30]{Whi21}, a subsequence of $(\cH^3 \llcorner \Gamma^\varepsilon_t)_{t \ge 0}$ converges weakly on $\widetilde{N}_k \times (0, \infty) \times [0, \infty)$ to a unit-regular integral Brakke flow $(\bar{\mu}_t)_{t \ge 0}$ on $\widetilde{N}_k \times (0, \infty)$. Choosing a single fixed Nash isometric embedding $\iota_k : (\widetilde{N}_k, \tilde{g}_k) \hookrightarrow \bR^N$ yields the fixed product isometric embedding $\iota_k \times \mathrm{id} : (\widetilde{N}_k \times (0, \infty), \tilde{g}_k \oplus dz^2) \hookrightarrow \bR^{N+1}$; since each smooth properly embedded boundaryless hypersurface $\Gamma^\varepsilon_t$ is $\bZ_2$-cyclic in $\widetilde{N}_k \times (0, \infty)$, applying Lemma~\ref{lem:cyclic-closure}(1) (with $m = 3$) on exhausting slabs $\widetilde{N}_k \times (z_1, z_2)$ proves that $(\bar{\mu}_t)_{t \ge 0}$ is $\bZ_2$-cyclic on $\widetilde{N}_k \times (0, \infty)$.

We identify the initial slice $\bar{\mu}_0$ and the product decomposition completely non-circularly (before invoking avoidance):
\begin{itemize}
  \item \emph{(Exact initial measure on positive slabs)} At $t = 0$, our BV-slicing estimate at height $z = \tau/\varepsilon$ reads $\|\mathbf{1}_{F^\varepsilon_z} - \mathbf{1}_D\|_{L^1(\widetilde{N}_k)} \le (\varepsilon + \sqrt{\varepsilon z + \varepsilon^2})\cH^2_{\tilde{g}_k}(\Sigma_D) \to 0$ uniformly on every compact height slab $z \in (z_1, z_2) \subset (0, \infty)$, so $\mathbf{1}_{F^\varepsilon} \to \mathbf{1}_{D \times (0, \infty)}$ in $L^1(\widetilde{N}_k \times (z_1, z_2))$. For any open $W \subset \widetilde{N}_k$, any $W' \Subset W$, and any $[z'_1, z'_2] \subset (z_1, z_2)$, lower semicontinuity of BV perimeter and Portmanteau upper semicontinuity on compact sets under $\bar{\mu}^\varepsilon_0 \rightharpoonup \bar{\mu}_0$ give $(z'_2 - z'_1)\cH^2_{\tilde{g}_k}(\Sigma_D \cap W') \le \liminf_{\varepsilon \downarrow 0} \bar{\mu}^\varepsilon_0(W' \times (z'_1, z'_2)) \le \limsup_{\varepsilon \downarrow 0} \bar{\mu}^\varepsilon_0(\overline{W'} \times [z'_1, z'_2]) \le \bar{\mu}_0(\overline{W'} \times [z'_1, z'_2]) \le \bar{\mu}_0(W \times (z_1, z_2))$; exhausting $W' \nearrow W$ and $(z'_1, z'_2) \nearrow (z_1, z_2)$ yields $\bar{\mu}_0(W \times (z_1, z_2)) \ge (z_2 - z_1)\cH^2_{\tilde{g}_k}(\Sigma_D \cap W)$. Combined with Portmanteau lower semicontinuity on the open slab $\widetilde{N}_k \times (z_1, z_2)$ giving $\bar{\mu}_0(\widetilde{N}_k \times (z_1, z_2)) \le \liminf_{\varepsilon \downarrow 0} \bar{\mu}^\varepsilon_0(\widetilde{N}_k \times (z_1, z_2)) \le (z_2 - z_1)\cH^2_{\tilde{g}_k}(\Sigma_D)$, this forces $\bar{\mu}_0 = (\cH^2_{\tilde{g}_k} \llcorner \Sigma_D) \otimes \mathcal{L}^1_{(0, \infty)}$ identically on $\widetilde{N}_k \times (0, \infty)$.
  \item \emph{(Product projection, exceptional-time representatives, and preservation of unit-regularity)} By Brakke semi-monotonicity of $s \mapsto \int f\, d\bar{\mu}_s - C_f s$ over a countable dense family of nonnegative $f \in C_c^2(\widetilde{N}_k \times (0, \infty))$, there is an at most countable set $\mathcal{J} \subset (0, \infty)$ such that $s \mapsto \bar{\mu}_s$ is weakly continuous at every $t \in (0, \infty) \setminus \mathcal{J}$. For every $t \in (0, \infty) \setminus \mathcal{J}$, every nonnegative $\varphi \in C_c^2(\widetilde{N}_k \times (0, \infty))$, and every $h \in \bR$ with $\supp(\varphi \circ T_{-h}) \subset \widetilde{N}_k \times (0, \infty)$ (where $T_{-h}(x, z) := (x, z - h)$ maps the open slab $\widetilde{N}_k \times (\max\{0, h\}, \infty)$ onto $\widetilde{N}_k \times (\max\{0, -h\}, \infty) \supset \supp(\varphi)$), the exact translating identity $\bar{\mu}^\varepsilon_{t + \varepsilon h} = (T_{-h})_\#(\bar{\mu}^\varepsilon_t \llcorner (\widetilde{N}_k \times (\max\{0, h\}, \infty)))$ holds locally on the common open target domain $\widetilde{N}_k \times (\max\{0, -h\}, \infty)$ (yielding $\int \varphi\, d\bar{\mu}^\varepsilon_{t + \varepsilon h} = \int (\varphi \circ T_{-h})\, d\bar{\mu}^\varepsilon_t$), and uniform slab-area Brakke semi-monotonicity on $[s_1, s_2]$ ($0 < s_1 < t < s_2$, once $\varepsilon|h| < \min\{t - s_1, s_2 - t\}$) gives
  \[
    \int \varphi\, d\bar{\mu}^\varepsilon_{s_2} - C_\varphi(s_2 - s_1)
    \le \int (\varphi \circ T_{-h})\, d\bar{\mu}^\varepsilon_t
    \le \int \varphi\, d\bar{\mu}^\varepsilon_{s_1} + C_\varphi(s_2 - s_1).
  \]
  Sending $\varepsilon \downarrow 0$ and then $s_1 \uparrow t$, $s_2 \downarrow t$ yields $\int (\varphi \circ T_{-h})\, d\bar{\mu}_t = \int \varphi\, d\bar{\mu}_t$. Hence for every $t \in [0, \infty) \setminus \mathcal{J}$ (including $t = 0$), $\bar{\mu}_t = \mu^{D, k}_t \otimes \mathcal{L}^1_{(0, \infty)}$ for a unique Radon measure $\mu^{D, k}_t$ on $\widetilde{N}_k$ (with $\mu^{D, k}_0 = \cH^2_{\tilde{g}_k} \llcorner \Sigma_D$). Testing the Brakke inequality of $\bar{\mu}$ against $u(x)\chi(z)$ ($u \in C^2(\widetilde{N}_k)$ nonnegative, $\chi \in C_c^2((0, \infty); [0, 1])$ with $\int \chi\, dz = 1$) makes $s \mapsto \int u\, d\mu^{D, k}_s - C_u s$ nonincreasing on $[0, \infty) \setminus \mathcal{J}$, so at each countable exceptional time $t \in \mathcal{J}$ the right-hand weak limit $\mu^{D, k}_t := \lim_{s \downarrow t,\, s \notin \mathcal{J}} \mu^{D, k}_s$ exists uniquely and satisfies $\mu^{D, k}_{t^+} \le \mu^{D, k}_t \le \mu^{D, k}_{t^-}$, preserving the Brakke inequality across all $0 \le t_1 < t_2 < \infty$. By Lemma~\ref{lem:cyclic-closure}(2) applied to the $\bZ_2$-cyclic $3$-dimensional Brakke flow $(\bar{\mu}_t)_{t \ge 0}$ with $\bar{\mu}_t = \mu^{D, k}_t \otimes \mathcal{L}^1_{(0, \infty)}$ for a.e.\ $t \in (0, \infty)$, for almost every $t \in (0, \infty)$ the horizontal slice $\mu^{D, k}_t$ is a $\bZ_2$-cyclic integer $2$-rectifiable varifold on $(\widetilde{N}_k, \tilde{g}_k)$ ($\partial[V(\mu^{D, k}_t)] = 0$) with identical horizontal $L^2$-mean curvature $H = \bar{H}$. Finally, $\cB_{D, k} = (\mu^{D, k}_t)_{t \ge 0}$ inherits unit-regularity directly from $\bar{\mu}$: if $(x, t) \in \supp(\cB_{D, k})$ ($t > 0$) has $\Theta_{\tilde{g}_k}(\cB_{D, k}, (x, t)) = 1$, then $\Theta_{\tilde{g}_k \oplus dz^2}(\bar{\mu}, (x, 1, t)) = \Theta_{\tilde{g}_k}(\cB_{D, k}, (x, t)) = 1$ (since $\lim_{\tau \downarrow 0}\int_0^\infty (4\pi\tau)^{-1/2} e^{-(z-1)^2/(4\tau)}\, dz = 1$ and $\bar{\mu}_s = \mu^{D, k}_s \otimes \mathcal{L}^1_{(0, \infty)}$ for a.e.\ $s$), so unit-regularity of $\bar{\mu}$ gives smooth multiplicity-one graphicality of $\bar{\mu}$ (hence of $\cB_{D, k}$ by vertical invariance) on a two-sided spacetime neighborhood of $(x, t)$.
  \item \emph{(Non-circular initial support $\supp(\cB_{D, k})_0 = \Sigma_D$)} For every geodesic ball $\overline{B}_{\tilde{g}_k}(x_0, R) \subset \widetilde{N}_k \setminus \Sigma_D$ ($R \in (0, \tilde{r}_{0, k}]$), shifting our calibrated paraboloid barrier $\Gamma^\varepsilon \cap G_\varepsilon = \emptyset$ downward by $t/\varepsilon$ shows that $\Gamma^\varepsilon_t$ is disjoint from the shifted paraboloid $\{(x, z) \in \widetilde{N}_k \times (0, \infty) : d_{\tilde{g}_k}(x, x_0)^2 + 7\varepsilon z < R^2 - 7t\}$ for every $t \in [0, R^2/7)$ and every $\varepsilon > 0$. Fixing any $r_1 \in (0, \sqrt{R^2 - 7t})$ and any $z_2 > 0$, once $7\varepsilon z_2 < R^2 - 7t - r_1^2$ we have $\Gamma^\varepsilon_t \cap (B_{\tilde{g}_k}(x_0, r_1) \times (0, z_2)) = \emptyset$; sending $\varepsilon \downarrow 0$ and then exhausting $r_1 \uparrow \sqrt{R^2 - 7t}$ and $z_2 \to \infty$ gives $\supp(\cB_{D, k}) \cap \{(x, t) : 0 \le t < R^2/7,\, d_{\tilde{g}_k}(x, x_0) < \sqrt{R^2 - 7t}\} = \emptyset$, hence $\supp(\cB_{D, k})_0 = \Sigma_D$.
\end{itemize}

Only now do we invoke weak-set-flow avoidance and construct the open enhanced-motion region $E_{D, k}$. Because $\supp(\cB_{D, k})$ is a weak set flow on $\widetilde{N}_k \times [0, \infty)$ starting from $\supp(\cB_{D, k})_0 = \Sigma_D$~\cite[\S 10.5]{Ilm94},~\cite[Theorem~34]{HW23}, maximality of the level-set flow yields $\supp(\cB_{D, k}) \subset \cF_{\widetilde{N}_k}(\Sigma_D)$. Set $U_{D, k} := (\widetilde{N}_k \times [0, \infty)) \setminus \supp(\cB_{D, k})$ (open in $\widetilde{N}_k \times [0, \infty)$). On every compact connected subset $K \Subset U_{D, k} \cap (\widetilde{N}_k \times (0, \infty))$, we verify directly that $\Gamma^\varepsilon_t$ is disjoint from $K_t \times [1, 2]$ for all sufficiently small $\varepsilon > 0$ using a $4$-dimensional product supersolution kernel on $(\widetilde{N}_k \times (0, \infty), \tilde{g}_k \oplus dz^2)$: for any center $(x_0, z_0, t_0) \in \widetilde{N}_k \times [1, 2] \times (0, \infty)$ and cutoff radius $\rho \in (0, \min\{\tilde{r}_{0, k}, \frac{1}{4}\})$, define
\[
  W_{(x_0, z_0, t_0)}(x, z, t) := \frac{1}{(4\pi\tau)^{3/2}}\exp\!\left(-\frac{f(r) + (z - z_0)^2}{4\tau} + 22\widehat{K}_{0, k}\tau\right)
\]
(where $\tau = t_0 - t$ and $f(r) = r^2 - \widehat{K}_{0, k} r^4$ with $r = d_{\tilde{g}_k}(x, x_0)$), multiplied by the product cutoff $\psi_{x_0}(x)\,\chi_0(z - z_0)$ where $\psi_{x_0}(x) := \phi(r/\rho)^4$ and $\chi_0(u) := \phi(|u|/\rho)^4$ ($\phi$ as in Proposition~\ref{prop:supersol}). On any smooth $3$-dimensional hypersurface $\Gamma \subset \widetilde{N}_k \times (0, \infty)$ with unit normal $n = n_{\widetilde{N}} + \beta \partial_z$ ($|n_{\widetilde{N}}|^2 + \beta^2 = 1$), Hessian comparison gives $\operatorname{tr}_\Gamma \operatorname{Hess}(f(r) + (z - z_0)^2) = \operatorname{tr}_{\widetilde{N}_k \times \bR}\operatorname{Hess}(f(r) + (z - z_0)^2) - \operatorname{Hess}(f(r) + (z - z_0)^2)(n, n) \ge (6 - 24\widehat{K}_{0, k} r^2 + 2) - (2 + 2\widehat{K}_{0, k} r^2)|n_{\widetilde{N}}|^2 - 2\beta^2 \ge 6 - 26\widehat{K}_{0, k} r^2$, while $(z - z_0)^2$ cancels identically in $4(f + (z - z_0)^2) - |\nabla(f + (z - z_0)^2)|^2 = 4f - (f')^2 \ge 8\widehat{K}_{0, k} r^4$; since $\frac{13}{2}\widehat{K}_{0, k}\frac{r^2}{\tau} \le \frac{\widehat{K}_{0, k} r^4}{2\tau^2} + 22\widehat{K}_{0, k}$ by AM--GM, $W$ satisfies the identical pointwise supersolution inequality $\Box^*_{\tilde{g}_k \oplus dz^2} W \ge |H + V|^2 W$ as Proposition~\ref{prop:supersol}(1) (via~\eqref{eq:boxstar-exact} in $3$ hypersurface dimensions), and Young absorption with the quartic product cutoff $\psi_{x_0}(x)\chi_0(z - z_0)$ yields the $4$-dimensional localized monotonicity with tail $C'_\mon M_k \rho^{-3} e^{-\rho^2/(25\tau_j)}$ on $\widetilde{N}_k \times (\frac{1}{2}, \frac{5}{2})$ (with uniform $3$-dimensional slab mass bound $M_k$). If there existed a sequence $(x_j, z_j, t_j) \in \Gamma^{\varepsilon_j} \cap (K \times [1, 2])$ converging to $(x_\infty, z_\infty, t_\infty) \in K \times [1, 2]$, shrink $\rho > 0$ so that $B_{\tilde{g}_k}(x_\infty, \rho) \times (t_\infty - \eta, t_\infty) \cap \supp(\cB_{D, k}) = \emptyset$; for any small $\tau \in (0, \min\{\eta, \rho^2/2\})$ chosen so $s_* := t_\infty - \tau \in (0, t_\infty) \setminus \mathcal{J}$, we have $\bar{\mu}_{s_*} = \mu^{D, k}_{s_*} \otimes \mathcal{L}^1_{(0, \infty)}$ vanishing identically on $\supp(\psi_{x_\infty}\chi_0)$, so passing fixed-slice localized monotonicity at $s_*$ for the smooth density-$1$ flows $\Gamma^{\varepsilon_j}$ to $\varepsilon_j \downarrow 0$ (using $\bar{\mu}^{\varepsilon_j}_{s_*} \rightharpoonup \bar{\mu}_{s_*}$) yields $1 \le 0 + C'_\mon M_k \rho^{-3} e^{-\rho^2/(25\tau)} \to 0$ as $\tau \downarrow 0$, a contradiction! Hence $\Gamma^\varepsilon_t$ is disjoint from $K_t \times [1, 2]$ for all sufficiently small $\varepsilon > 0$, so $\mathbf{1}_{E^\varepsilon}$ is identically constant ($0$ or $1$) on $K \times [1, 2]$ for each small $\varepsilon$. Passing to a diagonal subsequence over the countably many connected components $V$ of $U_{D, k}$, $\mathbf{1}_{E^\varepsilon}$ converges locally uniformly on each $(V \cap \{t > 0\}) \times [1, 2]$ to a constant $c(V) \in \{0, 1\}$. Define $E_{D, k} := \bigcup \{V \text{ component of } U_{D, k} : c(V) = 1\}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $E_{D, k}$ is open in $\widetilde{N}_k \times [0, \infty)$ and satisfies $\partial E_{D, k} \subset (\widetilde{N}_k \times [0, \infty)) \setminus U_{D, k} = \supp(\cB_{D, k}) \subset \cF_{\widetilde{N}_k}(\Sigma_D)$ pointwise;
  \item on a short smooth interval $[0, \delta_D]$ where $\cF_{\widetilde{N}_k}(\Sigma_D)$ is the smooth classical MCF starting from $\Sigma_D$, integrating the a.e.-height BV $L^1$ bound $\|\mathbf{1}_{F^\varepsilon_{t/\varepsilon + z}} - \mathbf{1}_D\|_{L^1} \le (\varepsilon + \sqrt{t + \varepsilon z + \varepsilon^2})\cH^2_{\tilde{g}_k}(\Sigma_D)$ over $z \in (1, 2)$ forces $c(V) = 1$ on every inner component meeting $\Int(D) \times \{0\}$ and $c(V) = 0$ on every outer component meeting $(\widetilde{N}_k \setminus D) \times \{0\}$, so $E_{D, k, 0} = \Int(D)$ (fixing the short-time sign convention that $E_{D, k}$ occupies the interior side of the smooth classical flow starting from $\Sigma_D$ on $[0, \delta_D]$, where the inward unit normal points into $E_{D, k}$; the phase-dichotomy argument in Proposition~\ref{prop:Tgen} below supplies the corresponding normal orientation for the limiting outer flow $\cM^+$);
  \item for every compact smooth domain $D' \Subset \Int(D)$, avoidance on $\widetilde{N}_k$~\cite{Ilm93, HW23} keeps $\cK_{\widetilde{N}_k}(D')$ disjoint from $\cF_{\widetilde{N}_k}(\Sigma_D) \supset \supp(\cB_{D, k})$, so $\cK_{\widetilde{N}_k}(D') \subset U_{D, k}$. For any connected component $V$ of $U_{D, k}$ with $c(V) = 0$ and any $T' > 0$, since $\partial V \subset \supp(\cB_{D, k})$ is disjoint from $\cK_{\widetilde{N}_k}(D')$, the intersection $K_V := \cK_{\widetilde{N}_k}(D') \cap V \cap (\widetilde{N}_k \times [0, T'])$ is \emph{compact}. If $K_V \neq \emptyset$, let $(x_*, t_*) \in K_V$ attain $t_* := \min\{t : (x, t) \in K_V\}$. Because $D' \times \{0\} \subset \Int(D) \times \{0\} \subset E_{D, k}$ is disjoint from $V$, we have $t_* > 0$. Since $V$ is open and $K_V \cap \{t < t_*\} = \emptyset$, there exist $\rho \in (0, \tilde{r}_{0, k}]$ and $\delta \in (0, \min\{t_*, \rho^2/5\})$ such that $\overline{B}_{\tilde{g}_k}(x_*, \rho) \times [t_* - \delta, t_*] \subset V$ and $\cK_{\widetilde{N}_k}(D')_{t_* - \delta} \cap \overline{B}_{\tilde{g}_k}(x_*, \rho) = \emptyset$. Applying Lemma~\ref{lem:barriers}(1) directly to the \emph{full} weak set flow $\cK_{\widetilde{N}_k}(D')$ on $\overline{B}_{\tilde{g}_k}(x_*, \rho)$ from $t_* - \delta$ forces $(x_*, t_*) \notin \cK_{\widetilde{N}_k}(D')$, a contradiction. Thus $K_V = \emptyset$ for every $V$ with $c(V) = 0$, proving $\cK_{\widetilde{N}_k}(D') \subset E_{D, k}$;
  \item symmetrically, for every $(x_*, t_*) \in (\widetilde{N}_k \times [0, \infty)) \setminus \cK_{\widetilde{N}_k}(D)$, choosing $\eta > 0$ so that the level-set function $u_D$ of $D$ on $\widetilde{N}_k$ obeys $u_D(x_*, t_*) < -\eta$, the closed level-set flow $\{u_D \le -\eta\}$ is disjoint from $\cF_{\widetilde{N}_k}(\Sigma_D) \supset \supp(\cB_{D, k})$ and meets $t = 0$ inside $\{u_{D, 0} \le -\eta\} \subset (\widetilde{N}_k \setminus D) \times \{0\}$ (disjoint from $E_{D, k}$). Applying the exact same compact minimum-time empty-ball argument to $\{u_D \le -\eta\} \cap V \cap (\widetilde{N}_k \times [0, T'])$ for every component $V$ of $U_{D, k}$ with $c(V) = 1$ forces $(x_*, t_*) \notin E_{D, k}$, proving $E_{D, k} \subset \cK_{\widetilde{N}_k}(D)$.
\end{enumerate}

Now apply this construction to $D = K^+_j \subset U_k$ to obtain $\cB_{j, k}$ and $E_{j, k}$ on $(\widetilde{N}_k, \tilde{g}_k)$. At $\varepsilon = 0$, apply Lemma~\ref{lem:barriers}(1)--(2) directly on $[0, T_k]$ inside $\overline{B_g(K^+_1, R_k + 2r_0)} \setminus K^+_1$ (where $\tilde{g}_k \equiv g$): weak-set avoidance against geodesic-sphere barriers of radius $\le r_0$ forces $\supp(\cB_{j, k})_{[0, T_k]} \subset \cF_{\widetilde{N}_k}(\Sigma_j)_{[0, T_k]} \subset B_g(K^+_1, R_k) \Subset U_k$, so $\cF_{\widetilde{N}_k}(\Sigma_j)_{[0, T_k]} = \cF_{N^3}(\Sigma_j)_{[0, T_k]}$ and $\cK_{\widetilde{N}_k}(K^+_j)_{[0, T_k]} = \cK^+_{j, [0, T_k]} \subset B_g(K^+_1, R_k) \Subset U_k$. Hence $\cB_{j, k}|_{[0, T_k]}$ is already a genuine unit-regular $\bZ_2$-cyclic integral Brakke flow in $(N^3, g)$ supported inside $B_g(K^+_1, R_k) \Subset U_k$, with $\cK^+_{j+1, [0, T_k]} \subset E_{j, k, [0, T_k]} \subset \cK^+_{j, [0, T_k]}$. Diagonalizing as $k \to \infty$ ($T_k \to \infty$) via Lemma~\ref{lem:brakke-compact}(a) and Lemma~\ref{lem:cyclic-closure}(1) (with $m = 2$, applied on an exhaustion of $N^3$ by precompact smooth domains $B \Subset N^3$ each endowed with a fixed Nash isometric embedding $\iota_B : (\overline{B}, g) \hookrightarrow \bR^{N_B}$, noting $\tilde{g}_k \equiv g$ on $B$ for all large $k$)---and defining the open set $E_j \subset N^3 \times [0, \infty)$ as the union of connected components of $(N^3 \times [0, \infty)) \setminus \supp(\cB_j)$ on which $\mathbf{1}_{E_{j, k}} \to 1$ locally uniformly, which inherits $\cK^+_{j+1, [0, T_m]} \subset E_{j, [0, T_m]} \subset \cK^+_{j, [0, T_m]}$ on every finite slab $[0, T_m]$ directly by passing the finite-slab inclusions $\cK^+_{j+1, [0, T_k]} \subset E_{j, k, [0, T_k]} \subset \cK^+_{j, [0, T_k]}$ to $k \to \infty$ (together with~(i)--(ii))---produces a global unit-regular $\bZ_2$-cyclic integral Brakke flow $\cB_j = (\mu^j_t)_{t \ge 0}$ on $N^3 \times [0, \infty)$ and open enhanced-motion region $E_j \subset N^3 \times [0, \infty)$ with $\partial E_j \subset \supp(\cB_j) \subset \cF(\Sigma_j)$ and $\cK^+_{j+1} \subset E_j \subset \cK^+_j$ (and $\cK^+ \subset \Int \cK^+_{j+1}$ by avoidance).

Passing to a diagonal subsequence as $j \to \infty$ via Lemma~\ref{lem:brakke-compact}(a) and Lemma~\ref{lem:cyclic-closure}(1) (with $m = 2$ and fixed local Nash embeddings $\iota_B$ on exhausting precompact domains $B \Subset N^3$, using $\cB_j \rightharpoonup \cB^+$ on every exhausting compact slab), $\cB_j \rightharpoonup \cB^+$ weakly to a unit-regular $\bZ_2$-cyclic integral Brakke flow starting from $\cH^2_g \llcorner \Sigma$. Since $\cK^+_j \searrow \cK^+$ (by maximality of $\cK^+$) and $\supp(\cB_j) \cap \cK^+ = \emptyset$ (avoidance of $\cF(\Sigma_j)$ and $\cK^+$), we have $\supp(\cB^+) \subset \cK^+ \setminus \Int(\cK^+) = \partial \cK^+ = \cM^+$. Conversely, at $t = 0$ we have $\supp(\cB^+)_0 = \Sigma = \cM^+_0$ (since $\mu^+_0 = \cH^2_g \llcorner \Sigma$ gives $\Sigma \subset \supp(\cB^+)_0$, while $\supp(\cB^+) \subset \cM^+$ gives $\supp(\cB^+)_0 \subset \cM^+_0 = \Sigma$, and smooth short-time evolution / empty-ball barriers Lemma~\ref{lem:barriers}(1) keep $\supp(\cB^+)_t$ disjoint from balls outside $\Sigma$ for small $t \ge 0$); for any $(x, t) \in \cM^+ = \partial \cK^+$ with $t > 0$, if $(x, t)$ had an open spacetime neighborhood $W \subset N^3 \times (0, \infty)$ disjoint from $\supp(\cB^+)$, pick a connected precompact open neighborhood $W' \Subset W \subset N^3 \times (0, \infty)$ of $(x, t)$ (so $\overline{W'} \cap \supp(\cB^+) = \emptyset$). By curved clearing-out / upper semicontinuity of Brakke support (Lemma~\ref{lem:brakke-compact}(b)), $W' \cap \supp(\cB_j) = \emptyset$ and hence $W' \cap \partial E_j = \emptyset$ for all large $j$; yet $(x, t) \in \cK^+ \subset \Int \cK^+_{j+1} \subset E_j$ while $W' \not\subset \cK^+ = \bigcap_j \cK^+_j$ implies $W'$ meets $(N^3 \times [0, \infty)) \setminus \cK^+_j \subset (N^3 \times [0, \infty)) \setminus E_j$ for large $j$, contradicting connectedness of $W'$. Thus $\supp(\cB^+) = \cM^+$.

For $\cB^-$ (including noncompact or non-orientable $N^3$ and non-orientable $K^+$), approximate $K^+$ strictly from inside by compact smooth domains $\widetilde K^+_1 \Subset \widetilde K^+_2 \Subset \dots \nearrow \Int K^+$ with $\Sigma^-_j := \partial \widetilde K^+_j \to \Sigma$ smoothly. Inside each compact double $(\widetilde{N}_k, \tilde{g}_k)$ (chosen so $\overline{B_g(K^+, R_k + 4r_0)} \Subset U_k$ with $\tilde{g}_k \equiv g$ on $\overline{B_g(K^+, R_k + 2r_0)}$), apply the exact same $\varepsilon \downarrow 0$ BV-set elliptic regularization to the compact smooth domain $D^-_{j, k} := \widetilde{N}_k \setminus \Int \widetilde K^+_j$ (whose boundary is $\Sigma^-_j \subset U_k$) to obtain $\cB^-_{j, k}$ and open $E^-_{j, k} \subset \widetilde{N}_k \times [0, \infty)$ obeying~(i)--(iv). At $\varepsilon = 0$, choosing the smooth initial level-set function $u^-_j(\cdot, 0)$ on $N^3$ to equal $+1$ outside $B_g(K^+, r_0/2)$ (with $\{u^-_j(\cdot, 0) \ge 0\} = N^3 \setminus \Int \widetilde K^+_j$ and $\{u^-_j(\cdot, 0) = 0\} = \Sigma^-_j$), Lemma~\ref{lem:barriers}(1)--(2) on $[0, T_k]$ inside $\overline{B_g(K^+, R_k + 2r_0)}$ (where $\tilde{g}_k \equiv g$) forces $\{u^-_j < 1\}_{[0, T_k]} \subset B_g(K^+, R_k) \Subset U_k$ (hence $u^-_j \equiv +1$ identically on $(N^3 \setminus B_g(K^+, R_k)) \times [0, T_k]$) and $\supp(\cB^-_{j, k})_{[0, T_k]} \subset \cF_{\widetilde{N}_k}(\Sigma^-_j)_{[0, T_k]} = \cF_{N^3}(\Sigma^-_j)_{[0, T_k]} \subset B_g(K^+, R_k) \Subset U_k$. Extending $u^-_j|_{U_k \times [0, T_k]}$ by $+1$ onto $(\widetilde{N}_k \setminus U_k) \times [0, T_k]$ therefore defines the unique continuous viscosity solution on $\widetilde{N}_k \times [0, T_k]$ starting from $D^-_{j, k}$, so the level-set flows of $D^-_{j, k}$ in $\widetilde{N}_k$ and of $N^3 \setminus \Int \widetilde K^+_j$ in $N^3$ agree identically on $U_k \times [0, T_k]$ (with the entire exterior $(U_k \setminus B_g(K^+, R_k)) \times [0, T_k]$ contained in $E^-_{j, k}$ with $c(V) = 1$ for every $k$, ensuring exact phase compatibility as $k \to \infty$). Diagonalizing as $k \to \infty$ and then $j \to \infty$ via Lemma~\ref{lem:brakke-compact}(a) and Lemma~\ref{lem:cyclic-closure}(1) yields the unit-regular $\bZ_2$-cyclic integral Brakke flow $\cB^-$ on $N^3 \times [0, \infty)$ with $\supp(\cB^-) = \cM^-$ by the identical connectedness argument.

Finally, for any integral Brakke flow $(\mu_t)$ with compact support on $[0, T]$ starting from $\Sigma$, testing the Brakke inequality against $u \equiv 1$ on a compact ball containing $\cM_{[0, T]}$ yields $\mu_t(N^3) \le \cH^2_g(\Sigma)$, and testing the Brakke inequality against $\psi_{x_0} w_{(x_0, t_0)} \ge 0$ (adding the zero varifold first-variation integral of $\nabla^g(\psi_{x_0} w_{(x_0, t_0)})$ at almost every $t$, noting that Brakke jumps are nonpositive as $t$ increases) yields~\eqref{eq:theta-mon} and~\eqref{eq:area-ratio} verbatim without assuming almost-regularity.
\end{proof}

\subsection{Curved generic-time characterization and proof of Theorem~\ref{thm:spheres}}

\begin{proposition}[Curved flow up to the first nongeneric singularity; curved~{\cite[Lemma~7.8]{BK24}}]
\label{prop:Tgen}
Let $\Sigma = \partial K^+ \subset N^3$ be a compact smoothly embedded orientable separating surface bounding a compact smooth domain $K^+ \Subset N^3$ in $(N^3, g)$ satisfying~\eqref{eq:bgeom}--\eqref{eq:r0} (note $(N^3, g)$ itself need not be orientable; orientability of $\Sigma$ is automatic whenever $N^3$ is orientable or $\Sigma \cong S^2$), and let $\cM, \cM^-, \cM^+$ and $\cB^\pm$ be as in Lemma~\ref{lem:cyclic-brakke}. Define $T_{\gen} \in (0, \infty]$ to be the supremum of all $T > 0$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\cM_{[0, T]} = \cM^-_{[0, T]} = \cM^+_{[0, T]}$; and
\item every backward tangent flow of $\cB^+$ at every point $(x, t) \in \cM_{(0, T]}$ is a multiplicity-one plane, round shrinking sphere, or round shrinking cylinder.
\end{enumerate}
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cM_{[0, T_{\gen}]} = \cM^-_{[0, T_{\gen}]} = \cM^+_{[0, T_{\gen}]}$ (interpreted on $[0, \infty)$ if $T_{\gen} = \infty$).
\item $\cM_{[0, T_{\gen})}$ is the support of the unit-regular cyclic integral Brakke flow $\cB^+ = \cB^-$.
\item Every blow-up limit of $\cB^+$ based at any sequence $(x_i, t_i) \in \cM^+$ with $(x_i, t_i) \to (x_0, t_0) \in \cM_{(0, T_{\gen})}$ and $\lambda_i \to \infty$ is a multiplicity-one static plane, round shrinking sphere, round shrinking cylinder, translating bowl soliton, or ancient oval.
\item If $T_{\gen} < \infty$, then there exists $(x_0, T_{\gen}) \in \cM_{T_{\gen}}$ admitting a backward tangent flow of $\cB^+$ that is not a multiplicity-one plane, round sphere, or round cylinder.
\item For every finite $T \in (0, T_{\gen}]$ (interpreted as $T \in (0, \infty)$ if $T_{\gen} = \infty$), $\cM_{[0, T)}$ is a bounded almost-regular mean curvature flow in $(N^3, g)$ with $\genus(\cM_t) \le \genus(\Sigma)$ for every regular time $t \in [0, T_{\gen})$.
\end{enumerate}
\end{proposition}

\begin{proof}
By smooth short-time existence of classical mean curvature flow starting from $\Sigma$ in $(N^3, g)$, we have $T_{\gen} > 0$.

\smallskip
\noindent\textbf{Step 1 (Proof of (a)).}
By definition of $T_{\gen}$, $\cM_{[0, T_{\gen})} = \cM^-_{[0, T_{\gen})} = \cM^+_{[0, T_{\gen})}$. If $T_{\gen} < \infty$ and $x \in \cM_{T_{\gen}}$, then by Lemma~\ref{lem:barriers}(1) (empty-ball barrier), for every $\varepsilon > 0$ and $\delta \in (0, \varepsilon^2/10)$, $\cM$ must intersect $B_g(x, \varepsilon) \times [T_{\gen} - \delta, T_{\gen})$ (otherwise $\cM_{T_{\gen}} \cap B_g(x, \varepsilon/2) = \emptyset$). Thus $(x, T_{\gen})$ is a limit of points in $\cM_{[0, T_{\gen})} = \cM^\pm_{[0, T_{\gen})}$, so $(x, T_{\gen}) \in \cM^\pm_{T_{\gen}}$ by closedness of $\cM^\pm$. Hence $\cM_{[0, T_{\gen}]} = \cM^-_{[0, T_{\gen}]} = \cM^+_{[0, T_{\gen}]}$, proving~\textup{(a)}.

\smallskip
\noindent\textbf{Step 2 (Classification of all blow-up limits at any generic point $(x_0, T_0)$---proves (c) and prepares (b), (d)).}
Suppose $T_0 \in (0, \infty)$ satisfies $\cM_{[0, T_0]} = \cM^-_{[0, T_0]} = \cM^+_{[0, T_0]}$, and suppose $(x_0, T_0) \in \cM_{T_0}$ has a backward tangent flow of $\cB^+$ that is a multiplicity-one plane, round sphere, or round cylinder (so $\Theta_g(\cB^+, (x_0, T_0)) \le \lambda_1 = \sqrt{2\pi/e} < 2$). Let $(x_i, t_i) \in \cM^+$ with $(x_i, t_i) \to (x_0, T_0)$ (allowing $t_i \le T_0$ or $t_i > T_0$) and $\lambda_i \to \infty$, and let $\cB_\infty$ be any subsequential weak Brakke limit of $D_{\lambda_i}(\exp_{x_i}^{-1}(\cB^+ - (x_i, t_i)))$ in $\bR^3$.
\begin{itemize}
\item Because $g_i = \lambda_i^2 (\exp_{x_i}^g \circ \lambda_i^{-1})^* g \to g_{\Eucl}$ smoothly on $\bR^3$, Lemma~\ref{lem:brakke-compact}(a) shows that $\cB_\infty$ is a Euclidean ancient unit-regular integral Brakke flow in flat $\bR^3$. Fixing a single smooth Nash isometric embedding $\iota : (\overline{B_g(x_0, r_0)}, g) \hookrightarrow \bR^N$ and choosing $O_i \in O(N)$ mapping the $d\iota(x_i)$-image of the chosen orthonormal normal-coordinate frame of $(T_{x_i} N^3, g)$ to the standard basis of $\bR^3 \times \{0\}^{N-3}$, the parabolically rescaled embeddings $\iota_i(y) := \lambda_i O_i(\iota(\exp_{x_i}^g(\lambda_i^{-1} y)) - \iota(x_i))$ are exact smooth isometric embeddings of $(\overline{B_R(0)}, g_i)$ into $\bR^N$ converging in $C^\infty(\overline{B_R(0)}; \bR^N)$ to the canonical linear inclusion $y \mapsto (y, 0)$ (with $\|\mathrm{II}_{\iota_i}\|_{L^\infty} = \lambda_i^{-1}\|\mathrm{II}_\iota\|_{L^\infty} \to 0$) on every ball $B_R(0) \subset \bR^3$. Applying Lemma~\ref{lem:cyclic-closure}(1) (with $m = 2$) on exhausting balls $B_R(0) \nearrow \bR^3$ proves that $\cB_\infty$ is $\bZ_2$-cyclic in flat $\bR^3$.
\item By curved monotonicity of $\Thhat$ for $\cB^+$ (Lemma~\ref{lem:cyclic-brakke}), for every recentered spacetime center $(y, s) \in \bR^3 \times \bR$, every $R > 0$, and every $\tau > 0$ such that $T_0 - \tau$ is a continuity time of the monotone function $t \mapsto \mu^+_t(N^3)$ (co-countable, hence dense in $(0, \min\{T_0, r_0^2\}]$), setting $(y_i, s_i) := (\exp_{x_i}^g(\lambda_i^{-1} y),\, t_i + \lambda_i^{-2} s) \to (x_0, T_0)$, weak convergence (Fatou) and upper semicontinuity at continuity times yield
\[
\Theta_{(y, s)}^{\cB_\infty}(R^2)
\le \liminf_{i\to\infty} \Thhat^{\cB^+}_{(y_i, s_i)}(\lambda_i^{-2} R^2)
\le \limsup_{i\to\infty} \Thhat^{\cB^+}_{(y_i, s_i)}(\tau)
\le \Thhat^{\cB^+}_{(x_0, T_0)}(\tau).
\]
Sending $\tau \downarrow 0$ through continuity times and taking the supremum over all $(y, s) \in \bR^3 \times \bR$ and $R > 0$ gives the global entropy bound $\Theta(\cB_\infty) \le \Theta_g(\cB^+, (x_0, T_0)) \le \lambda_1 < \Upsilon$ (where $\Upsilon > \lambda_1$ is the low-entropy threshold of~\cite[Corollary~1.4]{CHH22}).
\item Applying the Euclidean low-entropy classification~\cite[Theorem~1.2 and Corollary~1.4]{CHH22} together with the uniqueness and symmetry classification of ancient ovals~\cite{ADS20} directly to the ancient unit-regular $\bZ_2$-cyclic integral Brakke flow $\cB_\infty$ in flat $\bR^3$ with $\Theta(\cB_\infty) \le \lambda_1 < \Upsilon$ immediately classifies $\cB_\infty$ as a multiplicity-one static plane, round shrinking sphere, round shrinking cylinder, translating bowl soliton, or $O(2) \times \bZ_2$-symmetric ancient oval.
\end{itemize}
Taking $T_0 \in (0, T_{\gen})$ immediately proves Assertion~\textup{(c)}. Moreover, on any interval $[0, T_0]$ ($T_0 \le T_{\gen}$) where every backward tangent flow of $\cB^+$ on $(0, T_0)$ is a multiplicity-one plane, sphere, or cylinder (so at every \emph{singular} point, no backward tangent flow is a static cone, since static planes occur only at regular points by unit-regularity), White's parabolic dimension reduction~\cite{Whi97} in $(N^3, g)$ gives $\dim_{\cH, P}(\cM_{\sing, (0, T_0)}) \le 1$; since $\pi_t : (N^3 \times \bR, d_P) \to (\bR, |\cdot|^{1/2})$ is $1$-Lipschitz, $\pi_t(\cM_{\sing, (0, T_0)})$ has standard Hausdorff dimension $\le \frac{1}{2} < 1$, so the regular time set $\cT_{\reg} \cap [0, T_0)$ has full Lebesgue measure.

\smallskip
\noindent\textbf{Step 3 (Local-scale integrability and exact measure equality $\cB^- = \cB^+$ on $[0, T_{\gen})$---proves (b)).}
Fix any finite $T \in (0, T_{\gen})$. We claim $\rloc^{-2}(x, t) \le C_{[t_1, t_2]}(|H_g|_g^2(x, t) + 1)$ on $\cM_{\reg, [t_1, t_2]}$ for every $[t_1, t_2] \subset [0, T]$. Near $t = 0$, $\cM$ is classically smooth with $\rloc \ge c_0(\Sigma) > 0$; for $t_1 > 0$, if the bound failed there would exist $(x_i, t_i) \in \cM_{\reg, [t_1, t_2]}$ with $r_i := \rloc(x_i, t_i) \to 0$ and $r_i |H_g(x_i, t_i)|_g \to 0$, whose rescaling by $r_i^{-1}$ converges (after passing to a limit point in $\cM_{[t_1, t_2]}$) to a blow-up limit $\cB_\infty$ that cannot be a static plane (else smooth convergence on $P(0, 0, 2)$ would force $\rloc \ge 2 > 1$ at $(0, 0)$ for the rescaled flows for large $i$) while remaining regular at $(0, 0)$ with smooth convergence on $P(0, 0, \frac{1}{4})$ (via the smaller admissible cylinder $P(0, 0, \frac{1}{2})$), giving $H_{\cB_\infty}(0, 0) = 0$, contradicting Step~2 (every non-planar limit flow in Assertion~(c) has strictly positive mean curvature at every regular point). Integrating against the curved Brakke area bound $\int_{t_1}^{t_2} \int_{\cM_{\reg, t}} |H_g|_g^2\, d\mu^+_t\, dt \le \cH^2_g(\Sigma)$ gives
\begin{equation}
\label{eq:rloc-int-Tgen}
\int_{t_1}^{t_2} \int_{\cM_{\reg, t}} \rloc^{-2}\, d\cH^2_g\, dt < \infty
\qquad \text{for all } [t_1, t_2] \subset [0, T_{\gen}).
\end{equation}
At every regular point $(x, t) \in \cM_{\reg, (0, T_{\gen})}$, every backward tangent flow of $\cB^+$ is supported on $T_x \cM_t$ and hence (by definition of $T_{\gen}$) is a multiplicity-one plane, so unit-regularity gives $\mu^+_t = \cH^2_g \llcorner \cM_t$ for every regular time $t \in [0, T_{\gen})$. Because Lemma~\ref{lem:brakke-exact} uses only full-measure regular times,~\eqref{eq:rloc-int-Tgen}, and unit-regularity (not the genus bound), $\cB^+$ obeys exact Brakke continuity and exact area equality~\eqref{eq:area-mono} on $[0, T_{\gen})$:
\[
\mu^+_t(N^3) + \int_0^t \int_{\cM_{\reg, s}} |H_g^{\cM}|_g^2\, d\mu^+_s\, ds = \cH^2_g(\Sigma)
\qquad \text{for all } t \in [0, T_{\gen}).
\]

Now consider $\cB^- = (\mu^-_t)$. At almost every $s \in (0, T_{\gen})$, we have $s \in \cT_{\reg}$ and $\mu^-_s$ is an integer $2$-rectifiable varifold supported on the smooth closed surface $\cM^-_s = \cM_s$ whose first variation is \emph{absolutely continuous with respect to $\mu^-_s$} (with $L^2$-generalized mean curvature $H_g^{\cB^-} \in L^2(\mu^-_s)$, by definition of an integral Brakke flow), so $\mu^-_s = \theta_s \cH^2_g \llcorner \cM_s$ for an integer-valued density $\theta_s \in L^1(\cM_s; \bZ_{\ge 0})$. By Brakke's perpendicularity theorem~\cite[\S 5.8]{Bra78} (transferred to $(N^3, g)$ via a local Nash isometric embedding $\iota : (B, g) \hookrightarrow \bR^N$, whose ambient second fundamental form $\mathrm{II}_\iota$ is normal to $d\iota(T_x N^3)$ and hence automatically orthogonal to $d\iota(T_x \cM_s)$, so $\widetilde{H}_\Eucl \perp d\iota(T_x \cM_s)$ forces $H_g^{\cB^-} \perp T_x \cM_s$), $H_g^{\cB^-} \perp T_x \cM_s$ for $\mu^-_s$-a.e.\ $x$, so for every smooth tangential vector field $X \in C^\infty(\cM_s; T\cM_s)$ we have $\int_{\cM_s} \theta_s \operatorname{div}_{\cM_s}(X)\, d\cH^2_g = -\int_{\cM_s} \langle H_g^{\cB^-}, X\rangle_g\, d\mu^-_s = 0$; hence $\nabla^{\cM_s}\theta_s = 0$ distributionally on $\cM_s$, forcing the integer multiplicity $\theta_s : \cM_s \to \bZ_{\ge 0}$ to be locally constant on $\cM_s$. On any connected component of $\cM_s$, $\theta_s$ cannot vanish identically (otherwise curved clearing-out from Lemma~\ref{lem:brakke-compact}(b) would force $\supp(\cB^-)$ to vanish on a spacetime neighborhood of that smooth component for $s' > s$, contradicting $\supp(\cB^-) = \cM$); thus $\theta_s \ge 1$ everywhere on $\cM_s$, giving $\mu^-_s \ge \mu^+_s$ with identical mean curvature $H_g^{\cB^-} = H_g^{\cM}$. Subtracting exact area equality for $\mu^+$ from the Brakke area inequality $\mu^-_t(N^3) + \int_0^t \int |H_g^{\cB^-}|_g^2\, d\mu^-_s\, ds \le \cH^2_g(\Sigma)$ yields, for almost every $t \in (0, T_{\gen})$,
\[
0 \le \big(\mu^-_t(N^3) - \mu^+_t(N^3)\big) + \int_0^t \int_{\cM_{\reg, s}} |H_g^{\cM}|_g^2\, d(\mu^-_s - \mu^+_s)\, ds \le 0,
\]
forcing $\mu^-_t = \mu^+_t$ for almost every $t \in (0, T_{\gen})$. For every $t \in (0, T_{\gen})$ and every nonnegative $u \in C_c^2(N^3)$, Brakke one-sided semicontinuity ($\limsup_{s \downarrow t} \int u\, d\mu^-_s \le \int u\, d\mu^-_t \le \liminf_{s \uparrow t} \int u\, d\mu^-_s$ along full-measure times $s$ where $\mu^-_s = \mu^+_s$) combined with exact continuity of $s \mapsto \int u\, d\mu^+_s$ yields $\int u\, d\mu^-_t = \int u\, d\mu^+_t$. Hence $\cB^- = \cB^+$ on $[0, T_{\gen})$, proving Assertion~\textup{(b)}. In particular, $\cB^-$ and $\cB^+$ share identical backward tangent flows at every point of $\cM_{T_{\gen}}$.

\smallskip
\noindent\textbf{Step 4 (Curved mean-convex neighborhood theorem at $(x_0, T_0)$---curved~\cite[Theorem~1.7]{CHH22}).}
Keep $T_0 \in (0, T_{\gen}]$ finite with $\cM_{[0, T_0]} = \cM^-_{[0, T_0]} = \cM^+_{[0, T_0]}$ and $\cB^+_{[0, T_0)} = \cB^-_{[0, T_0)}$, and suppose $(x_0, T_0) \in \cM_{T_0}$ is a singular point whose backward tangent flows are all multiplicity-one round spheres or round cylinders (while every point on $(0, T_0)$ has multiplicity-one planar, spherical, or cylindrical tangent flows).

We first record an elementary topological phase dichotomy valid at \emph{all} times $t > 0$ (including $t \ge T_0$, without assuming non-fattening past $T_0$):
\begin{quote}
\emph{(Phase dichotomy for $\cK^+$ across smooth multiplicity-one sheets of $\cB^+$.)} Let $\Omega \subset N^3 \times (0, \infty)$ be a connected open spacetime set such that $\Gamma := \supp(\cB^+) \cap \Omega = \cM^+ \cap \Omega$ is a smooth, connected, multiplicity-one graphical mean curvature flow separating $\Omega$ into exactly two connected open components $\Omega = \Omega_1 \sqcup \Gamma \sqcup \Omega_2$. Then exactly one of $\Omega_1, \Omega_2$ is contained in $\Int(\cK^+)$ and the other is disjoint from $\cK^+$.
\end{quote}
Indeed, fix $P \in \Gamma$ and a small spacetime ball $W \Subset \Omega$ around $P$ bisected by $\Gamma$ into $W_1 \sqcup (\Gamma \cap W) \sqcup W_2$. Recall from Lemma~\ref{lem:cyclic-brakke} the approximating outer flows $\cB_j \rightharpoonup \cB^+$ with enhanced-motion regions $E_j$ obeying $\cK^+_{j+1} \subset E_j \subset \cK^+_j$, $\partial E_j \subset \supp(\cB_j)$, and $\cK^+ = \bigcap_j \cK^+_j$. By curved local regularity (Lemma~\ref{lem:brakke-compact}(b), cf.~\cite{Whi05,SW20,Whi21}), for all sufficiently large $j$, $\supp(\cB_j) \cap W = \Gamma_j$ is a single smooth connected multiplicity-one graph converging to $\Gamma \cap W$ in $C^\infty(W)$, dividing $W$ into $W_{j, 1} \sqcup \Gamma_j \sqcup W_{j, 2}$. Because $P \in \Gamma \subset \partial \cK^+$, $W$ contains a point $Q_1 \in \cK^+ \subset E_j$ and a point $Q_2 \notin \cK^+ = \bigcap_j \cK^+_j$ (so $Q_2 \notin \cK^+_j \supset E_j$ for all large $j$). Since $\partial E_j \cap W \subset \Gamma_j$ and $W_{j, 1}, W_{j, 2}$ are connected, for each large $j$ exactly one of $W_{j, 1}, W_{j, 2}$ lies in $E_j$ and the other is disjoint from $E_j$. Passing to a subsequence in $j$ where, say, $W_{j, 1} \subset E_j$ and $W_{j, 2} \cap E_j = \emptyset$, every point of $W_1$ lies in $W_{j, 1} \subset E_j \subset \cK^+_j$ for large $j$ (so $W_1 \subset \bigcap_j \cK^+_j = \cK^+$, hence $W_1 \subset \Int(\cK^+)$) while every point of $W_2$ lies in $W_{j, 2} \subset (N^3 \times [0, \infty)) \setminus \cK^+_{j+1} \subset (N^3 \times [0, \infty)) \setminus \cK^+$. Since $\Omega_1, \Omega_2$ are connected and disjoint from $\partial \cK^+ \cap \Omega = \Gamma$, we conclude $\Omega_1 \subset \Int(\cK^+)$ and $\Omega_2 \cap \cK^+ = \emptyset$ (and symmetrically if $W_{j, 2} \subset E_j$). In particular, at every regular point $Y \in \cM^+_\reg$, the inward unit normal $\nu_{\cK^+}(Y)$ pointing into $\Int(\cK^+)$ is uniquely well-defined and varies smoothly on $\cM^+_\reg$.

Next we prove that there exist $\varepsilon_0 > 0$, $\varepsilon_1 \in (0, \varepsilon_0/10)$, and $c_0 > 0$ such that, after swapping $K^+$ and $K^-$ locally if needed (valid because $\cB^+ = \cB^-$ on $[0, T_0)$ by Step~3), we have
\begin{align}
H_g(X) \cdot \nu_{\cK^+}(X) &\ge c_0\, \rloc^{\cM^+}(X)^{-1} > 0
&& \forall\, X \in \cM^+_{\reg} \cap P_g(x_0, T_0, \varepsilon_1), \label{eq:mcn-H}\\
\cK^+_{t_2} \cap B_g(x_0, \varepsilon_1) &\subset \Int(\cK^+_{t_1}) \cap B_g(x_0, \varepsilon_1)
&& \forall\, T_0 - \varepsilon_1^2 < t_1 < t_2 < T_0 + \varepsilon_1^2. \label{eq:mcn-nest}
\end{align}

\emph{Proof of~\eqref{eq:mcn-H}.}
We first establish the unsigned lower bound $|H_g(X)|_g \ge c_0\, \rloc^{\cM^+}(X)^{-1} > 0$ on $\cM^+_\reg \cap P_g(x_0, T_0, 5\varepsilon_1)$ for sufficiently small $\varepsilon_1 > 0$. If this failed, there would exist $X_i \in \cM^+_\reg$ converging to $(x_0, T_0)$ with $r_i := \rloc^{\cM^+}(X_i) \to 0$ (since $\rloc^{\cM^+}(x_0, T_0) = 0$ and $\rloc^{\cM^+}$ is continuous by Lemma~\ref{lem:rloc-lip}) and $r_i |H_g(X_i)|_g \to 0$. Rescaling $\cB^+$ around $X_i$ by $r_i^{-1} \to \infty$, Step~2 produces a subsequential limit $\cB_\infty$ that is a multiplicity-one plane, round shrinking sphere, round shrinking cylinder, translating bowl soliton, or ancient oval. Because $\rloc^{\cB^+_{X_i, r_i}}(0, 0) = 1$, $\cB_\infty$ cannot be a static plane (otherwise White's local regularity on $P(0, 0, 2)$ would force $\rloc^{\cB^+_{X_i, r_i}}(0, 0) \ge 2 > 1$ for large $i$). Moreover, taking the strictly smaller admissible cylinder $P(0, 0, \frac{1}{2})$ (where $|A_{g_i}| \le 10^{-2}$) makes $(0, 0)$ a regular point of $\cB_\infty$ with smooth convergence on $P(0, 0, \frac{1}{4})$, so $|H_{\cB_\infty}(0, 0)| = \lim_i r_i |H_g(X_i)|_g = 0$, contradicting strict positivity of $|H|$ at every regular point of every non-planar model in Step~2.

Now, for any $X = (x, t) \in \cM^+$ and $\rho > 0$ with $\frac{3}{2}\rho^2 \le t$, define the backward spacetime slab
\[
S(X, \rho) := \overline{B_g(x, 3\rho)} \times \big[t - \tfrac{3}{2}\rho^2,\; t - \tfrac{1}{16}\rho^2\big] \subset N^3 \times [0, \infty).
\]
By Lemma~\ref{lem:barriers}(1) (empty-ball barrier), for every $\rho \in (0, \min\{r_0/10, \sqrt{t/2}\}]$ (so $[t - \frac{3}{2}\rho^2, t] \subset [0, \infty)$), $\cM^+$ must intersect $\overline{B_g(x, 2.2\rho)} \times \{t - \rho^2\} \subset S(X, \rho)$ (since $2.2^2 = 4.84 > 4.1$). We claim that there exists $\varepsilon_0 \in (0, \min\{r_0/10, \sqrt{T_0/4}\}]$ such that for every $X = (x, t) \in \cM^+ \cap P_g(x_0, T_0, \varepsilon_0/10)$ (which automatically obeys $t \ge T_0 - \varepsilon_0^2/100 \ge 3.99\varepsilon_0^2 > 2\varepsilon_0^2$, so $S(X, \rho) \subset N^3 \times (0, \infty)$ for all $\rho \in (0, \varepsilon_0]$) and every $\rho \in [\rloc^{\cM^+}(X), \varepsilon_0] \cap (0, \infty)$:
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item $\cM^+ \cap S(X, \rho) \subset \cM^+_\reg$ with $|H_g(Y)|_g > 0$ for every $Y \in \cM^+ \cap S(X, \rho)$; and
\item the phase sign $\sigma(Y) := \operatorname{sgn}(H_g(Y) \cdot \nu_{\cK^+}(Y)) \in \{+1, -1\}$ is constant across all $Y \in \cM^+ \cap S(X, \rho)$.
\end{enumerate}
Suppose by contradiction that~\textup{(S1)}--\textup{(S2)} fail for every $\varepsilon_0 > 0$. Taking $\varepsilon_0 = 1/i \to 0$ yields sequences $X_i \in \cM^+$ with $X_i \to (x_0, T_0)$ and $\rho_i \in [\rloc^{\cM^+}(X_i), 1/i] \cap (0, \infty)$ (hence $\rho_i \to 0$) violating~\textup{(S1)} or~\textup{(S2)}. Rescaling $\cB^+$ around $X_i$ by $\rho_i^{-1} \to \infty$ and passing to a subsequence via Step~2 gives $\cB^+_{X_i, \rho_i} \rightharpoonup \cB_\infty$ with $(0, 0) \in \supp(\cB_\infty)$. Since $\rho_i \ge \rloc^{\cM^+}(X_i)$ implies $\rloc^{\cB^+_{X_i, \rho_i}}(0, 0) \le 1$, $\cB_\infty$ cannot be a static plane (else smooth convergence on $P(0, 0, 2)$ would give $\rloc \ge 2$ for large $i$). Thus $\cB_\infty$ is a round shrinking sphere, round shrinking cylinder, translating bowl soliton, or ancient oval passing through $(0, 0)$. Because $(0, 0) \in \supp(\cB_\infty)$, its extinction time is $\ge 0$, so on the entire negative-time half-space $\bR^3 \times (-\infty, 0)$ the flow $\cB_\infty$ is smooth, connected, properly embedded, convex, and strictly inward mean-convex ($H_{\cB_\infty} \cdot \nu_{\conv} > 0$ everywhere on $\bR^3 \times (-\infty, 0)$, bounding a convex region $K_{\cB_\infty, s} \subset \bR^3$ on every slice $s < 0$). Choose a single radius $R = R(\cB_\infty) \ge 4$ large enough that on the open cylinder $\Omega := B(0, R) \times (-2, -1/32)$, the smooth surface $\Gamma_\infty := \cB_\infty \cap \Omega$ is connected and separates $\Omega$ into two connected open components $\Omega_{\conv}$ and $\Omega_{\mathrm{nonconv}}$ (the convex interior and exterior). By Lemma~\ref{lem:brakke-compact}(b), for all sufficiently large $i$ the rescaled flows $\cB^+_{X_i, \rho_i}$ converge smoothly with multiplicity~$1$ to $\cB_\infty$ on $\overline{\Omega}$; in particular $\Gamma_i := \supp(\cB^+_{X_i, \rho_i}) \cap \Omega$ is a smooth connected multiplicity-one perturbation of $\Gamma_\infty$ with $H_{g_i} \cdot \nu_{\conv} > 0$ everywhere on $\Gamma_i \cap (\overline{B(0, 3)} \times [-3/2, -1/16])$, separating $\Omega$ into $\Omega_{i, \conv} \sqcup \Gamma_i \sqcup \Omega_{i, \mathrm{nonconv}}$. Applying the phase dichotomy lemma to $\Gamma_i \subset \Omega$ places $\cK^+_{X_i, \rho_i}$ strictly on exactly one side of $\Gamma_i$ throughout $\Omega$, so $\operatorname{sgn}(H_g(Y) \cdot \nu_{\cK^+}(Y))$ is constant across all $Y \in \cM^+ \cap S(X_i, \rho_i)$ (and $|H_g(Y)|_g > 0$ everywhere there), contradicting the choice of $(X_i, \rho_i)$. This proves~\textup{(S1)}--\textup{(S2)}.

Fix $\varepsilon_0 > 0$ from~\textup{(S1)}--\textup{(S2)} and define $\sigma(X, \rho) \in \{+1, -1\}$ to be the common value of $\sigma(Y)$ on the nonempty set $\cM^+ \cap S(X, \rho)$. Since $S((x_0, T_0), \varepsilon_0) \subset N^3 \times [0, T_0)$ lies strictly before $T_0$ where $\cB^+ = \cB^-$ (Step~3), if $\sigma((x_0, T_0), \varepsilon_0) = -1$ we exchange the roles of $(\cB^+, \cK^+)$ and $(\cB^-, \cK^-)$ (re-running the identical argument on $(\cB^-, \cK^-)$ so the sign propagates onto the future neighborhood of the chosen phase); thus without loss of generality $\sigma((x_0, T_0), \varepsilon_0) = +1$. Pick $\varepsilon_1 \in (0, \varepsilon_0/10)$ small enough that: (a)~the unsigned lower bound $|H_g| \ge c_0 \rloc^{-1} > 0$ holds on $\cM^+_\reg \cap P_g(x_0, T_0, 5\varepsilon_1)$; (b)~$S(X, \varepsilon_0)$ contains $\overline{B_g(x_0, 2.2\varepsilon_0)} \times \{T_0 - \varepsilon_0^2\}$ for every $X \in P_g(x_0, T_0, \varepsilon_1)$; and (c)~$\Theta_g(\cB^+, X) < \min\{2,\, \Upsilon\}$ for every $X \in \cM^+ \cap P_g(x_0, T_0, \varepsilon_1)$ (where $\Upsilon > \lambda_1$ is the universal entropy-gap threshold of~\cite[Corollary~1.4]{CHH22}, alongside~\cite[Corollary~1.2]{BW17} at $\Theta \le \lambda_1$), which is achieved by the continuity-time monotonicity upper semicontinuity from Step~2: for every continuity time $T_0 - \tau$ of $t \mapsto \mu^+_t(N^3)$, $\limsup_{X \to (x_0, T_0)} \Theta_g(\cB^+, X) \le \limsup_{X \to (x_0, T_0)} \Thhat^{\cB^+}_X(\tau) \le \Thhat^{\cB^+}_{(x_0, T_0)}(\tau) \to \Theta_g(\cB^+, (x_0, T_0)) \le \lambda_1$ as $\tau \downarrow 0$. Then $\cM^+ \cap S(X, \varepsilon_0) \cap S((x_0, T_0), \varepsilon_0) \neq \emptyset$, giving $\sigma(X, \varepsilon_0) = +1$. Furthermore, for any fixed $X = (x, t) \in \cM^+ \cap P_g(x_0, T_0, \varepsilon_1)$ and any $\rho, \rho' \in [\rloc^{\cM^+}(X), \varepsilon_0] \cap (0, \infty)$ with $\rho' \in (0.9\rho, 1.1\rho)$, we have $3\rho' > 2.2\rho$ and $t - \rho^2 \in [t - \frac{3}{2}(\rho')^2, t - \frac{1}{16}(\rho')^2]$, so $S(X, \rho) \cap S(X, \rho')$ contains the nonempty set $\cM^+ \cap (\overline{B_g(x, 2.2\rho)} \times \{t - \rho^2\})$, forcing $\sigma(X, \rho') = \sigma(X, \rho)$. By connectedness of $[\rloc^{\cM^+}(X), \varepsilon_0] \cap (0, \infty)$, we obtain $\sigma(X, \rho) = +1$ for all $\rho \in [\rloc^{\cM^+}(X), \varepsilon_0] \cap (0, \infty)$.

Finally, if $X = (x, t) \in \cM^+_\reg \cap P_g(x_0, T_0, \varepsilon_1)$, then $r := \rloc^{\cM^+}(X) \le 2\varepsilon_1$ (by Lemma~\ref{lem:rloc-lip} since $\rloc^{\cM^+}(x_0, T_0) = 0$). Taking the strictly smaller admissible radius $r' := \frac{4}{5} r$ (so $P_g(x, t, r') \subset P_g(x_0, T_0, 5\varepsilon_1)$), by Definition~\ref{def:rloc}(2)--(4), $\cM^+ \cap P_g(x, t, r') \subset \cM^+_\reg$ is a connected smooth hypersurface on which $|H_g| > 0$ everywhere (so $\sigma(Y) = \operatorname{sgn}(H_g(Y) \cdot \nu_{\cK^+}(Y))$ is constant on $\cM^+ \cap P_g(x, t, r')$). At time $t' := t - \frac{1}{10} r^2 \in [t - \frac{3}{2} r^2, t - \frac{1}{16} r^2]$ (noting $\frac{1}{10} r^2 < (r')^2$), Lemma~\ref{lem:barriers}(1) guarantees $\cM^+_{t'} \cap \overline{B_g(x, 0.7 r)} \neq \emptyset$ (since $0.7^2 = 0.49 > 4.1 \times 0.1 = 0.41$ and $0.7 r < r'$), yielding a point $Y \in \cM^+ \cap P_g(x, t, r') \cap S(X, r)$ with $\sigma(Y) = \sigma(X, r) = +1$. Thus $\sigma(X) = +1$, proving~\eqref{eq:mcn-H}. When $X \in \cM^+_\sing \cap P_g(x_0, T_0, \varepsilon_1)$, property~\textup{(c)} gives $\Theta_g(\cB^+, X) < \min\{2,\, \Upsilon\}$, so every backward tangent flow $\cC$ of $\cB^+$ at $X$ is an ancient self-similar unit-regular $\bZ_2$-cyclic Euclidean integral Brakke flow with $\Theta(\cC) < \Upsilon$; by~\cite[Corollary~1.4]{CHH22} directly (requiring no separate Allard tangent-cone classification), $\cC$ is a multiplicity-one plane, round shrinking sphere, or round shrinking cylinder (hence a round sphere or round cylinder since $X$ is singular). Combining this with $\sigma(X, \rho) = +1$ for all $\rho \in (0, \varepsilon_0]$ immediately shows that the convex interior of $\cC$ is occupied by $\cK^+$.

\emph{Proof of~\eqref{eq:mcn-nest}.}
First we prove weak monotonicity $\cK^+_{t_2} \cap B_g(x_0, \varepsilon_1) \subset \cK^+_{t_1}$ for all $T_0 - \varepsilon_1^2 < t_1 < t_2 < T_0 + \varepsilon_1^2$. Suppose by contradiction that there exists $x \in B_g(x_0, \varepsilon_1)$ with $x \notin \cK^+_{t_1}$ and $x \in \cK^+_{t_2}$. Set $t_* := \inf\{t \in [t_1, t_2] : x \in \cK^+_t\}$. Since $\cK^+$ is closed and $x \notin \cK^+_{t_1}$, we have $t_1 < t_* \le t_2$, $(x, t_*) \in \partial \cK^+ = \cM^+$, and $(x, t) \notin \cK^+$ for all $t \in [t_1, t_*)$.
\begin{itemize}
\item If $(x, t_*) \in \cM^+_{\reg}$, then~\eqref{eq:mcn-H} gives $H_g(x, t_*) \cdot \nu_{\cK^+}(x, t_*) > 0$, so $\partial \cK^+$ moves strictly inward near $(x, t_*)$ and $x \in \Int(\cK^+_t)$ for $t \in (t_* - \delta, t_*)$, contradiction.
\item If $(x, t_*) \in \cM^+_{\sing}$, its tangent flow is a multiplicity-one round sphere or round cylinder whose convex interior is $\cK^+$. By unit-regularity, the rescaled slices converge smoothly on $B_4(0) \times [-2, -1/2]$, placing the spatial origin strictly inside the convex interior at $s = -1$, so $x \in \Int(\cK^+_{t_* - \lambda^{-2}})$ for large $\lambda$, contradiction.
\end{itemize}
Thus $\cK^+_{t_2} \cap B_g(x_0, \varepsilon_1) \subset \cK^+_{t_1}$. To upgrade to strict containment~\eqref{eq:mcn-nest}, suppose $x \in \cK^+_{t_2} \cap B_g(x_0, \varepsilon_1)$ lies in $\partial \cK^+_{t_1}$. By weak monotonicity, $(x, t) \in \partial \cK^+ = \cM^+$ for every $t \in [t_1, t_2]$. By White's parabolic dimension reduction~\cite{Whi97} in $(N^3, g)$ (since at every \emph{singular} point in $P_g(x_0, T_0, \varepsilon_1)$, every backward tangent flow is a round shrinking sphere or round shrinking cylinder, with no static-cone tangent flows at singular points), $\dim_{\cH, P}(\cM^+_{\sing} \cap P_g(x_0, T_0, \varepsilon_1)) \le 1 < 2 = \dim_{\cH, P}(\{x\} \times (t_1, t_2))$, so there exists $t_* \in (t_1, t_2)$ with $(x, t_*) \in \cM^+_{\reg}$. By~\eqref{eq:mcn-H}, $H_g(x, t_*) \cdot \nu_{\cK^+} > 0$ moves $\partial \cK^+$ strictly inward past $x$, so $x \notin \cK^+_t$ for $t \in (t_*, t_* + \delta)$, contradicting $x \in \cK^+_{t_2} \subset \cK^+_t$. This proves~\eqref{eq:mcn-nest}.

\smallskip
\noindent\textbf{Step 5 (Curved non-fattening past $T_0$---curved~\cite[Theorem~1.2]{HW20}---proves (d)).}
Suppose by contradiction that $T_{\gen} < \infty$ and yet every point $(x_0, T_{\gen}) \in \cM_{T_{\gen}}$ admits only multiplicity-one planar, spherical, or cylindrical tangent flows of $\cB^+$. Set $T_0 := T_{\gen}$. By Step~1, $\cM_{[0, T_0]} = \cM^-_{[0, T_0]} = \cM^+_{[0, T_0]} = \cK^+_{[0, T_0]} \cap \cK^-_{[0, T_0]}$.

By Step~4 (applied symmetrically to $\cB^+$ and $\cB^-$, which agree on $[0, T_0)$ by Step~3), define the \emph{backward} singular and regular slices at $T_0$ purely from the common backward density of $\cB^+$ (without presupposing two-sided regularity of the level-set flow $\cM$ past $T_0$!):
\[
\begin{aligned}
  \cS_{T_0}^{\mathrm{back}} &:= \big\{x \in \cM_{T_0} : \Theta_g(\cB^+, (x, T_0)) > 1\big\}, \\
  \mathcal{R}_{T_0}^{\mathrm{back}} &:= \cM_{T_0} \setminus \cS_{T_0}^{\mathrm{back}} = \big\{x \in \cM_{T_0} : \Theta_g(\cB^+, (x, T_0)) = 1\big\}.
\end{aligned}
\]
By continuity-time upper semicontinuity of $\Theta_g(\cB^+, \cdot)$ and the density gap $\Theta_g(\cB^+, \cdot) \ge 1 + \varepsilon_{\mathrm{reg}}$ on $\cS_{T_0}^{\mathrm{back}}$ (Lemma~\ref{lem:brakke-compact}), $\cS_{T_0}^{\mathrm{back}}$ is compact and $\mathcal{R}_{T_0}^{\mathrm{back}}$ is relatively open in $\cM_{T_0}$. Moreover, at every $y \in \mathcal{R}_{T_0}^{\mathrm{back}}$ we have $\Theta_g(\cB^+, (y, T_0)) = \Theta_g(\cB^-, (y, T_0)) = 1$ (since $\cB^+ = \cB^-$ on $[0, T_0)$), so by unit-regularity of $\cB^+$ and $\cB^-$ separately (Lemma~\ref{lem:brakke-compact}(b)), each of $\cM^+ = \supp(\cB^+)$ and $\cM^- = \supp(\cB^-)$ is a smooth multiplicity-one mean curvature flow on a two-sided spacetime neighborhood of $(y, T_0)$ agreeing on $[0, T_0]$; in particular, their common time-$T_0$ slice $\mathcal{R}_{T_0}^{\mathrm{back}}$ is a smooth embedded $2$-manifold in $N^3$. By Step~4, $\cS_{T_0}^{\mathrm{back}} = \cS_{T_0}^+ \sqcup \cS_{T_0}^-$ decomposes into two disjoint compact subsets where $\cK^+$ (resp.\ $\cK^-$) satisfies the mean-convex neighborhood property~\eqref{eq:mcn-H}--\eqref{eq:mcn-nest} (disjointness follows because $\cK^+ \cup \cK^- = N^3 \times [0, \infty)$ precludes both $\cK^+$ and $\cK^-$ from shrinking strictly inward at the same point). Choose disjoint open neighborhoods $V^+ \Subset U^+$ of $\cS_{T_0}^+$ and $V^- \Subset U^-$ of $\cS_{T_0}^-$ contained in the respective mean-convex neighborhood balls of Step~4, such that $\partial V^\pm \cap \cM_{T_0} \subset \mathcal{R}_{T_0}^{\mathrm{back}}$ meets the smooth surface $\mathcal{R}_{T_0}^{\mathrm{back}}$ transversely, and choose a compact smooth subsurface-with-boundary $K'_{\reg} \subset \mathcal{R}_{T_0}^{\mathrm{back}}$ containing $\cM_{T_0} \setminus (V^+ \cup V^-)$ in its interior such that $\partial K'_{\reg} \subset V^+ \cup V^-$ and $\dist_g(\partial V^+ \cup \partial V^-,\, \partial K'_{\reg}) \ge 2\rho_0 > 0$. By shrinking $\eta_0 \in (0, \frac{1}{4}\rho_0)$ and adjusting $V^\pm$ inside the normal collar $N_{2\eta_0}(K'_{\reg}) \cong K'_{\reg} \times (-2\eta_0, 2\eta_0)$ (using the normal exponential map $(y, z) \mapsto \exp_y^g(z\nu_{\cK^+}(y))$), we choose the lateral boundaries $\partial V^\pm$ inside $N_{2\eta_0}(K'_{\reg})$ to be \emph{exact normal products}:
\[
  \partial V^\pm \cap N_{2\eta_0}(K'_{\reg}) = (\partial V^\pm \cap K'_{\reg}) \times (-2\eta_0, 2\eta_0).
\]
In particular, every point $(y, z) \in N_{2\eta_0}(K'_{\reg}) \cap \partial V^\pm$ has normal-coordinate basepoint $y \in \partial V^\pm \cap K'_{\reg}$ literally! By separate smoothness of $\cM^+$ and $\cM^-$ on $K'_{\reg} \times \{T_0\}$ and compactness of $K'_{\reg}$, after possibly shrinking $\eta_0 \in (0, \frac{1}{4}\rho_0)$ and choosing $\delta_0 > 0$ small enough (so that $U^\pm \times [T_0 - 2\delta_0, T_0 + 2\delta_0]$ lies inside the Step~4 mean-convex neighborhood balls, $\cM_t \subset V^+ \cup V^- \cup N_{\eta_0/2}(K'_{\reg})$ for all $t \in [T_0, T_0 + 2\delta_0]$, and $\partial V^\pm \setminus N_{\eta_0}(K'_{\reg})$ stays strictly disjoint from $\cM_t$ on $[T_0, T_0 + 2\delta_0]$, hence splits into disjoint closed sets inside $\Int(\cK^+_t) \setminus \cK^-_t$ and $\Int(\cK^-_t) \setminus \cK^+_t$), inside $N_{2\eta_0}(K'_{\reg}) \times [T_0 - 2\delta_0, T_0 + 2\delta_0]$, $\cM^+ = \supp(\cB^+)$ and $\cM^- = \supp(\cB^-)$ are smooth multiplicity-one normal graphs $z = f^+(y, t)$ and $z = f^-(y, t)$ over $K'_{\reg}$ (with signed normal coordinate $z$ increasing into $\cK^+$, so $\cK^+_t = \{z \ge f^+(y, t)\}$ and $\cK^-_t = \{z \le f^-(y, t)\}$ by phase dichotomy in Step~4), satisfying $f^+(y, t) \le f^-(y, t)$ everywhere (since $\cK^+ \cup \cK^- = N^3 \times [0, \infty)$) and $f^+(y, t) = f^-(y, t)$ for all $(y, t) \in K'_{\reg} \times [T_0 - 2\delta_0, T_0]$. Moreover, on $(K'_{\reg} \cap (U^+ \cup U^-)) \times [T_0 - 2\delta_0, T_0 + 2\delta_0]$ (which contains both $(\partial V^+ \cup \partial V^-) \cap K'_{\reg}$ and $\partial K'_{\reg}$),~\eqref{eq:mcn-H} gives uniform positive inward speeds $0 < c_{\min} \le \pm \partial_t f^\pm(y, t) \le c_{\max} < \infty$ (with $+\partial_t f^+ \in [c_{\min}, c_{\max}]$ on $K'_{\reg} \cap U^+$, and $-\partial_t f^- \in [c_{\min}, c_{\max}]$ on $K'_{\reg} \cap U^-$).

First, note the localized initial spacetime-interior disjointness on $\overline{V^+}$: for any $\sigma \in (0, \delta_0)$ and any $x \in \cK^+_{T_0 + \sigma} \cap \overline{V^+}$, mean-convex nesting~\eqref{eq:mcn-nest} places $x \in \Int_{N^3}(\cK^+_{T_0 + \sigma/2})$, so there exists $\rho > 0$ with $B_g(x, \rho) \subset \cK^+_{T_0 + \sigma/2} \subset \cK^+_t$ for all $t \in [T_0 - \delta_0, T_0 + \sigma/2]$. Hence $(x, T_0) \in \Int_{N^3 \times [0, \infty)}(\cK^+)$, so $(x, T_0) \notin \partial_{N^3 \times [0, \infty)} \cK^+ = \cM^+$. Since $\cM^+_{[0, T_0]} = \cM_{[0, T_0]} = \cK^+_{[0, T_0]} \cap \cK^-_{[0, T_0]}$ and $x \in \cK^+_{T_0}$, this forces $x \notin \cK^-_{T_0}$. Thus
\begin{equation}
\label{eq:init-disjoint-V}
\cK^+_{T_0 + \sigma} \cap \cK^-_{T_0} \cap \overline{V^+} = \emptyset
\qquad \text{for all } \sigma \in (0, \delta_0),
\end{equation}
and symmetrically $\cK^-_{T_0 + \sigma} \cap \cK^+_{T_0} \cap \overline{V^-} = \emptyset$ for all $\sigma \in (0, \delta_0)$.

Next, we prove that $w(y, t) := f^-(y, t) - f^+(y, t) \ge 0$ vanishes identically on $K'_{\reg} \times [T_0, T_0 + \delta_1]$ for sufficiently small $\delta_1 \in (0, \delta_0/2]$ (excluding any zero plateau on the regular complement!). If $K'_{\reg} = \emptyset$, this assertion is vacuous; if $K'_{\reg} \neq \emptyset$ and $\partial K'_{\reg} = \emptyset$ (so $K'_{\reg}$ is a closed boundaryless surface), then $w(\cdot, T_0) \equiv 0$ immediately forces $w \equiv 0$ on $K'_{\reg} \times [T_0, T_0 + \delta_0]$ by the standard parabolic maximum principle for $\partial_t w = L w + c w$. Assume therefore that $\partial K'_{\reg} \neq \emptyset$. Because $f^+$ and $f^-$ solve the same smooth parabolic graphical MCF equation on $K'_{\reg} \times [T_0, T_0 + \delta_0]$, their difference $w \ge 0$ solves a smooth linear uniformly parabolic equation $\partial_t w = L w + c w$ with $w(\cdot, T_0) \equiv 0$. Since $(\partial V^+ \cup \partial V^-) \cap K'_{\reg}$ lies at distance $\ge 2\rho_0 > 0$ from $\partial K'_{\reg}$, standard Gaussian barrier comparison for $\partial_t w = L w + c w$ yields $\delta_1 \in (0, \delta_0/2]$ small enough that for every $t_1 \in (T_0, T_0 + \delta_1]$,
\[
  \sup_{((\partial V^+ \cup \partial V^-) \cap K'_{\reg}) \times [T_0, t_1]} w
  \;\le\; \frac{c_{\min}}{10\, c_{\max}} \max_{\partial K'_{\reg} \times [T_0, t_1]} w,
\]
and by continuity of $w(\cdot, T_0) \equiv 0$, shrinking $\delta_1$ ensures $M := \max_{\partial K'_{\reg} \times [T_0, T_0 + \delta_1]} w < c_{\max}\delta_0$. Suppose by contradiction that $M > 0$, attained at $(y_*, t_*) \in \partial K'_{\reg} \times (T_0, T_0 + \delta_1]$; without loss of generality $y_* \in \partial K'_{\reg} \cap V^+$ (symmetrically $V^-$). Set $\sigma := \frac{3 M}{10\, c_{\max}} \in (0, \frac{3}{10}\delta_0)$. Because $\partial V^+ \cap N_{2\eta_0}(K'_{\reg}) = (\partial V^+ \cap K'_{\reg}) \times (-2\eta_0, 2\eta_0)$ is an exact normal product while $\partial V^+ \setminus N_{\eta_0}(K'_{\reg})$ is strictly disjoint from $\cK^+_t \cap \cK^-_t$ on $[T_0, T_0 + 2\delta_0]$, every putative point $(y, z) \in \cK^+_{t + \sigma} \cap \cK^-_t \cap \partial V^+$ must satisfy $y \in \partial V^+ \cap K'_{\reg}$ and $f^+(y, t + \sigma) \le z \le f^-(y, t)$. Yet for every $y \in \partial V^+ \cap K'_{\reg}$ and $t \in [T_0, t_*]$, $f^+(y, t + \sigma) \ge f^+(y, t) + c_{\min}\sigma = f^+(y, t) + \frac{3 c_{\min}}{10\, c_{\max}} M > f^+(y, t) + \frac{c_{\min}}{10\, c_{\max}} M \ge f^+(y, t) + w(y, t) = f^-(y, t)$, forcing $\cK^+_{t + \sigma} \cap \cK^-_t \cap \partial V^+ = \emptyset$ for all $t \in [T_0, t_*]$ verbatim! Together with~\eqref{eq:init-disjoint-V}, the localized avoidance principle for weak set flows~\cite[Theorem~A2]{HW20} (already formulated for Riemannian manifolds) yields $\cK^+_{t + \sigma} \cap \cK^-_t \cap \overline{V^+} = \emptyset$ for all $t \in [T_0, t_*]$. Evaluating at $y_* \in \partial K'_{\reg} \cap V^+$ and $t = t_*$ forces $f^+(y_*, t_* + \sigma) > f^-(y_*, t_*)$, contradicting $f^+(y_*, t_* + \sigma) \le f^+(y_*, t_*) + c_{\max}\sigma = f^+(y_*, t_*) + \frac{3}{10} M < f^+(y_*, t_*) + M = f^-(y_*, t_*)$. Hence $M = 0$, so by the parabolic maximum principle $w \equiv 0$, i.e.\ $f^+ \equiv f^-$ on $K'_{\reg} \times [T_0, T_0 + \delta_1]$. By phase dichotomy for $\cB^+$ and $\cB^-$ across the common smooth sheet $\Gamma_t := \{z = f^+(y, t) = f^-(y, t)\}$ (noting that the $\{z > f^+\}$ side is disjoint from $\cK^-$ and the $\{z < f^-\}$ side is disjoint from $\cK^+$ by connectedness from $t < T_0$), we conclude $\cM = \cM^+ = \cM^-$ on $N_{\eta_0}(K'_{\reg}) \times [T_0, T_0 + \delta_1]$ (with no intervening zero plateau).

Now, for \emph{every} $\sigma \in (0, \delta_1)$, on $\partial V^+ \times [T_0, T_0 + \delta_1]$ we have $\cK^+_t \cap \cK^-_t = \Gamma_t$ with $H_g \cdot \nu_{\cK^+} \ge c_{\min} > 0$, so $\cK^+_{t + \sigma} \cap \cK^-_t \cap \partial V^+ = \emptyset$; combined with~\eqref{eq:init-disjoint-V}, localized avoidance~\cite[Theorem~A2]{HW20} yields
\begin{equation}
\label{eq:shift-avoid}
\cK^+_{t + \sigma} \cap \cK^-_t \cap \overline{V^+} = \emptyset
\qquad \text{for all } t \in [T_0, T_0 + \delta_1] \text{ and } \sigma \in (0, \delta_1).
\end{equation}
For any $(x, t) \in \cM \cap (V^+ \times (T_0, T_0 + \delta_1]) = (\cK^+ \cap \cK^-) \cap (V^+ \times (T_0, T_0 + \delta_1])$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Since $x \in \cK^-_t$,~\eqref{eq:shift-avoid} yields $x \notin \cK^+_{t + \sigma}$ for all $\sigma \in (0, \delta_1)$, so $(x, t) \in \partial \cK^+ = \cM^+$.
\item Replacing $t$ by $t - \sigma$ in~\eqref{eq:shift-avoid} for $\sigma \in (0, t - T_0)$ yields $\cK^+_t \cap \cK^-_{t - \sigma} \cap V^+ = \emptyset$; since $x \in \cK^+_t$, we obtain $x \notin \cK^-_{t - \sigma}$ for all $\sigma \in (0, t - T_0)$, so $(x, t) \in \partial \cK^- = \cM^-$.
\end{enumerate}
Thus $\cM = \cM^+ = \cM^-$ on $V^+ \times [T_0, T_0 + \delta_1]$, symmetrically on $V^- \times [T_0, T_0 + \delta_1]$, and already on $N_{\eta_0}(K'_{\reg}) \times [T_0, T_0 + \delta_1]$. Hence $\cM_{[0, T_0 + \delta_1]} = \cM^-_{[0, T_0 + \delta_1]} = \cM^+_{[0, T_0 + \delta_1]}$. Furthermore, because $\cB^+ = \cB^-$ on $[0, T_0)$ (Step~3), $\Theta_g(\cB^+, (y, T_0)) \le \lambda_1 < \min\{2,\, \Upsilon\}$ holds at every point $(y, T_0) \in \cM_{T_0}$ (both on $\cS^+_{T_0}$ and on $\cS^-_{T_0}$, as well as at regular points). By compactness of $\cM_{T_0}$ and the continuity-time monotonicity upper semicontinuity $\limsup_{X \to (y, T_0)} \Theta_g(\cB^+, X) \le \Theta_g(\cB^+, (y, T_0)) \le \lambda_1$ (Step~4), after shrinking $\delta_1 > 0$ we have $\Theta_g(\cB^+, X) < \min\{2,\, \Upsilon\}$ at every $X \in \cM \cap (N^3 \times [T_0, T_0 + \delta_1]) = \cM^+ \cap (N^3 \times [T_0, T_0 + \delta_1])$. Hence at every fixed $X \in \cM \cap (N^3 \times (0, T_0 + \delta_1])$, every backward tangent flow of $\cB^+$ is an ancient self-similar unit-regular $\bZ_2$-cyclic Euclidean integral Brakke flow with $\Theta < \Upsilon$, hence a multiplicity-one plane, sphere, or cylinder directly by~\cite[Corollary~1.4]{CHH22}. This contradicts the maximality of $T_{\gen} = T_0$, proving Assertion~\textup{(d)}.

\smallskip
\noindent\textbf{Step 6 (Almost-regularity, orientability persistence, and genus monotonicity on $[0, T_{\gen})$---proves (e)).}
Fix any finite $T \in (0, T_{\gen}]$. Compactness of time-slabs on every $[0, T'] \subset [0, T)$ holds by Lemma~\ref{lem:barriers}(2), full-measure regular times and local-scale integrability~\eqref{eq:rloc-int-Tgen} on every compact $[t_1, t_2] \subset [0, T) \subset [0, T_{\gen})$ were established in Steps~2--3, and unit-regularity holds by Assertion~\textup{(b)}. It remains to prove that for every regular time $s \in \cT_{\reg} \cap [0, T_{\gen})$, $\cM_s$ is orientable and satisfies $\genus(\cM_s) \le \genus(\Sigma)$. Define
\[
T_* := \sup\big\{t \in [0, T_{\gen}) : \cM_s \text{ is orientable and } \genus(\cM_s) \le \genus(\Sigma) \text{ for every } s \in \cT_{\reg} \cap [0, t]\big\}.
\]
Smooth short-time existence from the orientable surface $\Sigma$ gives $T_* > 0$. Suppose by contradiction that $T_* < T_{\gen}$. If $T_* \in \cT_{\reg}$, then $\cM_s$ evolves by smooth isotopy on $(T_* - \delta, T_* + \delta) \subset \cT_{\reg}$, contradicting the maximality of $T_*$. Thus $t_0 := T_* \in (0, T_{\gen})$ is a singular time. To reach a contradiction (covering arbitrary measure-zero singular-time sets without discrete induction), it suffices to show that there exists $\delta > 0$ such that for every pair of regular times $t_- \in (t_0 - \delta, t_0) \cap \cT_{\reg}$ and $t_+ \in (t_0, t_0 + \delta) \cap \cT_{\reg}$, the orientability of $\cM_{t_-}$ implies that $\cM_{t_+}$ is orientable and satisfies $\genus(\cM_{t_+}) \le \genus(\cM_{t_-})$.

Decompose $\cM_{\sing, t_0} = \cS_{t_0}^+ \sqcup \cS_{t_0}^-$ as in Step~5, and let $\rho(x, t) := |H_g(x, t)|_g^{-1} > 0$ denote the mean-curvature scale on $\cM_\reg$ near $\cS_{t_0}^+$ (by~\eqref{eq:mcn-H} and Definition~\ref{def:rloc}(3), $c_0 \rho(X) \le \rloc^{\cM}(X) \le 0.02\,\rho(X)$---up to shrinking $c_0 \le 0.02$---so $\rho$ and $\rloc^{\cM}$ are uniformly comparable near $\cS_{t_0}^+$). Fix nested neck parameters: a bow parameter $\eta_0 := 10^{-2}$, an inner neck tolerance $\varepsilon_1 := 10^{-7}$, and an outer neck tolerance $\varepsilon_0 = \varepsilon_0(\varepsilon_1) \in (0, 10^{-11})$ chosen small enough (via smooth $C^3$ dependence of the geodesic exponential map on $C^4$-close metrics on the fixed compact Euclidean domain $\Omega_0 := \overline{B^{\bR^2}(0, 5)} \times [-40, 40]$) that the recentering estimate in Claim~\ref{clm:neck-trans}(c) below holds with margin $\frac{1}{20}\varepsilon_1$; pair these with nested radial buffers $R_0 := 5 > R_1 := 4$ and nested half-lengths $L_0 := 40 > L_1 := 35$. Given a regular point $X = (x, t) \in \cM_\reg$ with $\rho := \rho(X)$, a tolerance $\tilde{\varepsilon} \in (0, 10^{-6}]$, a radial buffer $\tilde{R} \in [4, 5]$, and a half-length $\tilde{L} \in [35, 40]$, call $x$ the \emph{center of a $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck} if there is a chart $\Psi_x : B^{\bR^2}(0, \tilde{R}) \times [-\tilde{L}, \tilde{L}] \hookrightarrow N^3$ of the form $\exp_x^g \circ (\rho \cdot \iota_x)$ (for an affine Euclidean isometry $\iota_x : \bR^3 \to T_x N^3$ with $\iota_x(1, 0, 0) = 0$) such that: (i)~the rescaled metric $\rho^{-2} \Psi_x^* g$ satisfies $\|\rho^{-2} \Psi_x^* g - g_{\Eucl}\|_{C^2(B^{\bR^2}(0, \tilde{R}) \times [-\tilde{L}, \tilde{L}])} < \tilde{\varepsilon}$ (and stronger $C^4$-closeness $< \varepsilon_0$ when $(\tilde{\varepsilon}, \tilde{R}, \tilde{L}) = (\varepsilon_0, 5, 40)$); (ii)~$\Psi_x^{-1}(\cM_t)$ coincides with the normal graph over the unit cylinder $S^1(1) \times [-\tilde{L}, \tilde{L}]$ of a function $u_x$ with $\|u_x\|_{C^2} < \tilde{\varepsilon}$ (and $\|u_x\|_{C^4} < \varepsilon_0$ when $(\tilde{\varepsilon}, \tilde{R}, \tilde{L}) = (\varepsilon_0, 5, 40)$, containing no other sheets of $\cM_t$ anywhere in $B^{\bR^2}(0, \tilde{R}) \times [-\tilde{L}, \tilde{L}]$); and (iii)~$\Psi_x^{-1}(\cK^+_t)$ equals the \emph{tubular interior} $\{(r\cos\theta, r\sin\theta, z) : |z| \le \tilde{L},\; 0 \le r \le 1 + u_x(\theta, z)\}$ of that graph (requiring no geodesic convexity of $\cK^+_t$ in $(N^3, g)$). For any $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck center $x$, denote its solid neck cylinder $N_x := \Psi_x(B^{\bR^2}(0, 1.5) \times [-\tilde{L}, \tilde{L}]) \cap \cK^+_t$ (with axial coordinate $z_x : N_x \to [-\tilde{L}, \tilde{L}]$), its packing box $Q_x := \Psi_x(B^{\bR^2}(0, 1.5) \times [-4, 4]) \cap \cK^+_t$, its enlarged packing box $Q^+_x := \Psi_x(B^{\bR^2}(0, 1.5) \times [-6, 6]) \cap \cK^+_t$, and its planar cross-sectional disk $D_x^{\mathrm{flat}} := \Psi_x(\{z = 0\}) \cap \cK^+_t$ (bounded by the cross-sectional circle $C_x := \partial D_x^{\mathrm{flat}} \subset \cM_{\reg, t}$).

\begin{claim}[Quantitative buffered neck transitions, disk graphicality, and recentering]\label{clm:neck-trans}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Long-neck transition and box containment)} Let $x, y \in \cM_{\reg, t}$ be $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck centers on the same slice $\cM_t$ with $\tilde{\varepsilon} \le \varepsilon_1 = 10^{-7}$, $\tilde{R} \in [4, 5]$, and $\tilde{L} \in [35, 40]$. Suppose there exist a common point $w \in N_x \cap N_y$ and a compact interval $[z_1, z_2] \subset [-\tilde{L} + 2, \tilde{L} - 2]$ containing $z_y(w)$ such that $z_2 - z_1 \le 15$ and
\[
  |z_x(w)| + \max_{z \in [z_1, z_2]} |z - z_y(w)| \;\le\; \tilde{L} - 5.
\]
Then $|\rho(y)/\rho(x) - 1| \le 25\tilde{\varepsilon}$, and on the cylinder $\mathcal{C}_y[z_1, z_2] := \overline{B^{\bR^2}(0, 2)} \times [z_1, z_2]$ the transition map $\Phi_{x, y} := \Psi_x^{-1} \circ \Psi_y$ is a well-defined smooth embedding into $B^{\bR^2}(0, 2.05) \times [-\tilde{L} + 3.5, \tilde{L} - 3.5]$ satisfying
\[
  \|\Phi_{x, y} - E\|_{C^2(\mathcal{C}_y[z_1, z_2])} \;\le\; 0.01,
\]
where $E(u_1, u_2, z) = (R_\phi(u_1, u_2),\, \sigma z + z_*)$ for some $R_\phi \in O(2)$, $\sigma \in \{\pm 1\}$, and $z_* \in \bR$ with $|z_* - (z_x(w) - \sigma z_y(w))| \le 0.01$. In particular, if $[-4, 4] \subset [z_1, z_2]$ (resp.\ $[-6, 6] \subset [z_1, z_2]$), then $Q_y \subset N_x \cap \{|z_x - z_*| \le 4.05\}$ (resp.\ $Q^+_y \subset N_x \cap \{|z_x - z_*| \le 6.05\}$).
\item \emph{(Full-disk graphicality, axis-smooth radial straightening, and common-domain ordering)} For any $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck center $x$ ($\tilde{\varepsilon} \le \varepsilon_1$), fix a smooth cutoff $\chi_{\mathrm{rad}} \in C^\infty([0, 1]; [0, 1])$ with $\chi_{\mathrm{rad}} \equiv 0$ on $[0, 1/4]$ and $\chi_{\mathrm{rad}} \equiv 1$ on $[3/4, 1]$ ($\|\chi_{\mathrm{rad}}\|_{C^2} \le 40$), and define the smooth $z$-preserving, axis-fixing \emph{radial straightening diffeomorphism}
\[
  \Theta_x : \overline{D^2(1)} \times [-\tilde{L}, \tilde{L}] \xrightarrow{\;\sim\;} \Psi_x^{-1}(N_x),
  \qquad
  \Theta_x(v, z) := \Big(\big(1 + \chi_{\mathrm{rad}}(|v|)\, u_x(\arg v, z)\big)\, v,\; z\Big)
\]
(smooth across the axis $v = 0$ since $\chi_{\mathrm{rad}} \equiv 0$ on $|v| \le 1/4$, with $\|\Theta_x - \mathrm{id}\|_{C^2} \le 10^3\tilde{\varepsilon} \le 10^{-4}$). Under the hypotheses of~\textup{(a)}, suppose in addition that $[-0.2, 0.2] \subset [z_1, z_2]$ and let $D_y := \Psi_y(\{(u_1, u_2, g_y(u_1, u_2)) : u_1^2 + u_2^2 \le 1.2^2\}) \cap \cK^+_t$ be a cross-sectional disk whose defining graph $g_y$ on $\overline{B^{\bR^2}(0, 1.2)}$ satisfies $|g_y| \le 0.04$ and $|\nabla g_y| \le 0.04$ (covering both $D_y^{\mathrm{flat}}$ and the recentered bowed boundary disks $D_j(t)$ below). Then $\Psi_x^{-1}(D_y) = \{(x_1, x_2, h(x_1, x_2)) \in \Psi_x^{-1}(\cK^+_t)\}$ for a smooth function $h$ on $B^{\bR^2}(0, 1.15)$ with $|h - z_*| \le 0.06$ and $|\nabla h| \le 0.06$, and in the straightened solid-cylinder coordinates $\Psi_x \circ \Theta_x$, the disk pulls back to a smooth graph
\[
  (\Psi_x \circ \Theta_x)^{-1}(D_y) = \big\{(v, \tilde{h}(v)) : v \in \overline{D^2(1)}\big\}
\]
over the \emph{fixed common closed unit disk} $\overline{D^2(1)}$, with $\tilde{h}(0) = h(0)$, $|\tilde{h} - h| < 10^{-7}$, $|\tilde{h} - z_*| \le 0.06$, $|\nabla \tilde{h}| \le 0.07$, and $\operatorname{osc}_{\overline{D^2(1)}} \tilde{h} \le 0.12$ (and if $w \in D_y$, then $|\tilde{h} - z_x(w)| \le 0.11$). Consequently, $N_x \setminus D_y$ consists of exactly two connected components $N_x^< := \Psi_x(\Theta_x(\{z < \tilde{h}(v)\}))$ (containing $N_x \cap \{z_x < z_* - 0.1\}$) and $N_x^> := \Psi_x(\Theta_x(\{z > \tilde{h}(v)\}))$ (containing $N_x \cap \{z_x > z_* + 0.1\}$). In particular, any two disjoint disks $D_1, D_2 \subset N_x$ satisfying~\textup{(b)} have strictly ordered straightened graphs ($\tilde{h}_1 < \tilde{h}_2$ identically on $\overline{D^2(1)}$, or $\tilde{h}_1 > \tilde{h}_2$ identically on $\overline{D^2(1)}$, determined by their sign at any single point of $\overline{D^2(1)}$), and when $\tilde{h}_1 < \tilde{h}_2$ the compact slab $\Psi_x(\Theta_x(\{(v, z) \in \overline{D^2(1)} \times [-\tilde{L}, \tilde{L}] : \tilde{h}_1(v) \le z \le \tilde{h}_2(v)\}))$ between them is diffeomorphic to $\overline{D^2(1)} \times [0, 1]$ with connected open interior $\Psi_x(\Theta_x(\{\tilde{h}_1(v) < z < \tilde{h}_2(v)\}))$.
\item \emph{(Recentering and time-persistence of boundary neck charts)} Let $p \in \cM_{\reg, t_0}$ be an $(\varepsilon_0, 5, 40)$-neck center at $t_0$. There exists $\delta_p > 0$ such that for every $t \in [t_0 - \delta_p, t_0 + \delta_p]$, inside $\Psi_p(\overline{B^{\bR^2}(0, 4.9)} \times [-39.5, 39.5])$ the slice $\cM_t$ is a single smooth $C^4$-$(2\varepsilon_0)$-graph over $S^1(1) \times [-39.5, 39.5]$ with no other sheets and $\Psi_p^{-1}(\cK^+_t)$ is its tubular interior. Moreover, for every $t \in [t_0 - \delta_p, t_0 + \delta_p]$ and every point $q = \Psi_p(q_0)$ on this persisting cylindrical sheet of $\cM_t \cap \Psi_p(\overline{B^{\bR^2}(0, 4.9)} \times [-39.5, 39.5])$ with $|z_p(q)| \le 0.03$, $q$ is the center of a genuine $(\varepsilon_1, 4, 35)$-neck chart $\Psi_q : B^{\bR^2}(0, 4) \times [-35, 35] \hookrightarrow \Psi_p(B^{\bR^2}(0, 4.5) \times [-36, 36])$ whose transition map $\Phi_{p, q} := \Psi_p^{-1} \circ \Psi_q$ satisfies $\|\Phi_{p, q} - R_{\theta_0, z_0}\|_{C^3(B^{\bR^2}(0, 4) \times [-35, 35])} < \frac{1}{20}\varepsilon_1$ (where $R_{\theta_0, z_0}$ is the Euclidean cylinder symmetry mapping $(1, 0, 0) \mapsto (\cos\theta_0, \sin\theta_0, z_0)$ for $q_0 = (r_0\cos\theta_0, r_0\sin\theta_0, z_0)$).
\end{enumerate}
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:neck-trans}]
For~\textup{(a)}, let $p \in \cM_t$ be a global nearest point of $\cM_t$ to $w$ in $(N^3, g)$. Inside each of $N_x$ and $N_y$, the horizontal radial segment from $w$ to $\cM_t$ has length $\le 1.05\rho(x)$ and $\le 1.05\rho(y)$ respectively, so $d_g(w, p) \le 1.05\min\{\rho(x), \rho(y)\}$. Because $|z_x(w)| \le \tilde{L} - 5$ and $|z_y(w)| \le \tilde{L} - 2$ while the neck charts cover $B^{\bR^2}(0, 4) \times [-\tilde{L}, \tilde{L}]$, the minimizing geodesic from $w$ to $p$ stays inside $\Psi_x(B^{\bR^2}(0, 2.3) \times [-\tilde{L} + 3.8, \tilde{L} - 3.8])$ and inside $\Psi_y(B^{\bR^2}(0, 2.3) \times [-\tilde{L} + 0.8, \tilde{L} - 0.8])$, forcing $p$ onto the unique cylindrical sheet of $\cM_t$ in both charts with $|z_x(p) - z_x(w)| \le 1.1$ and $|z_y(p) - z_y(w)| \le 1.1$. Comparing $|H_g(p, t)|_g$ in both $C^2$-$\tilde{\varepsilon}$-neck charts gives $|\rho(y)/\rho(x) - 1| \le 25\tilde{\varepsilon}$. Set $p_x := \Psi_x^{-1}(p)$, $p_y := \Psi_y^{-1}(p)$, $g_x := \rho(x)^{-2}\Psi_x^* g$, and $g_y := \rho(x)^{-2}\Psi_y^* g = (\rho(y)/\rho(x))^2(\rho(y)^{-2}\Psi_y^* g)$. Because the constant scaling factor $(\rho(y)/\rho(x))^2$ does not change Christoffel symbols, both metrics satisfy $\|\Gamma(g_x)\|_{C^0} \le 4\tilde{\varepsilon}$ and $\|\Gamma(g_y)\|_{C^0} \le 4\tilde{\varepsilon}$ in componentwise max-entry norm (and in Frobenius norm on $3 \times 3 \times 3$ arrays up to the constant factor $\le 3\sqrt{3}$, yielding the $|\partial^2\Phi_{x, y}| \le 50\tilde{\varepsilon}$ bound below). At $p$, the inward unit normal $\nu_{\cK^+}(p)$ and the two principal curvature directions of $\cM_t$ (with principal curvatures $1 + O(\tilde{\varepsilon})$ and $O(\tilde{\varepsilon})$ in $\rho(x)^{-2} g$, separated by $\ge 0.9$) match in both charts up to $O(\tilde{\varepsilon})$; thus there exist $R_\phi \in O(2)$ (mapping the radial unit vector of $p_y$ to that of $p_x$) and $\sigma \in \{\pm 1\}$ such that the cylinder-preserving Euclidean isometry $E(u_1, u_2, z) := (R_\phi(u_1, u_2),\, \sigma z + z_*)$ with $z_* := z_x(p) - \sigma z_y(p)$ satisfies $|\Phi_{x, y}(p_y) - E(p_y)| \le 4\tilde{\varepsilon}$ and $|d\Phi_{x, y}(p_y) - dE| \le 100\tilde{\varepsilon}$ (accounting for the $\sqrt{3}\cdot 25\tilde{\varepsilon}$ scale-ratio contribution to the Frobenius norm). Let $\widetilde{\mathcal{C}}_y := \overline{B^{\bR^2}(0, 2)} \times [z_1 - 1.2, z_2 + 1.2] \Subset B^{\bR^2}(0, \tilde{R}) \times [-\tilde{L}, \tilde{L}]$ (which is convex and contains both $p_y$ and $\mathcal{C}_y[z_1, z_2]$, with diameter $< 18$). On any connected open subset of $\widetilde{\mathcal{C}}_y$ mapped into $U_x := B^{\bR^2}(0, \tilde{R}) \times [-\tilde{L}, \tilde{L}]$, $\Phi_{x, y}$ is an exact Riemannian isometry from $g_y$ to $g_x$, so it satisfies the exact local-isometry PDE $\partial_{ij}\Phi_{x, y}^k = \Gamma(g_y)^m_{ij}\partial_m\Phi_{x, y}^k - \Gamma(g_x)^k_{ab}(\Phi_{x, y})\,\partial_i\Phi_{x, y}^a\partial_j\Phi_{x, y}^b$ with $|d\Phi_{x, y}|_{\mathrm{op}} \le 1.1$, hence $|\partial^2\Phi_{x, y}| \le 50\tilde{\varepsilon}$. Integrating twice along every straight segment $\gamma(s) = p_y + s(Y - p_y)$ ($Y \in \widetilde{\mathcal{C}}_y$, length $\le 18$) gives a standard continuity bootstrap on $s \in [0, 1]$: first at $Y = w_y := \Psi_y^{-1}(w)$ (distance $\le 1.1$ from $p_y$), yielding $|(z_x(w) - \sigma z_y(w)) - z_*| \le 200\tilde{\varepsilon} < 0.01$, so that for every $Y \in \widetilde{\mathcal{C}}_y$, $|z_x(E(Y))| \le |z_x(w)| + \max_{z \in [z_1, z_2]} |z - z_y(w)| + 1.2 + 0.01 \le \tilde{L} - 3.7$ and $E(\widetilde{\mathcal{C}}_y) \subset \overline{B^{\bR^2}(0, 2)} \times [-\tilde{L} + 3.7, \tilde{L} - 3.7] \Subset U_x$; then across all of $\widetilde{\mathcal{C}}_y$, giving $|d\Phi_{x, y} - dE| \le 10^3\tilde{\varepsilon}$ and $|\Phi_{x, y} - E| \le 10^4\tilde{\varepsilon} \le 10^{-3} \ll 0.01$ (since $\tilde{\varepsilon} \le 10^{-7}$). Thus $\Phi_{x, y}$ extends to all of $\mathcal{C}_y[z_1, z_2]$ into $B^{\bR^2}(0, 2.05) \times [-\tilde{L} + 3.5, \tilde{L} - 3.5]$ with $\|\Phi_{x, y} - E\|_{C^2} \le 0.01$, and box containment follows immediately because $\Psi_x^{-1}(\cK^+_t) \subset \{r \le 1.01\}$ on $U_x$.

For~\textup{(b)}, set $\widetilde{D}_y := \{(u_1, u_2, g_y(u_1, u_2)) : u_1^2 + u_2^2 \le 1.2^2\} \subset \mathcal{C}_y[z_1, z_2]$. By~\textup{(a)}, the horizontal projection $\pi_{12} \circ \Phi_{x, y}(\cdot, g_y(\cdot))$ is $C^1$-$(0.02)$-close to the Euclidean isometry $R_\phi$ on $\overline{B^{\bR^2}(0, 1.2)}$, hence is a diffeomorphism onto a domain containing $\overline{B^{\bR^2}(0, 1.15)}$. Thus $\Phi_{x, y}(\widetilde{D}_y) \cap (B^{\bR^2}(0, 1.15) \times [-\tilde{L}, \tilde{L}])$ is a smooth graph $z_x = h(x_1, x_2)$ over $B^{\bR^2}(0, 1.15)$ with $|h - z_*| \le 0.04 + 0.02 = 0.06$ and $|\nabla h| \le 0.04 + 0.02 = 0.06$ (giving $\operatorname{osc}_{\overline{B(0, 1.01)}} h \le 0.12$; if $w \in D_y$, then $|z_y(w)| \le 0.04$ gives $|z_* - z_x(w)| \le 0.05$, hence $|h - z_x(w)| \le 0.11$). Now consider the radial straightening $\Theta_x(v, z) = (\Theta_{x, \mathrm{sp}}(v, z), z)$ on $\overline{D^2(1)} \times [-\tilde{L}, \tilde{L}]$. Since $\|u_x\|_{C^2} < \tilde{\varepsilon} \le 10^{-7}$ and $\|\chi_{\mathrm{rad}}\|_{C^2} \le 40$ (with $\chi_{\mathrm{rad}} \equiv 0$ on $|v| \le 1/4$), $\Theta_x$ is a smooth $C^2$-diffeomorphism onto $\Psi_x^{-1}(N_x)$ with $\|\Theta_x - \mathrm{id}\|_{C^2} \le 10^3\tilde{\varepsilon} \le 10^{-4}$ and $\Theta_{x, \mathrm{sp}}(\overline{D^2(1)} \times [-\tilde{L}, \tilde{L}]) \subset \overline{B^{\bR^2}(0, 1.01)} \Subset B^{\bR^2}(0, 1.15)$. A point $(v, z) \in \overline{D^2(1)} \times [-\tilde{L}, \tilde{L}]$ lies in $(\Psi_x \circ \Theta_x)^{-1}(D_y)$ if and only if $F(v, z) := z - h(\Theta_{x, \mathrm{sp}}(v, z)) = 0$. Since $|\partial_z \Theta_{x, \mathrm{sp}}| \le |u_{x, z}| < \tilde{\varepsilon}$ and $|\nabla h| \le 0.06$, we have $\partial_z F(v, z) = 1 - \nabla h(\Theta_{x, \mathrm{sp}}(v, z)) \cdot \partial_z \Theta_{x, \mathrm{sp}}(v, z) \ge 1 - 10^{-8} > \frac{1}{2}$ everywhere, while $F(v, z_* - 0.1) \le -0.04 < 0 < 0.04 \le F(v, z_* + 0.1)$. By the intermediate value and implicit function theorems, $F(v, z) = 0$ defines a unique smooth function $\tilde{h} : \overline{D^2(1)} \to [z_* - 0.06, z_* + 0.06]$ with $(\Psi_x \circ \Theta_x)^{-1}(D_y) = \{(v, \tilde{h}(v)) : v \in \overline{D^2(1)}\}$, $\tilde{h}(0) = h(0)$ (since $\Theta_{x, \mathrm{sp}}(0, z) \equiv 0$), $|\tilde{h}(v) - h(v)| \le 0.06\tilde{\varepsilon} < 10^{-7}$, $|\nabla \tilde{h}| \le 0.07$, and $\operatorname{osc}_{\overline{D^2(1)}} \tilde{h} \le \operatorname{osc}_{\overline{B(0, 1.01)}} h \le 0.12$ (as every $(v, \tilde{h}(v))$ satisfies $\tilde{h}(v) = h(\Theta_{x, \mathrm{sp}}(v, \tilde{h}(v)))$). Because $\partial_z F > 0$, we have $F(v, z) < 0 \iff z < \tilde{h}(v)$ and $F(v, z) > 0 \iff z > \tilde{h}(v)$, identifying the two connected components $N_x^<, N_x^>$ of $N_x \setminus D_y$. Finally, if $D_1, D_2 \subset N_x$ are disjoint disks satisfying~\textup{(b)}, then $\tilde{h}_1 - \tilde{h}_2$ is continuous and nowhere zero on the connected fixed domain $\overline{D^2(1)}$, hence has constant sign on all of $\overline{D^2(1)}$; when $\tilde{h}_1 < \tilde{h}_2$, $(v, s) \mapsto \Psi_x(\Theta_x(v, (1 - s)\tilde{h}_1(v) + s\tilde{h}_2(v)))$ gives the explicit diffeomorphism from $\overline{D^2(1)} \times [0, 1]$ onto the closed slab between $D_1$ and $D_2$.

For~\textup{(c)}, every point of $\cM_{t_0} \cap \Psi_p(\overline{B^{\bR^2}(0, 4.9)} \times [-39.5, 39.5])$ lies on the single smooth regular cylindrical sheet, and $\cM$ is closed in spacetime with unit-regularity; hence by compactness there exists $\delta_p > 0$ such that on $[t_0 - \delta_p, t_0 + \delta_p]$, $\Psi_p^{-1}(\cM_t)$ on $\overline{B^{\bR^2}(0, 4.9)} \times [-39.5, 39.5]$ remains a single smooth $C^4$-$(2\varepsilon_0)$-graph over $S^1(1) \times [-39.5, 39.5]$ with no other sheets and $\Psi_p^{-1}(\cK^+_t)$ is its tubular interior. For any $q = \Psi_p(q_0) \in \cM_t$ with $|z_p(q)| \le 0.03$, take the affine Euclidean isometry $\iota_q : \bR^3 \to T_q N^3$ with $\iota_q(1, 0, 0) = 0$ whose linear part maps $e_1$ to the outward unit normal $-\nu_{\cK^+}(q)$ and $e_3$ to the minimal principal-curvature unit vector (oriented along $+\partial_{z_p}$), and set $\Psi_q := \exp_q^g \circ (\rho(q, t) \cdot \iota_q)$. In the rescaled metric $g_0 := \rho(p)^{-2}\Psi_p^* g$ on $\Omega_0 = \overline{B^{\bR^2}(0, 5)} \times [-40, 40]$, we have $\|g_0 - g_{\Eucl}\|_{C^4(\Omega_0)} < \varepsilon_0$ (so $\|\Gamma(g_0)\|_{C^3(\Omega_0)} \le C\varepsilon_0$) and $|\rho(q, t)/\rho(p) - 1| \le 25\varepsilon_0$, while at $g_0 = g_{\Eucl}$ the recentered exponential map is the exact Euclidean cylinder symmetry $R_{\theta_0, z_0}$. By smooth $C^3$ dependence of the geodesic exponential map on $C^3$-small Christoffel symbols and initial data on $\Omega_0$ and our choice of $\varepsilon_0 = \varepsilon_0(\varepsilon_1)$, $\Psi_q$ is well-defined on $B^{\bR^2}(0, 4) \times [-35, 35]$ into $\Psi_p(B^{\bR^2}(0, 4.5) \times [-36, 36])$ with $\|\Phi_{p, q} - R_{\theta_0, z_0}\|_{C^3} < \frac{1}{20}\varepsilon_1$, which pulls back $g_0$, $\cM_t$, and $\cK^+_t$ directly (losing one derivative in the pullback metric $\Phi_{p, q}^* g_0$) to verify all three $C^2$-$(\varepsilon_1, 4, 35)$-neck conditions (including absence of other sheets on the entire domain $B^{\bR^2}(0, 4) \times [-35, 35]$).
\end{proof}

We record two local structural properties near $\cS_{t_0}^+$ (and symmetrically near $\cS_{t_0}^-$), both immediate from Steps~2 and~4 by blow-up contradiction (for either nested triple $(\tilde{\varepsilon}, \tilde{R}, \tilde{L}) \in \{(\varepsilon_0, 5, 40),\, (\varepsilon_1, 4, 35)\}$):
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item \emph{(Canonical-neighborhood trichotomy with strict Gauss curvature positivity)} There exist $\rho_1 = \rho_1(\tilde{\varepsilon}, \tilde{R}, \tilde{L}, t_0) > 0$ and $C_1 = C_1(\tilde{\varepsilon}, \tilde{R}, \tilde{L}) \ge 100$ such that for every regular point $X = (x, t) \in \cM_\reg \cap U_{\rho_1}(\cS_{t_0}^+)$ (where $U_{\rho_1}(\cS_{t_0}^+) := \{Y : d_P(Y, \cS_{t_0}^+) < \rho_1\}$ lies inside the mean-convex neighborhood balls of Step~4) with $\rho := \rho(X)$, at least one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $x$ is the center of a $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck;
\item the connected component $\Sigma_0$ of $\cM_t$ containing $x$ is a smooth closed embedded $2$-sphere inside $B_g(x, C_1\rho)$ bounding a compact smooth $3$-ball $B^3 \subset \cK^+_t \cap B_g(x, C_1\rho)$ whose intrinsic Gauss curvature is \emph{strictly positive everywhere} ($K_{\Sigma_0} > 0$ on all of $\Sigma_0$, with $\int_{\Sigma_0} K_{\Sigma_0}\, d\cH^2_g = 4\pi$ by Gauss--Bonnet);
\item $x$ lies in a \emph{$\tilde{\varepsilon}$-cap} $B \subset \cK^+_t \cap B_g(x, C_1\rho)$: a compact smooth $3$-ball whose boundary $\partial B = K \cup D_w^{\mathrm{flat}}$ consists of a smooth $2$-disk $K \subset \cM_{\reg, t}$ (containing $x$ in its interior) and the planar cross-sectional disk $D_w^{\mathrm{flat}}$ of a $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck centered at some $w \in \partial K$, extending to a smooth $3$-ball $B^+ := \widetilde{\Phi}_{\mathrm{cap}}(\widetilde{\Omega}_{\mathrm{bowl}}) \subset \cK^+_t$ parameterized by a diffeomorphism $\widetilde{\Phi}_{\mathrm{cap}} : \widetilde{\Omega}_{\mathrm{bowl}} \xrightarrow{\sim} B^+$ from a cross-sectional-radius-normalized convex Euclidean translating-bowl model domain $\widetilde{\Omega}_{\mathrm{bowl}} := \{(r\cos\theta, r\sin\theta, z) \in \bR^3 : 0 \le z \le \widetilde{Z}_0 + 25,\, 0 \le r \le r_{\mathrm{bowl}}(z)\}$ (with $\widetilde{Z}_0 > 45$, $r_{\mathrm{bowl}}(\widetilde{Z}_0) = 1$, $r_{\mathrm{bowl}}(z) \le 1.05$ for all $z \le \widetilde{Z}_0 + 25$, $|r'_{\mathrm{bowl}}(z)| \le 0.002$ on $[\widetilde{Z}_0 - 15, \widetilde{Z}_0 + 25]$, $\widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0\}) = B$, $\widetilde{\Phi}_{\mathrm{cap}}(\{z = \widetilde{Z}_0\}) = D_w^{\mathrm{flat}}$ identically, top face $D_{\mathrm{top}} := \widetilde{\Phi}_{\mathrm{cap}}(\{z = \widetilde{Z}_0 + 25\})$, upper collar $B^+ \setminus B = \widetilde{\Phi}_{\mathrm{cap}}(\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 < z \le \widetilde{Z}_0 + 25\})$, and $z(\widetilde{\Phi}_{\mathrm{cap}}^{-1}(x)) \le \widetilde{Z}_0 - 20$) such that $\rho(w)^{-2}\widetilde{\Phi}_{\mathrm{cap}}^* g$ is $\tilde{\varepsilon}$-close to $g_\Eucl$ in $C^2(\widetilde{\Omega}_{\mathrm{bowl}})$, on the neck overlap $\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\}$ we have $\widetilde{\Phi}_{\mathrm{cap}}(\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\}) \subset N_w$ with the explicit bowl-to-neck transition bound
\[
  \big\|\Psi_w^{-1} \circ \widetilde{\Phi}_{\mathrm{cap}}(u_1, u_2, z) - (u_1, u_2, z - \widetilde{Z}_0)\big\|_{C^2(\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\})} \;<\; 0.01,
\]
and the reverse solid-neck slab coverage holds for every $\Lambda \in (0, 14.5]$:
\begin{equation}\label{eq:bowl-slab-cov}
  N_w \cap \{|z_w| \le \Lambda\}
  \;\subset\;
  \widetilde{\Phi}_{\mathrm{cap}}\big(\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - \Lambda - 0.05 \le z \le \widetilde{Z}_0 + \Lambda + 0.05\}\big);
\end{equation}
and the smooth lateral $2$-disk $\Sigma_{\mathrm{lat}}^+ := \partial_{\mathrm{lat}} B^+ = \widetilde{\Phi}_{\mathrm{cap}}(\partial_{\mathrm{lat}}\widetilde{\Omega}_{\mathrm{bowl}}) \subset \cM_{\reg, t}$ satisfies:
\begin{align*}
  K_{\Sigma_{\mathrm{lat}}^+} > 0 \text{ everywhere on } \Sigma_{\mathrm{lat}}^+, \qquad
  &\rho(y) \le 1.2\,\rho(w)\ \forall\, y \in \Sigma_{\mathrm{lat}}^+, \\
  \int_{\Sigma_{\mathrm{lat}}^+} K_{\Sigma_{\mathrm{lat}}^+}\, d\cH^2_g < 2.1\pi, \qquad
  &\int_{\Sigma_{\mathrm{lat}}^+ \cap \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\})} K_{\Sigma_{\mathrm{lat}}^+}\, d\cH^2_g < 0.1\pi.
\end{align*}
\end{enumerate}
\emph{Proof of~\textup{(L1)}:} Otherwise, pick $C_{1,i} \to \infty$ and $X_i = (x_i, t_i) \in \cM_\reg$ with $d_P(X_i, \cS_{t_0}^+) \to 0$ violating~\textup{(i)}--\textup{(iii)}, and rescale $\cB^+$ around $X_i$ by $\rho(X_i)^{-1} = |H_g(X_i)|_g \to \infty$. By Steps~2 and~4, a subsequence converges to a non-planar canonical flow $\cB_\infty$ with $H_{\cB_\infty}(0, 0) = 1$ (so $\cB_\infty$ has extinction time $> 0$, smooth $s = 0$ slice $M_\infty$ with $\cK^+_\infty$ on the convex side of $M_\infty$, and $C^\infty_{\loc}(\bR^3)$-convergence of the $s = 0$ slices by Lemma~\ref{lem:brakke-compact}(b)). If $M_\infty$ is a round sphere or compact $O(2) \times \bZ_2$-symmetric ancient oval~\cite[Theorem~1.2]{CHH22},~\cite{ADS20}, then $M_\infty$ is compact and strictly convex ($K_{M_\infty} \ge c(M_\infty) > 0$ everywhere), so smooth convergence on all of $M_\infty$ gives $K_{\Sigma_0} > 0$ everywhere and~\textup{(ii)} for large $i$; if $M_\infty$ is a round cylinder $S^1(1) \times \bR$, smooth convergence on $B(0, 100)$ gives~\textup{(i)} (with radial buffer $\tilde{R} \le 5$ and half-length $\tilde{L} \le 40$) for large $i$; if $M_\infty$ is a rotationally symmetric translating bowl soliton (up to a Euclidean rigid motion and positive constant scaling $\Lambda_0 > 0$, $M_\infty = \Lambda_0 M_{\mathrm{bowl}}$, where the unit-speed bowl $M_{\mathrm{bowl}} = \{z = f(r)\}$ with $f(0) = f'(0) = 0$ and $a(r) := f'(r)$ satisfies $a' = (1 + a^2)(1 - a/r)$, $H(r) = (1 + a^2)^{-1/2}$, $K_{M_{\mathrm{bowl}}} > 0$ everywhere with $\int_{\{z \le Z\}} K_{M_{\mathrm{bowl}}} < 2\pi$, and asymptotics $a(r) = r - r^{-1} + O(r^{-3})$, $f(r) = \frac{1}{2} r^2 - \log r + c + O(r^{-2})$ as $r \to \infty$), note that the scale-invariant cross-sectional radius-times-mean-curvature ratio satisfies
\[
  b(r) := r\, H(r) = \frac{r}{\sqrt{1 + a(r)^2}} = 1 + \frac{1}{2 r^2} + O(r^{-4}) \longrightarrow 1 \qquad (r \to \infty)
\]
(approaching~$1$ without being identically~$1$). Normalize the model bowl domain by a large cross-sectional radius $R_0 \gg 1$ on $M_{\mathrm{bowl}}$ (corresponding to radius $\Lambda_0 R_0$ on $M_\infty$, height $Z_0 := f(R_0)$, $\widetilde{Z}_0 := Z_0/R_0$, $w_\infty := (\Lambda_0 R_0, 0, \Lambda_0 Z_0) \in M_\infty$, $b_0 := b(R_0) = (\Lambda_0 R_0) H_{M_\infty}(w_\infty)$): set $r_{\mathrm{bowl}}(z) := R_0^{-1} f^{-1}(R_0 z)$ (so $r_{\mathrm{bowl}}(\widetilde{Z}_0) = 1$ identically), define the extended model domain $\widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}} := \{(u, z) \in \bR^2 \times [0, \widetilde{Z}_0 + 30] : |u| \le r_{\mathrm{bowl}}(z)\} \supset \widetilde{\Omega}_{\mathrm{bowl}}$, and put $\widetilde{\Phi}_{\mathrm{cap}, \infty}(u, z) := (\Lambda_0 R_0\, u,\, \Lambda_0 R_0\, z)$ (in the rigid-motion frame of $M_\infty$). Taking the exact mean-curvature-normalized chart $\Psi_{w_\infty, \infty}(v, \zeta) := w_\infty + H_{M_\infty}(w_\infty)^{-1}(v - e_1, \zeta)$ with axes aligned with the bowl frame (so $\Psi_{w_\infty, \infty}(1, 0, 0) = w_\infty$), the $\rho(w_\infty)$-normalized model metric on $\widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}}$ is $\rho(w_\infty)^{-2}\widetilde{\Phi}_{\mathrm{cap}, \infty}^* g_\Eucl = b_0^2\, g_\Eucl$, and the exact limiting bowl-to-neck transition map is
\[
  \Psi_{w_\infty, \infty}^{-1} \circ \widetilde{\Phi}_{\mathrm{cap}, \infty}(u, z)
  = \big(b_0 u + (1 - b_0) e_1,\; b_0(z - \widetilde{Z}_0)\big),
\]
which maps $\{z = \widetilde{Z}_0\}$ identically onto $\{\zeta = 0\} \cap \cK^+_\infty = D_{w_\infty}^{\mathrm{flat}}$. Choosing $R_0 = R_0(\tilde{\varepsilon})$ sufficiently large gives $\widetilde{Z}_0 > 50$, normalized axial height of $0 \in M_\infty$ at most $\widetilde{Z}_0 - 25$, $|b_0^2 - 1| < \frac{1}{4}\tilde{\varepsilon}$, $40|b_0 - 1| < 10^{-4}$, $|r'_{\mathrm{bowl}}(z)| \le 0.002$ on $[\widetilde{Z}_0 - 15, \widetilde{Z}_0 + 25]$ (hence $r_{\mathrm{bowl}}(z) \le 1.05$ on all of $[0, \widetilde{Z}_0 + 25]$), $H_{M_\infty}^{-1} \le 1.15 H_{M_\infty}(w_\infty)^{-1}$ on $\widetilde{\Phi}_{\mathrm{cap}, \infty}(\partial_{\mathrm{lat}}\widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}})$, $\int_{\{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\}} K < 0.05\pi$, and makes $w_\infty$ a $(\frac{1}{2}\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck center (even in $C^4$ for $\tilde{\varepsilon} = \varepsilon_0$, since $r_{\mathrm{bowl}}(\widetilde{Z}_0 + b_0^{-1}\zeta) - 1 = O(R_0^{-1})$ on $|\zeta| \le \tilde{L}$). For all large $i$, pick $w_i \in \widehat{\cM}_{i, 0}$ with $w_i \to w_\infty$ and neck charts $\Psi_{w_i} \to \Psi_{w_\infty, \infty}$ in $C^\infty$ (verifying the $(\tilde{\varepsilon}, \tilde{R}, \tilde{L})$-neck condition at $w_i$), and by smooth convergence $\widehat{\cM}_{i, 0} \to M_\infty$ on the extended overlap construct smooth normal-perturbation diffeomorphisms $\Phi^{(0)}_i : \widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}} \xrightarrow{\sim} B_i^{\mathrm{ext}} \subset \widehat{\cK}^+_{i, 0}$ converging in $C^\infty$ to $\widetilde{\Phi}_{\mathrm{cap}, \infty}$. Let $\zeta_i(u, z)$ be the third coordinate of $\Psi_{w_i}^{-1} \circ \Phi^{(0)}_i(u, z)$ on $\widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}} \cap \{\widetilde{Z}_0 - 20 \le z \le \widetilde{Z}_0 + 30\}$, and put $\tilde{\zeta}_i(v, z) := \zeta_i(r_{\mathrm{bowl}}(z) v, z) \to b_0(z - \widetilde{Z}_0)$ in $C^\infty(\overline{D^2(1)} \times [\widetilde{Z}_0 - 2, \widetilde{Z}_0 + 2])$. By the implicit function theorem ($\partial_z \tilde{\zeta}_i \to b_0 \ge 1$), $\tilde{\zeta}_i(v, z) = 0$ has a unique smooth solution $z = \widetilde{Z}_0 + \tilde{\eta}_i(v)$ on $\overline{D^2(1)}$ with $\|\tilde{\eta}_i\|_{C^5(\overline{D^2(1)})} \to 0$. Fixing $\chi_0 \in C_c^\infty((\widetilde{Z}_0 - 1, \widetilde{Z}_0 + 1); [0, 1])$ with $\chi_0(\widetilde{Z}_0) = 1$, define $A_i : \widetilde{\Omega}_{\mathrm{bowl}} \hookrightarrow \widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}}$ to equal $\mathrm{id}$ outside $\{\widetilde{Z}_0 - 1 < z < \widetilde{Z}_0 + 1\}$ and $A_i(r_{\mathrm{bowl}}(z) v, z) := (r_{\mathrm{bowl}}(z'(v, z)) v,\, z'(v, z))$ with $z'(v, z) := z + \chi_0(z)\tilde{\eta}_i(v)$ on $\{\widetilde{Z}_0 - 1 < z < \widetilde{Z}_0 + 1\}$. Then $A_i \to \mathrm{id}$ in $C^5(\widetilde{\Omega}_{\mathrm{bowl}})$, $A_i(\partial_{\mathrm{lat}}\widetilde{\Omega}_{\mathrm{bowl}}) \subset \partial_{\mathrm{lat}}\widetilde{\Omega}_{\mathrm{bowl}}^{\mathrm{ext}}$, and $\widetilde{\Phi}_{\mathrm{cap}, i} := \Phi^{(0)}_i \circ A_i : \widetilde{\Omega}_{\mathrm{bowl}} \xrightarrow{\sim} B_i^+$ maps $\overline{D^2(1)} \times \{\widetilde{Z}_0\}$ diffeomorphically into $D_{w_i}^{\mathrm{flat}}$ with boundary $\partial D^2(1) \times \{\widetilde{Z}_0\}$ mapping onto $\partial D_{w_i}^{\mathrm{flat}} = \widehat{\cM}_{i, 0} \cap \Psi_{w_i}(\{\zeta = 0\})$, so $\widetilde{\Phi}_{\mathrm{cap}, i}(\{z = \widetilde{Z}_0\}) = D_{w_i}^{\mathrm{flat}}$ identically; moreover $\|\rho(w_i)^{-2}\widetilde{\Phi}_{\mathrm{cap}, i}^* g - g_\Eucl\|_{C^2(\widetilde{\Omega}_{\mathrm{bowl}})} \le |b_0^2 - 1| + o_i(1) < \tilde{\varepsilon}$, and $\|\Psi_{w_i}^{-1} \circ \widetilde{\Phi}_{\mathrm{cap}, i}(u, z) - (u, z - \widetilde{Z}_0)\|_{C^2} \le 40|b_0 - 1| + o_i(1) < 0.01$ on $\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\}$ for all large $i$. Finally, to verify~\eqref{eq:bowl-slab-cov}: the image $\widetilde{\Phi}_{\mathrm{cap}, i}(\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\}) \subset N_{w_i}$ meets $D_{w_i}^{\mathrm{flat}} \subset N_{w_i} \cap \{|z_{w_i}| \le 14.5\}$ and its relative frontier in $\widehat{\cK}^+_{i, 0}$ consists solely of the bottom face $\widetilde{\Phi}_{\mathrm{cap}, i}(\{z = \widetilde{Z}_0 - 15\}) \subset \{z_{w_i} \le -14.99\}$ and top face $\widetilde{\Phi}_{\mathrm{cap}, i}(\{z = \widetilde{Z}_0 + 25\}) \subset \{z_{w_i} \ge 24.99\}$, both disjoint from $N_{w_i} \cap \{|z_{w_i}| \le 14.5\}$; hence by connectedness of $N_{w_i} \cap \{|z_{w_i}| \le 14.5\}$ it contains all of $N_{w_i} \cap \{|z_{w_i}| \le 14.5\}$, and any $p = \widetilde{\Phi}_{\mathrm{cap}, i}(u, z) \in N_{w_i} \cap \{|z_{w_i}| \le \Lambda\}$ ($\Lambda \in (0, 14.5]$) obeys $|z - \widetilde{Z}_0 - z_{w_i}(p)| < 0.01 < 0.05$, proving~\eqref{eq:bowl-slab-cov} and~\textup{(iii)} for large $i$, a contradiction in all cases.

\item \emph{(Thinness, inscribed-ball scale control, and small scale of $\cK^+_{t_0}$ near $\cS_{t_0}^+$)} For every $\delta_1 > 0$, there exists $s_* = s_*(\delta_1, t_0) \in (0, \rho_1/10)$ such that for every $q \in \cK^+_{t_0}$ with $0 < d_g(q, \cS_{t_0}^+) \le 4 s_*$, we have $d_g(q, \cM_{t_0}) < \delta_1\, d_g(q, \cS_{t_0}^+)$ and every nearest point $p \in \cM_{t_0}$ to $q$ lies in $\cM_{\reg, t_0}$ with $\rho(p, t_0) < \delta_1\, d_g(q, \cS_{t_0}^+)$ and $d_g(q, p) \le 2.1\,\rho(p, t_0)$.

\emph{Proof of~\textup{(L2)}:} The first two inequalities follow verbatim by contradiction blow-up: if $q_i \in \cK^+_{t_0} \setminus \cS_{t_0}^+$ with $r_i := d_g(q_i, \cS_{t_0}^+) \to 0$ (realized by $x_i \in \cS_{t_0}^+$) violated either bound, rescaling $\cB^+$ around $(x_i, t_0)$ by $r_i^{-1} \to \infty$ produces a limit $\cB_\infty$ singular at $(0, 0)$ (hence a round sphere, ancient oval, or round cylinder becoming extinct at $s = 0$), so by smooth convergence at $s_0 < 0$ and mean-convex nesting~\eqref{eq:mcn-nest}, $\cK^+_{(x_i, t_0), r_i, 0} \cap \overline{B(0, 2)}$ shrinks into an arbitrarily thin neighborhood of $\{0\}$ or a line $\bR v$, contradicting both a ball of radius $\delta_1$ around $\tilde{q}_i$ and a ball of radius $\frac{1}{4} c_0 \delta_1$ beside a sheet of scale $\rloc \ge c_0 \delta_1$ at $\tilde{p}_i$. For the quantitative curvature-scale comparison $d_g(q, p) \le 2.1\,\rho(p, t_0)$: if $d := d_g(q, p) > 0$, the open geodesic ball $B_g(q, d)$ lies entirely inside $\Int(\cK^+_{t_0})$ and touches $\cM_{\reg, t_0}$ (which locally coincides with $\partial \cK^+_{t_0}$ near the regular point $p$) tangentially at $p$ with the same inward unit normal $\nu_{\cK^+}(p)$ (pointing along the minimizing geodesic from $p$ to $q$). Comparing inward mean curvatures at $p$ gives $\rho(p, t_0)^{-1} = H_g(p, t_0) \cdot \nu_{\cK^+}(p) \le H_{\partial B_g(q, d)}(p) \cdot \nu_{\cK^+}(p) \le \frac{2}{d} + 2 K_0 d \le \frac{2.1}{d}$ (using~\eqref{eq:hess-comp} since $d < r_0$ and $K_0 r_0^2 \le 1/100$), hence $d_g(q, p) \le 2.1\,\rho(p, t_0)$.
\end{enumerate}

\noindent\emph{Construction of $W^+$ (and symmetrically $W^-$) via finite maximal disjoint $(\varepsilon_0, 5, 40)$-neck packing.}
Apply~\textup{(L1)} with $(\tilde{\varepsilon}, \tilde{R}, \tilde{L}) = (\varepsilon_0, 5, 40)$ and also with $(\varepsilon_1, 4, 35)$ on the same neighborhood $U_{\rho_1}(\cS_{t_0}^+)$ (taking the smaller $\rho_1$ and larger $C_1$), and apply~\textup{(L2)} with $\delta_1 := (100 C_1)^{-1}$ to obtain $s_* \in (0, \rho_1/10)$ (shrunk so $\overline{B_g(\cS_{t_0}^+, 4s_*)} \Subset U_{\rho_1}(\cS_{t_0}^+)$ is disjoint from $\cS_{t_0}^-$). Then every $q \in \cK^+_{t_0}$ with $0 < d_g(q, \cS_{t_0}^+) \le 4 s_*$ has $d_g(q, \cM_{t_0}) < \frac{1}{100 C_1} d_g(q, \cS_{t_0}^+)$ and nearest point $p \in \cM_{\reg, t_0}$ obeying $C_1 \rho(p, t_0) < \frac{1}{100} d_g(q, \cS_{t_0}^+)$ and $d_g(q, p) \le 2.1\,\rho(p, t_0)$. On the compact shell $A_0 := \{p \in \cM_{t_0} : s_* \le d_g(p, \cS_{t_0}^+) \le 2 s_*\} \subset \cM_{\reg, t_0}$, we have $\rho_{\min} := \inf_{A_0} \rho(\cdot, t_0) > 0$. Let $\cN_0(A_0) \subset A_0$ be the set of $(\varepsilon_0, 5, 40)$-neck centers in $A_0$, and choose a \emph{maximal} collection of points $p_1, \dots, p_M \in \cN_0(A_0)$ whose enlarged packing boxes $Q^+_{p_k} = \Psi_{p_k}(B^{\bR^2}(0, 1.5) \times [-6, 6]) \cap \cK^+_{t_0}$ are pairwise disjoint. This collection is finite because each $Q^+_{p_k}$ captures surface area $\cH^2_g(\cM_{t_0} \cap Q^+_{p_k}) \ge 6\pi \rho_{\min}^2 > 0$ while $\cH^2_g(\cM_{\reg, t_0}) \le \cH^2_g(\Sigma) < \infty$; in particular, the planar disks $D_{p_1}^{\mathrm{flat}}, \dots, D_{p_M}^{\mathrm{flat}} \subset \cK^+_{t_0} \cap \{0.9 s_* < d_g(\cdot, \cS_{t_0}^+) < 2.1 s_*\}$ are pairwise disjoint and disjoint from $\cS_{t_0}^+$.

Define $\Omega^+_0$ to be the union of all connected components of $(\cK^+_{t_0} \cap \{d_g(\cdot, \cS_{t_0}^+) \le 3 s_*\}) \setminus \bigcup_{k=1}^M D_{p_k}^{\mathrm{flat}}$ that do not intersect $\{d_g(\cdot, \cS_{t_0}^+) = 3 s_*\}$. We claim that $\cK^+_{t_0} \cap \{d_g(\cdot, \cS_{t_0}^+) \le \frac{1}{2} s_*\} \subset \Omega^+_0$. Indeed, suppose by contradiction that some connected component $U$ of $(\cK^+_{t_0} \cap \{d_g \le 3 s_*\}) \setminus \bigcup_{k=1}^M D_{p_k}^{\mathrm{flat}}$ meets both $\{d_g \le \frac{1}{2} s_*\}$ and $\{d_g = 3 s_*\}$. By connectedness, $U$ contains a point $q \in U$ with $d_g(q, \cS_{t_0}^+) = \frac{3}{2} s_*$. Let $p \in \cM_{\reg, t_0}$ be nearest to $q$; by~\textup{(L2)}, $d_g(q, p) < \frac{1}{50} s_*$, $C_1 \rho(p, t_0) < \frac{1}{50} s_*$ (so $p \in \{1.4 s_* < d_g < 1.6 s_*\} \subset \Int(A_0)$), and the minimizing geodesic segment $\gamma_{p q} \subset \cK^+_{t_0}$ from $p$ to $q$ leaves $p$ along the inward unit normal $\nu_{\cK^+}(p)$ with length $d_g(q, p) \le 2.1\,\rho(p, t_0)$. Checking~\textup{(L1)} (with $(\varepsilon_0, 5, 40)$) at $p$:
\begin{itemize}
\item Alternative~\textup{(ii)} (closed $S^2$ bounding a connected component $B^3 \subset \cK^+_{t_0} \cap B_g(p, C_1\rho(p)) \subset \{1.3 s_* < d_g < 1.7 s_*\}$): since $\gamma_{p q} \subset \cK^+_{t_0}$ starts at $p \in \partial B^3$, we have $q \in B^3$, forcing $U \subset B^3$ and contradicting that $U$ meets $\{d_g = 3 s_*\}$;
\item Alternative~\textup{(iii)} ($\varepsilon_0$-cap $B \subset \{1.3 s_* < d_g < 1.7 s_*\}$ bounded in $\cK^+_{t_0}$ solely by an $(\varepsilon_0, 5, 40)$-neck disk $D_w^{\mathrm{flat}}$ with $w \in \Int(A_0)$): since $p \in K \subset \partial B$ satisfies $\rho(p) \le 1.2\,\rho(w)$ and $z(\widetilde{\Phi}_{\mathrm{cap}}^{-1}(p)) \le \widetilde{Z}_0 - 20$, the inward segment $\gamma_{p q} \subset \cK^+_{t_0}$ of length $\le 2.1\,\rho(p) \le 2.6\,\rho(w) \ll 19\,\rho(w)$ cannot reach $D_w^{\mathrm{flat}} = \widetilde{\Phi}_{\mathrm{cap}}(\{z = \widetilde{Z}_0\})$, so $q \in B$ literally! Since $U$ leaves $B$, $U$ must intersect $D_w^{\mathrm{flat}}$ at some point $q' \in U \cap D_w^{\mathrm{flat}}$, which lies at axial coordinate $z_w(q') = 0$ in the $(\varepsilon_0, 5, 40)$-neck $N_w$;
\item Alternative~\textup{(i)} ($p \in \cN_0(A_0)$): in $\Psi_p$-coordinates, the inward normal geodesic segment $\gamma_{p q} \subset \cK^+_{t_0}$ of normalized length $\le 2.1$ starts at $(1, 0, 0)$ in direction $(-1, 0, 0) + O(\varepsilon_0)$ and stays inside the tubular interior $\{0 \le r \le 1 + u_p(\theta, z),\, |z| \le 40\}$, so $q \in N_p$ literally with $|z_p(q)| \le 0.1$.
\end{itemize}
Thus in both remaining alternatives, $U$ contains a point $q' \in U \cap N_y$ for some $(\varepsilon_0, 5, 40)$-neck center $y \in \cN_0(A_0)$ with $d_g(y, \cS_{t_0}^+) \in (1.35 s_*, 1.65 s_*)$ and $|z_y(q')| \le 0.1$ (write $\Psi_y^{-1}(q') = (x_0, y_0, z_0)$). On the neck $N_y \cong D^2 \times [-40, 40] \subset \{1.25 s_* < d_g < 1.75 s_*\}$, consider the points $y_\pm \in \cM_{\reg, t_0} \cap \Int(A_0)$ at axial coordinates $z_y(y_\pm) = z_0 \pm 15$ (with $\Psi_y^{-1}(y_+) = (x_1, y_1, z_0 + 15)$). On the $+z$ side, we show that either $U$ is already trapped inside $\{1.1 s_* < d_g < 1.9 s_*\}$ or there is a packing disk $D_+ = D_{p_{k_+}}^{\mathrm{flat}}$ that is a complete smooth graph $z_y = h_+(x_1, x_2)$ across $N_y$ inside $\{-0.3 \le z_y \le 27.5\}$ with $q' \in \{z_y < h_+\}$:
\begin{itemize}
\item If $y_+ \in \cN_0(A_0)$, applying Claim~\ref{clm:neck-trans}(a) to $(y, y_+)$ at $w = y_+$ with $[z_1, z_2] = [-6, 6]$ (noting $|z_y(y_+)| + 6 \le 21.1 \le 35 = L_0 - 5$) gives $Q^+_{y_+} \subset N_y \cap \{8.8 \le z_y \le 21.2\}$. By maximality of $\{Q^+_{p_k}\}$, $Q^+_{y_+}$ meets some $Q^+_{p_{k_+}}$ at a point $v \in N_y \cap N_{p_{k_+}}$ with $z_y(v) \in [8.8, 21.2]$ and $|z_{p_{k_+}}(v)| \le 6$. Applying Claim~\ref{clm:neck-trans}(a)--(b) to $(y, p_{k_+})$ at $v$ with the interval $[z_1, z_2] = [\min(z_{p_{k_+}}(v), -0.2),\, \max(z_{p_{k_+}}(v), 0.2)]$ (noting $z_2 - z_1 \le 6.2$ and $|z_y(v)| + 6.2 \le 27.4 \le 35$) shows that $D_+ := D_{p_{k_+}}^{\mathrm{flat}}$ is a smooth graph $z_y = h_+(x_1, x_2)$ cutting completely across $N_y$ with $h_+ \in [z_y(v) - 6.1,\, z_y(v) + 6.1] \subset [2.7, 27.3]$. Since $z_0 \le 0.1 < 2.7 \le h_+$, we have $q' \in \{z_y < h_+\}$.
\item If $y_+ \notin \cN_0(A_0)$, then~\textup{(L1)} (with $(\varepsilon_0, 5, 40)$) places $y_+$ either in a closed $S^2$ component $B^3 \subset \{1.15 s_* < d_g < 1.85 s_*\}$ (since $q'$ joins to $y_+$ inside $N_y \subset \cK^+_{t_0}$, this forces $q' \in B^3$ and hence $U \subset B^3$, contradiction) or in an $\varepsilon_0$-cap $B_+ \subset \{1.15 s_* < d_g < 1.85 s_*\}$ bounded by $D_{w_+}^{\mathrm{flat}}$ ($w_+ \in \cN_0(A_0)$, where~\textup{(L2)} at $w_+$ gives $25\rho(w_+, t_0) < 0.005 s_*$) with $z_{\mathrm{bowl}}(y_+) \le \widetilde{Z}_0 - 20$. By maximality of $\{Q^+_{p_k}\}$, $Q^+_{w_+}$ meets some $Q^+_{p_{k_+}}$ at a point $v$ with $|z_{w_+}(v)| \le 6$ and $|z_{p_{k_+}}(v)| \le 6$; applying Claim~\ref{clm:neck-trans}(a)--(b) to $(w_+, p_{k_+})$ at $v$ (with $[z_1, z_2] = [\min(z_{p_{k_+}}(v), -0.2),\, \max(z_{p_{k_+}}(v), 0.2)]$, $|z_{w_+}(v)| + 6.2 \le 12.2 \le 35$) shows that $D_+ := D_{p_{k_+}}^{\mathrm{flat}} = \Psi_{w_+}(\{(x_1, x_2, h(x_1, x_2)) \in \Psi_{w_+}^{-1}(\cK^+_{t_0})\}) \subset N_{w_+} \cap \{|z_{w_+}| \le 12.2\}$ with $|h| \le 12.2$ and $|\nabla h| \le 0.06$ on $B^{\bR^2}(0, 1.15)$. By~\eqref{eq:bowl-slab-cov} ($\Lambda = 12.2$), $D_+ \subset \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 12.3 \le z_{\mathrm{bowl}} \le \widetilde{Z}_0 + 12.3\})$; writing $T = (T_{12}, T_3) := \Psi_{w_+}^{-1} \circ \widetilde{\Phi}_{\mathrm{cap}}$ and parametrizing $\widetilde{\Omega}_{\mathrm{bowl}} \cap \{\widetilde{Z}_0 - 14 \le z \le \widetilde{Z}_0 + 14\}$ by $(v, z) \mapsto (r_{\mathrm{bowl}}(z) v, z)$ ($v \in \overline{D^2(1)}$, so $|T_{12}(r_{\mathrm{bowl}}(z) v, z)| \le 1.05 + 0.01 = 1.06 < 1.15$), the equation $F(v, z) := T_3(r_{\mathrm{bowl}}(z) v, z) - h(T_{12}(r_{\mathrm{bowl}}(z) v, z)) = 0$ satisfies $\partial_z F \ge 0.98 - 0.06\cdot 0.03 > 0.9$ (using $|r'_{\mathrm{bowl}}| \le 0.002$ and $\|T(u, z) - (u, z - \widetilde{Z}_0)\|_{C^2} < 0.01$) with $F(v, \widetilde{Z}_0 - 14) < 0 < F(v, \widetilde{Z}_0 + 14)$, so $D_+$ pulls back to a smooth graph $\{(r_{\mathrm{bowl}}(\widetilde{h}(v)) v, \widetilde{h}(v)) : v \in \overline{D^2(1)}\}$ cutting completely across $\widetilde{\Omega}_{\mathrm{bowl}}$ inside $\{\widetilde{Z}_0 - 13 \le z_{\mathrm{bowl}} \le \widetilde{Z}_0 + 13\}$, bounding the lower compact smooth $3$-ball $B'_+ := \widetilde{\Phi}_{\mathrm{cap}}(\{(r_{\mathrm{bowl}}(z) v, z) \in \widetilde{\Omega}_{\mathrm{bowl}} : z \le \widetilde{h}(v)\}) \subset B_+^+ \subset \{1.1 s_* < d_g < 1.9 s_*\}$ whose entire frontier in $\cK^+_{t_0}$ is $D_+$ and whose interior in $\cK^+_{t_0}$ contains $y_+$ (as $z_{\mathrm{bowl}}(y_+) \le \widetilde{Z}_0 - 20 < \widetilde{Z}_0 - 13$). If $q' \in B'_+$, then $q' \notin D_+ = \partial_{\cK^+_{t_0}} B'_+$ traps $U \subset B'_+ \subset \{1.1 s_* < d_g < 1.9 s_*\}$, contradiction. Otherwise $q' \notin B'_+$; consider the explicit piecewise-linear path $\gamma : [0, 1] \to N_y$ given in $\Psi_y$-coordinates by the radial segment in $\{z_y = z_0\}$ from $(x_0, y_0, z_0)$ to $(0, 0, z_0)$, followed by the center-axis segment $(0, 0, z)$ from $z = z_0$ to $z = z_0 + 15$, followed by the radial segment in $\{z_y = z_0 + 15\}$ from $(0, 0, z_0 + 15)$ to $(x_1, y_1, z_0 + 15)$ (which lies entirely in the tubular interior $N_y$ with $z_y(\gamma(s)) \in [z_0, z_0 + 15] \subset [-0.1, 15.1]$ everywhere). Because $\gamma(0) = q' \notin B'_+$ and $\gamma(1) = y_+ \in \Int_{\cK^+_{t_0}}(B'_+)$, $\gamma$ must intersect $\partial_{\cK^+_{t_0}} B'_+ = D_+$ at some point $u \in D_+ \cap N_y$ with $z_y(u) \in [-0.1, 15.1]$ and $z_{p_{k_+}}(u) = 0$. Applying Claim~\ref{clm:neck-trans}(a)--(b) to $(y, p_{k_+})$ at $u$ with $[z_1, z_2] = [-0.2, 0.2]$ ($|z_y(u)| + 0.2 \le 15.3 \le 35$) shows that $D_+$ is a smooth graph $z_y = h_+(x_1, x_2)$ cutting completely across $N_y$ with $|h_+ - z_y(u)| \le 0.11$ (so $h_+ \in [-0.3, 15.3]$ and $\operatorname{osc} h_+ \le 0.12$), splitting $N_y \setminus D_+$ into the two connected components $N_y^< = \{z_y < h_+\}$ and $N_y^> = \{z_y > h_+\}$. Because $D_+ = \partial_{\cK^+_{t_0}} B'_+$ is a two-sided properly embedded smooth disk in $\cK^+_{t_0}$, one of $N_y^<, N_y^>$ lies in $\Int_{\cK^+_{t_0}}(B'_+)$ and the other is disjoint from $B'_+$; since $y_+ \in \Int_{\cK^+_{t_0}}(B'_+)$ and $q' \notin B'_+ \cup D_+$, $y_+$ and $q'$ lie in opposite components of $N_y \setminus D_+$. We cannot have $y_+ \in N_y^<$ and $q' \in N_y^>$, for then $z_y(y_+) < h_+(x_1, y_1) \le h_+(x_0, y_0) + 0.12 < z_y(q') + 0.12$, contradicting $z_y(y_+) = z_y(q') + 15$. Hence $q' \in N_y^< = \{z_y < h_+\}$ and $y_+ \in N_y^>$.
\end{itemize}
Symmetrically on the $-z$ side at $y_-$, unless $U$ is already trapped inside $\{1.1 s_* < d_g < 1.9 s_*\}$, we obtain a packing disk $D_- = D_{p_{k_-}}^{\mathrm{flat}}$ cutting completely across $N_y$ inside $\{-27.5 \le z_y \le 0.3\}$ with $q' \in N_y^>(D_-)$. Writing $q' = \Psi_y(\Theta_y(v_0, z_0))$ ($v_0 \in \overline{D^2(1)}$) in the straightened solid-cylinder coordinates of Claim~\ref{clm:neck-trans}(b), the straightened graphs $\tilde{h}_-, \tilde{h}_+ : \overline{D^2(1)} \to [-28, 28]$ of $D_-, D_+$ over the common closed unit disk $\overline{D^2(1)}$ satisfy $\tilde{h}_-(v_0) < z_0 < \tilde{h}_+(v_0)$; hence $D_- \neq D_+$, so $D_- \cap D_+ = \emptyset$ (distinct packing disks), and the common-domain ordering in Claim~\ref{clm:neck-trans}(b) forces $\tilde{h}_- < \tilde{h}_+$ identically on $\overline{D^2(1)}$. Putting $W_{-, +} := \Psi_y(\Theta_y(\{(v, z) \in \overline{D^2(1)} \times [-40, 40] : \tilde{h}_-(v) < z < \tilde{h}_+(v)\})) \subset N_y \cap \{-28 < z_y < 28\} \subset \{1.1 s_* < d_g < 1.9 s_*\}$, because $\partial_{\cK^+_{t_0}} W_{-, +} = D_- \cup D_+ \subset \bigcup_{k=1}^M D_{p_k}^{\mathrm{flat}}$, the set $W_{-, +} \setminus \bigcup_{k=1}^M D_{p_k}^{\mathrm{flat}}$ is open and closed in $(\cK^+_{t_0} \cap \{d_g \le 3 s_*\}) \setminus \bigcup_{k=1}^M D_{p_k}^{\mathrm{flat}}$ and contains $q'$, forcing $U \subset W_{-, +} \subset \{1.1 s_* < d_g < 1.9 s_*\}$ and contradicting that $U$ meets $\{d_g = 3 s_*\}$.

Now partition the finite packing index set $\{1, \dots, M\}$ according to which sides of each cross-sectional disk $D_{p_k}^{\mathrm{flat}}$ inside its two-sided collar $Q_{p_k} \setminus D_{p_k}^{\mathrm{flat}}$ belong to $\Omega^+_0$: let $\mathcal{F}_{\mathrm{int}}$ be the set of indices $k$ for which \emph{both} sides of $D_{p_k}^{\mathrm{flat}}$ in $Q_{p_k} \setminus D_{p_k}^{\mathrm{flat}}$ lie in $\Omega^+_0$, let $\mathcal{F}_{\mathrm{fr}}$ be the set of indices $k$ for which \emph{exactly one} side lies in $\Omega^+_0$ (and the opposite side lies in a component meeting $\{d_g = 3 s_*\}$), and let $\mathcal{F}_{\mathrm{ext}}$ be the remaining indices (neither side in $\Omega^+_0$). Define the explicitly filled union
\[
\Omega^+ := \Omega^+_0 \;\cup\; \bigcup_{k \in \mathcal{F}_{\mathrm{int}}} D_{p_k}^{\mathrm{flat}} \;\subset\; \cK^+_{t_0}.
\]
Because the boxes $Q_{p_1}, \dots, Q_{p_M}$ are pairwise disjoint, this filled union satisfies all four required frontier and containment properties directly: (i)~for every $k \in \mathcal{F}_{\mathrm{int}}$, the entire two-sided collar $Q_{p_k}$ lies inside $\Omega^+$, so every internal cut $D_{p_k}^{\mathrm{flat}}$ lies in the relative interior of $\Omega^+$ in $\cK^+_{t_0}$; (ii)~for every $k \in \mathcal{F}_{\mathrm{ext}}$, the entire two-sided collar $Q_{p_k}$ lies in $\cK^+_{t_0} \setminus \Omega^+$, so $D_{p_k}^{\mathrm{flat}}$ stays at strictly positive distance from $\Omega^+$; (iii)~the relative frontier $\partial_{\cK^+_{t_0}} \Omega^+$ in $\cK^+_{t_0}$ equals the finite disjoint union $\bigsqcup_{k \in \mathcal{F}_{\mathrm{fr}}} D_{p_k}^{\mathrm{flat}}$ (re-indexed as $D_1^{\mathrm{flat}}, \dots, D_m^{\mathrm{flat}}$), and by definition of $\mathcal{F}_{\mathrm{fr}}$ each remaining frontier disk $D_j^{\mathrm{flat}}$ has a \emph{unique} $\Omega^+$-side (say $z < 0$ in $\Psi_{p_j}$-coordinates) and opposite exterior side ($z > 0$ in $\cK^+_{t_0} \setminus \cl(\Omega^+)$); and (iv)~$\cK^+_{t_0} \cap \{d_g \le \frac{1}{2} s_*\} \subset \Omega^+_0 \subset \Omega^+ \subset \cl(\Omega^+) \subset \{d_g < 3 s_*\} \Subset U_{\rho_1}(\cS_{t_0}^+)$. Inside each disjoint $(\varepsilon_0, 5, 40)$-neck box $\Psi_{p_j}(B^{\bR^2}(0, 2) \times [-4, 4])$, define the extended smooth slightly \emph{outward-bowed} (relative to $\Omega^+$, so that its mean curvature vector points strictly inward into $z < \eta_0(1.1 - x^2 - y^2)$) spherical cap surface
\[
S_j := \Psi_{p_j}\Big(\big\{(x, y, z) : z = \eta_0(1.1 - x^2 - y^2),\; x^2 + y^2 \le 1.3^2\big\}\Big),
\]
which has strict inward mean curvature $H_{S_j} \cdot \nu_{\text{into } \{z < \eta_0(1.1 - r^2)\}} \ge \eta_0 \rho(p_j)^{-1} > 0$ uniformly across the entire extended disk $\{x^2 + y^2 \le 1.3^2\}$, and set $D_j := S_j \cap \cK^+_{t_0}$. Then $D_j$ meets $\cM_{t_0}$ transversely along a smooth cross-sectional circle $\Gamma_j := \partial D_j = S_j \cap \cM_{t_0} \subset \Psi_{p_j}(\{0.95 < \sqrt{x^2 + y^2} < 1.05\})$ at interior dihedral angle $\frac{\pi}{2} + O(\eta_0 + \varepsilon_0) < \pi$, while $S_j \setminus D_j \subset N^3 \setminus \cK^+_{t_0}$. Enlarging $\Omega^+$ by the relatively open bowed lenses $\{0 \le z < \eta_0(1.1 - x^2 - y^2)\} \cap \cK^+_{t_0}$ inside each $Q_{p_j}$ yields a relatively open subset $\Omega^+_{\mathrm{bow}} \subset \cK^+_{t_0}$ with relative frontier $\partial_{\cK^+_{t_0}} \Omega^+_{\mathrm{bow}} = D_1 \sqcup \dots \sqcup D_m$ and compact closure $\cl(\Omega^+_{\mathrm{bow}}) = \Omega^+_{\mathrm{bow}} \sqcup D_1 \sqcup \dots \sqcup D_m$. Taking a sufficiently thin smooth open thickening of $\Omega^+_{\mathrm{bow}}$ into $N^3 \setminus \cK^+_{t_0}$ whose boundary coincides with the extended cap $S_j$ across $\Gamma_j$ (and tapers smoothly off $S_j$ outside $x^2 + y^2 \ge 1.25^2$, disjoint from $\cK^+_{t_0}$) yields a precompact smooth open neighborhood $W^+ \Subset U_{\rho_1}(\cS_{t_0}^+)$ of $\cS_{t_0}^+$ with closure $\cl(W^+)$ satisfying: (a)~$\cK^+_{t_0} \cap W^+ = \Omega^+_{\mathrm{bow}}$ (relatively open in $\cK^+_{t_0}$), (b)~$\cK^+_{t_0} \cap \cl(W^+) = \cl(\Omega^+_{\mathrm{bow}}) = \Omega^+_{\mathrm{bow}} \sqcup D_1 \sqcup \dots \sqcup D_m$ (compact), (c)~$S_j \cap \Psi_{p_j}(\{x^2 + y^2 \le 1.2^2\}) \subset \partial W^+$, (d)~$\partial W^+ \cap \cK^+_{t_0} = D_1 \sqcup \dots \sqcup D_m$, and (e)~$\partial W^+ \cap \cM_{t_0} = \Gamma_1 \sqcup \dots \sqcup \Gamma_m$.

Because the finitely many compact solid boxes $Q^+_{p_1}, \dots, Q^+_{p_m}$ are pairwise disjoint at $t_0$, they have strictly positive separation $d_{\mathrm{sep}} := \min_{i \neq j} d_g(Q^+_{p_i}, Q^+_{p_j}) > 0$ (when $m \ge 2$; vacuous if $m \le 1$). Applying Claim~\ref{clm:neck-trans}(c) to each of the finitely many $(\varepsilon_0, 5, 40)$-neck centers $p_1, \dots, p_m$ (and symmetrically on $\partial W^-$), choose $\delta \in (0, \min_j \delta_{p_j}]$ small enough that on $[t_0 - \delta, t_0 + \delta]$, $\cM_t$ evolves smoothly in $C^4$ near $(\cM_{t_0} \setminus (W^+ \cup W^-)) \cup \partial W^+ \cup \partial W^-$ and inside each $\Psi_{p_j}(\overline{B^{\bR^2}(0, 4.9)} \times [-39.5, 39.5])$ the graph function $u_{j, t}$ of $\cM_t$ stays so $C^4$-close to $u_{j, t_0}$ that $\Psi_{p_j}(\{0 \le r \le 1 + u_{j, t}(\theta, z),\, |z| \le 4.5\}) \subset B_g(Q^+_{p_j}, \frac{1}{4} d_{\mathrm{sep}})$ (when $m \ge 2$), and: (i)~for every $t \in [t_0 - \delta, t_0 + \delta]$ and every $j$, $\partial W^+ \cap \cM_t = \bigsqcup_{j=1}^m \Gamma_j(t)$ where $\Gamma_j(t) := S_j \cap \cM_t \subset \Psi_{p_j}(\{0.9 < \sqrt{x^2 + y^2} < 1.1,\, |z| \le 0.02\})$ meets $S_j$ transversely at convex interior dihedral angle $\frac{\pi}{2} + O(\eta_0 + \varepsilon_1) < \pi$; (ii)~$\partial W^+ \cap \cK^+_t = \bigsqcup_{j=1}^m D_j(t)$ where $D_j(t) := S_j \cap \cK^+_t$ has boundary $\partial D_j(t) = \Gamma_j(t)$ and strict inward mean curvature $H_{D_j(t)} \cdot \nu_{\text{into } W^+} \ge \frac{1}{2}\eta_0 \rho(p_j)^{-1} > 0$; (iii)~by Claim~\ref{clm:neck-trans}(c), \emph{every} point $q \in \Gamma_j(t)$ (in particular, a chosen center $q_j(t) \in \Gamma_j(t)$) is the center of a genuine $(\varepsilon_1, 4, 35)$-neck $\Psi_{q_j(t)} : B^{\bR^2}(0, 4) \times [-35, 35] \hookrightarrow \Psi_{p_j}(B^{\bR^2}(0, 4.5) \times [-36, 36])$ with $\|\Phi_{p_j, q_j(t)} - R_{\theta_0, z_0}\|_{C^3} < \frac{1}{20}\varepsilon_1$ (in particular, $S_j$ pulls back in $\Psi_{q_j(t)}$-coordinates to a smooth graph $z = g_j(u_1, u_2)$ over $\overline{B^{\bR^2}(0, 1.2)}$ with $|g_j| \le 0.04$ and $|\nabla g_j| \le 0.04$, so $D_j(t)$ satisfies the disk hypothesis of Claim~\ref{clm:neck-trans}(b) with $D_j(t) \subset Q_{q_j(t)}$); moreover, since $\Phi_{p_j, q_j(t)}(B^{\bR^2}(0, 1.5) \times [-4, 4]) \subset B^{\bR^2}(0, 1.6) \times [-4.5, 4.5]$ and $\Psi_{p_j}^{-1}(\cK^+_t) = \{0 \le r \le 1 + u_{j, t}\}$, each recentered compact solid box satisfies $Q_{q_j(t)} \subset \Psi_{p_j}(\{0 \le r \le 1 + u_{j, t}(\theta, z),\, |z| \le 4.5\}) \subset B_g(Q^+_{p_j}, \frac{1}{4} d_{\mathrm{sep}})$ (when $m \ge 2$), guaranteeing that the recentered solid packing boxes $\{Q_{q_j(t)}\}_{j=1}^m$ are \emph{pairwise disjoint} for every $t \in [t_0 - \delta, t_0 + \delta]$ (and symmetrically on $\partial W^-$); (iv)~$\cM_t \cap \cl(W^\pm) \subset U_{\rho_1}(\cS_{t_0}^\pm)$; and (v)~$W^\pm \times [t_0 - \delta, t_0 + \delta]$ lies inside the Step~4 mean-convex neighborhood balls. Fix any regular times $t_- \in (t_0 - \delta, t_0) \cap \cT_{\reg}$ and $t_+ \in (t_0, t_0 + \delta) \cap \cT_{\reg}$ (assuming $\cM_{t_-}$ is orientable), and denote the compact cut surfaces $S_- := \cM_{t_-} \cap \cl(W^+)$ and $S_+ := \cM_{t_+} \cap \cl(W^+)$ (and symmetrically in $\cl(W^-)$):
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Outside $W^+ \cup W^-$, $\cM_t$ evolves by smooth isotopy, so $\cM_{t_-} \setminus (W^+ \cup W^-) \cong \cM_{t_+} \setminus (W^+ \cup W^-)$ with identical boundary circles $\Gamma_j$.
\item \emph{(Topological disk-cutting and maximal disjoint $(\varepsilon_1, 4, 35)$-neck packing classification of $R_-$ and $S_\pm$)} Consider any connected component $R_-$ of the compact cut region $\cK^+_{t_-} \cap \cl(W^+)$ (a compact smooth $3$-manifold with corners along $\partial W^+$, and symmetrically in $\cl(W^-)$), and let $S_{R_-} := \partial R_- \cap \cM_{t_-}$ and $\mathcal{D}_\partial(R_-) := \{D_j(t_-) : D_j(t_-) \subset \partial R_-\}$ denote its entire lateral boundary and boundary-disk collection.

\emph{Geodesic-curvature Gauss--Bonnet lower bound and Alexander disk-cutting lemma:} Observe first that for \emph{any} cutting disk $D \subset \cK^+_{t_-}$ that is either a flat cross-sectional disk $D_y^{\mathrm{flat}}$ of an $(\varepsilon_1, 4, 35)$-neck or an outward-bowed boundary disk $D_j(t_-) = S_j \cap \cK^+_{t_-}$ inside its $(\varepsilon_1, 4, 35)$-neck, the boundary circle $C := \partial D \subset \cM_{t_-}$ is $C^2$-$O(\varepsilon_1)$-close in its $\rho$-normalized neck chart to a horizontal cross-sectional circle $\{z = \text{const},\, r = 1\}$ on the round unit cylinder $S^1(1) \times \bR$ (for $D_j(t_-)$, note that $\{z = \eta_0(1.1 - r^2)\} \cap \{r = 1\} = \{z = 0.1\eta_0,\, r = 1\}$ is exact on the unperturbed cylinder!), whose geodesic curvature vanishes identically. Hence $\left|\int_C \kappa_g\, ds_g\right| < 0.01$. Consequently, by the Gauss--Bonnet theorem, \emph{every} compact smooth $2$-disk $\Delta \subset \cM_{t_-}$ bounded by $C = \partial D$ carries total intrinsic Gauss curvature
\begin{equation}\label{eq:gb-disk}
  \int_\Delta K_\Delta\, d\cH^2_g = 2\pi - \int_C \kappa_g\, ds_g > 1.99\pi.
\end{equation}
Second, let $B \cong B^3$ be any compact smooth $3$-ball (possibly with corners along a boundary circle dividing $\partial B \cong S^2$ into two smooth $2$-disks) and let $D_1, \dots, D_\ell \subset B$ ($\ell \ge 1$) be pairwise disjoint properly embedded smooth $2$-disks in $B$ meeting $\partial B$ transversely along smooth circles $C_r = \partial D_r \subset \partial B$. By the smooth Jordan--Schoenflies theorem in $S^2$ and the smooth Alexander--Schoenflies theorem in $\bR^3$ (applied inductively to each $D_r$ inside $B \hookrightarrow \bR^3$), cutting $B$ along $D_1, \dots, D_\ell$ decomposes $B$ into $\ell + 1$ compact smooth $3$-balls (with corners along $\bigcup C_r$) whose dual adjacency graph $T$ (vertices $=$ pieces, edges $=$ disks $D_r$) is a finite \emph{tree} with $\ell + 1$ vertices and $\ell$ edges. Any vertex of $T$ of degree~$1$ is a capped $3$-ball $\cong B^3_+$ (meeting $\bigcup D_r$ in one disk), and any vertex of degree~$2$ is a smooth $3$-ball with two disjoint boundary disks in $\partial B^3 \cong S^2$, hence diffeomorphic (via the smooth isotopy extension theorem on $B^3$---extending an ambient smooth isotopy of $S^2$ carrying the two disjoint boundary disks to antipodal spherical caps using a smooth radial cutoff vanishing near the center of $B^3$) to the solid cylinder $D^2 \times [0, 1]$ (with lateral boundary $S^1 \times [0, 1]$).

\emph{Oval/sphere case:} Suppose some point $x \in S_{R_-}$ satisfies~\textup{(L1)(ii)} (with $(\varepsilon_1, 4, 35)$). Then the connected component $\Sigma_0$ of $\cM_{t_-}$ containing $x$ bounds a compact smooth $3$-ball $B^3 \subset \cK^+_{t_-}$ with $K_{\Sigma_0} > 0$ everywhere on $\Sigma_0$ and $\int_{\Sigma_0} K_{\Sigma_0}\, d\cH^2_g = 4\pi$. Since $R_- \subset \cK^+_{t_-}$ is connected and meets the connected component $B^3$ of $\cK^+_{t_-}$, we have $R_- \subset B^3$ ($R_-$ is a connected component of $B^3 \cap \cl(W^+)$). If $\Sigma_0 \cap \partial W^+ = \emptyset$, then $B^3 \Subset W^+$ and $(R_-, S_{R_-}) = (B^3, S^2)$. If instead $\Sigma_0 \cap \partial W^+ \neq \emptyset$, then the pairwise disjoint boundary disks $D_1, \dots, D_\ell \subset \partial W^+ \cap B^3$ ($\ell \ge 1$) are properly embedded smooth $2$-disks in $B^3$ cutting $B^3$ into a tree $T$ of $\ell + 1$ smooth $3$-balls. Every leaf (degree-$1$ vertex) of $T$ has lateral boundary a smooth $2$-disk $\Delta_a \subset \Sigma_0$ bounded by one $C_r = \partial D_r$, and distinct leaves give pairwise disjoint disks $\Delta_1, \dots, \Delta_m \subset \Sigma_0$. Since $K_{\Sigma_0} > 0$ everywhere on $\Sigma_0$,~\eqref{eq:gb-disk} gives
\[
  m \cdot 1.99\pi < \sum_{a=1}^m \int_{\Delta_a} K_{\Sigma_0}\, d\cH^2_g \le \int_{\Sigma_0} K_{\Sigma_0}\, d\cH^2_g = 4\pi \implies m \le 2.
\]
A finite tree with $\ell \ge 1$ edges and at most $2$ leaves is a \emph{path}, so every vertex of $T$ has degree~$1$ ($B^3_+$, lateral boundary $D^2$) or degree~$2$ ($D^2 \times [0, 1]$, lateral boundary $S^1 \times [0, 1]$). As a connected component of $B^3 \cap \cl(W^+)$ bounded along $\partial W^+$ by these disks, $(R_-, S_{R_-})$ equals either $(B^3_+, D^2)$ or $(D^2 \times [0, 1], S^1 \times [0, 1])$.

\emph{General neck-and-cap case:} Suppose now that \emph{every} point of $S_{R_-}$ satisfies~\textup{(L1)(i)} or~\textup{(L1)(iii)} (with $(\varepsilon_1, 4, 35)$). Starting simultaneously from \emph{all} boundary neck boxes $\{Q_{q_j(t_-)} : D_j(t_-) \in \mathcal{D}_\partial(R_-)\}$, extend to a \emph{maximal} collection of pairwise disjoint solid $(\varepsilon_1, 4, 35)$-neck boxes $\{Q_{q_j(t_-)} : D_j(t_-) \in \mathcal{D}_\partial(R_-)\} \cup \{Q_{y_1}, \dots, Q_{y_K}\}$, where each $y_k \in S_{R_-} \cap W^+$ is an interior $(\varepsilon_1, 4, 35)$-neck center with $Q_{y_k} \Subset W^+$. This collection is finite because $S_{R_-}$ is compact smooth ($\inf_{S_{R_-}} \rho > 0$), so each $Q_{y_k}$ captures surface area $\ge 4\pi(\inf_{S_{R_-}} \rho)^2$. Set $\mathcal{D} := \{D_{y_1}^{\mathrm{flat}}, \dots, D_{y_K}^{\mathrm{flat}}\} \subset R_- \cap W^+$. Note that $\mathcal{D} \cup \mathcal{D}_\partial(R_-)$ is nonempty (if $\mathcal{D}_\partial(R_-) = \emptyset$, then $R_- \Subset W^+$ is a closed connected component of $\cK^+_{t_-}$ inside $W^+$, so if $S_{R_-}$ had no $(\varepsilon_1, 4, 35)$-neck center then any point of $S_{R_-}$ would satisfy~\textup{(L1)(iii)}, whose cap boundary disk $D_w^{\mathrm{flat}}$ is centered at an $(\varepsilon_1, 4, 35)$-neck center $w \in S_{R_-}$ with $Q_w \subset R_- \Subset W^+$, contradicting $\mathcal{D} = \emptyset$).

Form the \emph{cut-open compact $3$-manifold-with-corners completion} $\widehat{R}_- := \overline{R_- \setminus \bigcup_{D \in \mathcal{D}} D}^{\mathrm{cut}}$ (metric completion with respect to the induced path metric on $R_- \setminus \bigcup_{D \in \mathcal{D}} D$), in which each interior cutting disk $D \in \mathcal{D}$ yields two disjoint compact labeled boundary disks $D^+, D^- \subset \partial \widehat{R}_-$ while each $D_j(t_-) \in \mathcal{D}_\partial(R_-)$ remains a single compact boundary disk; write $\widehat{\mathcal{D}} := \{D^\pm : D \in \mathcal{D}\} \cup \mathcal{D}_\partial(R_-)$. Let $P$ be any connected component of $\widehat{R}_-$ (a compact smooth $3$-manifold with corners), and let $F_P := (\partial P \cap S_{R_-}) \setminus \bigcup \widehat{\mathcal{D}} \subset W^+$ denote its open lateral smooth face. Because $R_-$ is connected and $\mathcal{D} \cup \mathcal{D}_\partial(R_-) \neq \emptyset$, $P$ contains at least one boundary disk $D_a \in \widehat{\mathcal{D}}$ (say lying on the $+z$ side of $D_a$ in the $(\varepsilon_1, 4, 35)$-neck $N_{x_a} \cong D^2 \times [-35, 35]$, where $D_a$ is a smooth graph $z = h_a(x, y)$ with $|h_a| \le 0.05$ and $|\nabla h_a| \le 0.05$). We claim $P$ is diffeomorphic to either a solid cylinder $D^2 \times [0, 1]$ (meeting $\widehat{\mathcal{D}}$ in two disks and $S_{R_-}$ in $S^1 \times [0, 1]$) or a capped $3$-ball $B^3_+$ (meeting $\widehat{\mathcal{D}}$ in one disk $D_a$ and $S_{R_-}$ in $D^2$):
\begin{itemize}
\item \emph{Case~2a: every point of the open face $F_P$ is an $(\varepsilon_1, 4, 35)$-neck center.} In the axis-smooth straightened solid-cylinder coordinates $\Psi_{x_a} \circ \Theta_{x_a} : \overline{D^2(1)} \times [-35, 35] \xrightarrow{\sim} N_{x_a}$ of Claim~\ref{clm:neck-trans}(b) (globally injective by definition of the neck chart $\Psi_{x_a}$), $D_a$ is given by a smooth graph $z = \tilde{h}_a(v)$ over $\overline{D^2(1)}$ with $|\tilde{h}_a| \le 0.05$ and $|\nabla \tilde{h}_a| \le 0.06$. Suppose first that some disk in $(\mathcal{D} \cup \mathcal{D}_\partial(R_-)) \setminus \{D_a\}$ intersects $N_{x_a} \cap \{\tilde{h}_a(v) < z_{x_a} \le 20\}$. Let $\mathcal{A}$ be the finite nonempty family of all disks $D \in (\mathcal{D} \cup \mathcal{D}_\partial(R_-)) \setminus \{D_a\}$ intersecting $N_{x_a} \cap \{\tilde{h}_a(v) < z_{x_a} \le 21\}$. For every $D \in \mathcal{A}$ meeting this region at a point $u_D = \Psi_{x_a}(\Theta_{x_a}(v_D, z_D))$, since $D$ is either $D_{x_D}^{\mathrm{flat}}$ or a bowed boundary disk $D_j(t_-)$ inside its $(\varepsilon_1, 4, 35)$-neck $N_{x_D}$, we have $|z_{x_D}(u_D)| \le 0.04$, and applying Claim~\ref{clm:neck-trans}(a)--(b) to $(x_a, x_D)$ at $u_D$ with $[z_1, z_2] = [-0.2, 0.2]$ (noting $|z_{x_a}(u_D)| + 0.24 \le 21.24 \le 30 = L_1 - 5$) shows that $D$ pulls back via $\Psi_{x_a} \circ \Theta_{x_a}$ to a smooth graph $z = \tilde{h}_D(v)$ over the \emph{exact common closed unit disk} $\overline{D^2(1)}$ with $|\tilde{h}_D - z_D| \le 0.11$, $\operatorname{osc}_{\overline{D^2(1)}} \tilde{h}_D \le 0.12$, and $|\nabla \tilde{h}_D| \le 0.07$. Because $D \cap D_a = \emptyset$ and $\tilde{h}_D(v_D) = z_D > \tilde{h}_a(v_D)$, the common-domain ordering in Claim~\ref{clm:neck-trans}(b) forces $\tilde{h}_D > \tilde{h}_a$ identically on $\overline{D^2(1)}$. Likewise, any two distinct disjoint disks in $\mathcal{A}$ have strictly ordered straightened graphs on $\overline{D^2(1)}$; pick the unique disk $D_b \in \mathcal{A}$ minimizing $\tilde{h}_D(0)$ over $\mathcal{A}$. Because some disk in $\mathcal{A}$ meets $\{\tilde{h}_a < z_{x_a} \le 20\}$, the minimizer satisfies $\tilde{h}_b(0) \le 20.11$ and hence $\tilde{h}_b \le 20.23 < 21$ everywhere on $\overline{D^2(1)}$. Consequently, no disk $D_c \in \mathcal{D} \cup \mathcal{D}_\partial(R_-)$ can enter the connected open slab $S_{a, b}^\circ := \Psi_{x_a}(\Theta_{x_a}(\{(v, z) \in \overline{D^2(1)} \times [-35, 35] : \tilde{h}_a(v) < z < \tilde{h}_b(v)\}))$: any such $D_c$ meeting $S_{a, b}^\circ$ at $u' = \Psi_{x_a}(\Theta_{x_a}(v', z'))$ satisfies $\tilde{h}_a(v') < z' < \tilde{h}_b(v') < 21$ directly at $u'$, placing $D_c \in \mathcal{A}$ with $\tilde{h}_c(0) < \tilde{h}_b(0)$ and contradicting minimality of $D_b$ in $\mathcal{A}$. Because $S_{a, b}^\circ$ is connected, meets $P \subset R_- \cap W^+$ near $D_a$, and misses $\bigcup (\mathcal{D} \cup \mathcal{D}_\partial(R_-))$, open-and-closedness yields $S_{a, b}^\circ \subset R_- \cap W^+$. Hence the compact slab $S_{a, b} := \Psi_{x_a}(\Theta_{x_a}(\{(v, z) : \tilde{h}_a(v) \le z \le \tilde{h}_b(v)\})) \cong \overline{D^2(1)} \times [0, 1]$ lifts injectively into $\widehat{R}_-$ (by global injectivity of $\Psi_{x_a} \circ \Theta_{x_a}$) as a compact open-and-closed subset containing $D_a$ and therefore equals $P$. Suppose instead that no disk of $\mathcal{D} \cup \mathcal{D}_\partial(R_-)$ meets $N_{x_a} \cap \{\tilde{h}_a(v) < z_{x_a} \le 10\}$. Then by the same open-and-closed argument $N_{x_a} \cap \{\tilde{h}_a(v) < z_{x_a} \le 10\} \subset R_- \cap W^+$ lifts into $P$, so the point $x_+ \in \partial P \cap S_{R_-}$ at $z_{x_a} = 10$ lies in $F_P \subset W^+$ and is therefore an $(\varepsilon_1, 4, 35)$-neck center. Applying Claim~\ref{clm:neck-trans}(a) to $(x_a, x_+)$ at $w = x_+$ with $[z_1, z_2] = [-4, 4]$ ($10 + 4 = 14 \le 30$) gives $Q_{x_+} \subset N_{x_a} \cap \{5.9 \le z_{x_a} \le 14.1\}$ (disjoint from $Q_{x_a} \subset \{|z_{x_a}| \le 4\}$). If $Q_{x_+} \Subset W^+$, maximality of the packing on $R_- \cap W^+$ yields $D_b \in \mathcal{D} \cup \mathcal{D}_\partial(R_-)$ ($b \neq a$) and $v \in Q_{x_+} \cap Q_{x_b}$ with $z_{x_a}(v) \in [5.9, 14.1]$ and $|z_{x_b}(v)| \le 4$; applying Claim~\ref{clm:neck-trans}(a)--(b) to $(x_a, x_b)$ at $v$ with $[z_1, z_2] = [\min(z_{x_b}(v), -0.2),\, \max(z_{x_b}(v), 0.2)]$ ($|z_{x_a}(v)| + 4.2 \le 18.3 \le 30$) places $D_b$ as a complete graph in $N_{x_a} \cap \{1.8 \le z_{x_a} \le 18.2\} \subset \{\tilde{h}_a(v) < z_{x_a} \le 20\}$. If instead $Q_{x_+} \not\Subset W^+$, then connectedness of $Q_{x_+} \ni x_+$ forces $Q_{x_+}$ to meet $\partial_{\cK^+_{t_-}}(R_- \cap W^+) = \bigcup \mathcal{D}_\partial(R_-)$ at a point $u \in D_b \cap Q_{x_+} \subset N_{x_a} \cap \{5.9 \le z_{x_a} \le 14.1\} \subset \{\tilde{h}_a(v) < z_{x_a} \le 20\}$ ($b \neq a$ since $\tilde{h}_a \le 0.05$). In both cases we reduce directly to the first paragraph.
\item \emph{Case~2b: some point $x_* \in F_P \subset W^+$ is not an $(\varepsilon_1, 4, 35)$-neck center.} By~\textup{(L1)(iii)} (with $(\varepsilon_1, 4, 35)$), $x_*$ lies in an $\varepsilon_1$-cap $B_* \subset \cK^+_{t_-}$ extending to the smooth $3$-ball $B_*^+ := \widetilde{\Phi}_{\mathrm{cap}}(\widetilde{\Omega}_{\mathrm{bowl}}) \subset \cK^+_{t_-}$ with chart $\widetilde{\Phi}_{\mathrm{cap}} : \widetilde{\Omega}_{\mathrm{bowl}} \xrightarrow{\sim} B_*^+$, top face $D_{\mathrm{top}} = \widetilde{\Phi}_{\mathrm{cap}}(\{z = \widetilde{Z}_0 + 25\})$, lateral disk $\Sigma_{\mathrm{lat}, *}^+ = \partial_{\mathrm{lat}} B_*^+ \subset \cM_{t_-}$ obeying $K_{\Sigma_{\mathrm{lat}, *}^+} > 0$ everywhere, $\rho \le 1.2\,\rho(w)$ on $\Sigma_{\mathrm{lat}, *}^+$, $\int_{\Sigma_{\mathrm{lat}, *}^+} K_{\Sigma_{\mathrm{lat}, *}^+} < 2.1\pi$, and $\int_{\Sigma_{\mathrm{lat}, *}^+ \cap \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\})} K_{\Sigma_{\mathrm{lat}, *}^+} < 0.1\pi$, with $z(\widetilde{\Phi}_{\mathrm{cap}}^{-1}(x_*)) \le \widetilde{Z}_0 - 20$ and $Q_w \subset \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 4.1 \le z \le \widetilde{Z}_0 + 4.1\})$ (by~\eqref{eq:bowl-slab-cov} with $\Lambda = 4$).

Define $\mathcal{D}_* := \{D \in \mathcal{D} \cup \mathcal{D}_\partial(R_-) : D \subset B_*^+ \setminus D_{\mathrm{top}}\}$. We verify first that \emph{every} disk $D \in \mathcal{D} \cup \mathcal{D}_\partial(R_-)$ intersecting $\widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 + 10\})$ belongs to $\mathcal{D}_*$ (with diameter $\le 3.5\,\rho(w)$). Indeed, let $q \in D \cap \widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 + 10\})$ and let $p \in \cM_{t_-}$ be a global nearest point of $\cM_{t_-}$ to $q$. Because $r_{\mathrm{bowl}}(z) \le 1.1$ for $z \le \widetilde{Z}_0 + 10$ and $\rho(w)^{-2}\widetilde{\Phi}_{\mathrm{cap}}^* g$ is $\varepsilon_1$-close to $g_\Eucl$, we have $d_g(q, p) \le d_g(q, \Sigma_{\mathrm{lat}, *}^+) \le 1.2\,\rho(w)$, whereas exiting $B_*^+$ inside $\cK^+_{t_-}$ requires crossing $D_{\mathrm{top}}$ at path-distance $\ge 14\,\rho(w)$ inside $B_*^+$; hence the minimizing segment from $q$ to $p$ stays inside $B_*^+$ and hits $p \in \Sigma_{\mathrm{lat}, *}^+$, giving $\rho(p) \le 1.2\,\rho(w)$. Simultaneously, $q \in D$ lies at distance $\le 1.1\,\rho(x_D)$ from $\partial D \subset \cM_{t_-}$, so $d_g(q, p) \le 1.1\,\rho(x_D)$, placing $p$ on the unique sheet $\cM_{t_-} \cap N_{x_D}$ of the $(\varepsilon_1, 4, 35)$-neck around $x_D$; comparing $|H_g(p, t_-)|_g$ gives $\rho(x_D) \le 1.05\,\rho(p) \le 1.3\,\rho(w)$. Therefore every point of the connected disk $D \subset \cK^+_{t_-}$ can be joined to $q$ inside $D$ by a curve of length $\le 2.5\,\rho(x_D) \le 3.5\,\rho(w) < 14\,\rho(w)$, which cannot reach $D_{\mathrm{top}}$; thus $D \subset \widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 + 14\}) \Subset B_*^+ \setminus D_{\mathrm{top}}$, so $D \in \mathcal{D}_*$.

Next, we claim that at least one disk $D \in \mathcal{D}_*$ separates $x_*$ from $D_{\mathrm{top}}$ inside $B_*^+$. Suppose by contradiction that no disk of $\mathcal{D}_*$ separates $x_*$ from $D_{\mathrm{top}}$ in $B_*^+$. First, no disk $D \in \mathcal{D}_*$ can intersect $\widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 10 \le z \le \widetilde{Z}_0 + 10\})$: otherwise, by the $3.5\,\rho(w)$ path-diameter bound above, $D \subset \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 14 \le z \le \widetilde{Z}_0 + 14\})$ would be disjoint from the connected bottom cap $C_{\mathrm{bot}} := \widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 - 15\}) \ni x_*$ and from $D_{\mathrm{top}}$, cutting $B_*^+$ into two smooth $3$-balls $B_D^{\mathrm{tip}}$ and $B_D^{\mathrm{top}}$ ($D_{\mathrm{top}} \subset B_D^{\mathrm{top}}$); if $C_{\mathrm{bot}}$ lay in $B_D^{\mathrm{top}}$ then the lateral disk $\Delta_D = \partial B_D^{\mathrm{tip}} \cap \Sigma_{\mathrm{lat}, *}^+$ would lie inside $\Sigma_{\mathrm{lat}, *}^+ \cap \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\})$ where $\int K_{\Sigma_{\mathrm{lat}, *}^+} < 0.1\pi$, contradicting~\eqref{eq:gb-disk} ($\int_{\Delta_D} K > 1.99\pi$)! Hence $x_* \in C_{\mathrm{bot}} \subset B_D^{\mathrm{tip}}$, so $D$ separates $x_*$ from $D_{\mathrm{top}}$, contradiction. Second, no disk $D \in \mathcal{D}_*$ can lie entirely inside the upper region $\widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 + 10 < z < \widetilde{Z}_0 + 25\})$: any such disk $D \subset B_*^+ \setminus D_{\mathrm{top}}$ is automatically disjoint from the connected bottom cap $C_{\mathrm{bot}} = \widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 - 15\}) \ni x_*$ and from $D_{\mathrm{top}}$, so cutting $B_*^+$ along $D$ into $B_D^{\mathrm{tip}}$ and $B_D^{\mathrm{top}}$ ($D_{\mathrm{top}} \subset B_D^{\mathrm{top}}$) again cannot place $C_{\mathrm{bot}} \subset B_D^{\mathrm{top}}$ (otherwise the lateral disk $\Delta_D = \partial B_D^{\mathrm{tip}} \cap \Sigma_{\mathrm{lat}, *}^+$ would lie inside $\Sigma_{\mathrm{lat}, *}^+ \cap \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 15 \le z \le \widetilde{Z}_0 + 25\})$ where $\int K_{\Sigma_{\mathrm{lat}, *}^+} < 0.1\pi$, contradicting~\eqref{eq:gb-disk} $\int_{\Delta_D} K > 1.99\pi$), forcing $x_* \in C_{\mathrm{bot}} \subset B_D^{\mathrm{tip}}$ and hence $D$ separates $x_*$ from $D_{\mathrm{top}}$, contradiction. Consequently, every disk in $\mathcal{D}_*$ lies strictly inside $\widetilde{\Phi}_{\mathrm{cap}}(\{z < \widetilde{Z}_0 - 10\})$. Let $V_{\mathrm{top}}$ be the connected component of $B_*^+ \setminus \bigcup \mathcal{D}_*$ containing $D_{\mathrm{top}}$ (since cutting the $3$-ball $B_*^+$ along the pairwise disjoint properly embedded disks $\mathcal{D}_*$ yields a finite tree, separation of $x_*$ from $D_{\mathrm{top}}$ by $\bigcup \mathcal{D}_*$ is equivalent to separation by some single disk in $\mathcal{D}_*$, so $V_{\mathrm{top}}$ also contains $x_*$ by hypothesis, as well as all of $\widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 10 \le z \le \widetilde{Z}_0 + 25\})$). Retracting $\{z > \widetilde{Z}_0 + 10\}$ onto $\{z = \widetilde{Z}_0 + 10\}$ inside $\widetilde{\Omega}_{\mathrm{bowl}}$ via $(r\cos\theta, r\sin\theta, z) \mapsto (\frac{r_{\mathrm{bowl}}(\min(z, \widetilde{Z}_0 + 10))}{r_{\mathrm{bowl}}(z)} r\cos\theta,\, \frac{r_{\mathrm{bowl}}(\min(z, \widetilde{Z}_0 + 10))}{r_{\mathrm{bowl}}(z)} r\sin\theta,\, \min(z, \widetilde{Z}_0 + 10))$ (which fixes $\{z \le \widetilde{Z}_0 + 10\}$ pointwise and misses $\bigcup \mathcal{D}_* \subset \{z < \widetilde{Z}_0 - 10\}$) shows that $V_0 := V_{\mathrm{top}} \cap \widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 + 10\})$ is \emph{connected}. Because $R_- \cap W^+$ is open in $\cK^+_{t_-}$ with relative frontier $\partial_{\cK^+_{t_-}}(R_- \cap W^+) = \partial W^+ \cap R_- = \bigcup \mathcal{D}_\partial(R_-)$, and every disk of $\mathcal{D}_\partial(R_-)$ meeting $\widetilde{\Phi}_{\mathrm{cap}}(\{z \le \widetilde{Z}_0 + 10\})$ belongs to $\mathcal{D}_*$ (which is disjoint from $V_0 \subset V_{\mathrm{top}}$), the nonempty intersection $V_0 \cap (R_- \cap W^+) \ni x_*$ is both open and closed in the connected space $V_0$, forcing $V_0 \subset R_- \cap W^+$ (equivalently, any path in $V_0$ starting at $x_* \in R_- \cap W^+$ would first exit $R_- \cap W^+$ through $\partial_{\cK^+_{t_-}}(R_- \cap W^+) = \bigcup \mathcal{D}_\partial(R_-)$, impossible). In particular, $w \in S_{R_-} \cap W^+$ and $Q_w \subset \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 4.1 \le z \le \widetilde{Z}_0 + 4.1\}) \Subset W^+$. By maximality of the $(\varepsilon_1, 4, 35)$-neck packing on $R_- \cap W^+$, $Q_w$ intersects some selected box $Q_{x_c}$ ($D_c \in \mathcal{D} \cup \mathcal{D}_\partial(R_-)$) at a point $v$ with $|z_w(v)| \le 4$ and $|z_{x_c}(v)| \le 4$. Applying Claim~\ref{clm:neck-trans}(a)--(b) to $(w, x_c)$ at $v$ (with $[z_1, z_2] = [\min(z_{x_c}(v), -0.2),\, \max(z_{x_c}(v), 0.2)]$, $|z_w(v)| + 4.2 \le 8.2 \le 30$) places $D_c \subset N_w \cap \{|z_w| \le 8.2\}$, and~\eqref{eq:bowl-slab-cov} (with $\Lambda = 8.2$) directly places $D_c \subset \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 8.25 \le z \le \widetilde{Z}_0 + 8.25\}) \subset \widetilde{\Phi}_{\mathrm{cap}}(\{\widetilde{Z}_0 - 10 \le z \le \widetilde{Z}_0 + 10\})$, a contradiction.

Thus $\mathcal{D}_* = \{D_1, \dots, D_\ell\}$ is nonempty ($\ell \ge 1$) and separates $x_*$ from $D_{\mathrm{top}}$ in $B_*^+$. Cutting the smooth $3$-ball $B_*^+$ along the pairwise disjoint properly embedded smooth $2$-disks $D_1, \dots, D_\ell \subset B_*^+ \setminus D_{\mathrm{top}}$ yields a finite tree $T$ of $\ell + 1$ smooth $3$-balls, with a unique vertex $v_{\mathrm{top}}$ containing $D_{\mathrm{top}}$ (and $x_* \notin v_{\mathrm{top}}$). Every leaf $v \neq v_{\mathrm{top}}$ of $T$ is disjoint from $D_{\mathrm{top}}$ and has lateral boundary a smooth $2$-disk $\Delta_v \subset \Sigma_{\mathrm{lat}, *}^+$ bounded by one $C_r = \partial D_r$; since $K_{\Sigma_{\mathrm{lat}, *}^+} > 0$ everywhere and $\int_{\Sigma_{\mathrm{lat}, *}^+} K_{\Sigma_{\mathrm{lat}, *}^+} < 2.1\pi$,~\eqref{eq:gb-disk} forces
\[
  (\#\text{ leaves } v \neq v_{\mathrm{top}}) \cdot 1.99\pi < \int_{\Sigma_{\mathrm{lat}, *}^+} K_{\Sigma_{\mathrm{lat}, *}^+}\, d\cH^2_g < 2.1\pi \implies \#(\text{leaves } v \neq v_{\mathrm{top}}) \le 1.
\]
Since a finite tree with $\ell \ge 1$ edges has at least $2$ leaves, $T$ is a \emph{linear path} $v_1 - v_2 - \dots - v_\ell - v_{\mathrm{top}}$ ending at $v_{\mathrm{top}}$. Because $x_* \notin v_{\mathrm{top}}$, the unique piece $P_*$ containing $x_*$ is one of $v_1, \dots, v_\ell$, hence diffeomorphic to either $B^3_+$ ($v_1$) or $D^2 \times [0, 1]$ ($v_2, \dots, v_\ell$), with its entire frontier in $\cK^+_{t_-}$ consisting of $1$ or $2$ disks from $\mathcal{D}_* \subset \mathcal{D} \cup \mathcal{D}_\partial(R_-)$. Moreover, no disk $D' \in (\mathcal{D} \cup \mathcal{D}_\partial(R_-)) \setminus \mathcal{D}_*$ can meet $P_*$ (as $D'$ is connected, disjoint from $\bigcup \mathcal{D}_*$, and meets $(N^3 \setminus B_*^+) \cup D_{\mathrm{top}}$, which is separated from $P_*$ by $\partial_{\cK^+_{t_-}} P_* \subset \bigcup \mathcal{D}_*$). Consequently, the connected set $\Int_{\cK^+_{t_-}}(P_*) \ni x_*$ is disjoint from $\partial_{\cK^+_{t_-}}(R_- \cap W^+) = \bigcup \mathcal{D}_\partial(R_-)$ and from $\bigcup \mathcal{D}$, so $\Int_{\cK^+_{t_-}}(P_*) \subset R_- \cap W^+$ by the same open-and-closed argument and $P_* \subset R_-$ contains no disk of $\mathcal{D} \cup \mathcal{D}_\partial(R_-)$ in its interior; hence its lift to $\widehat{R}_-$ is compact, open, and closed in $\widehat{R}_-$ and therefore equals $P$ (either $B^3_+$ or $D^2 \times [0, 1]$).
\end{itemize}
Since every component $P$ of $\widehat{R}_-$ is either $B^3_+$ (disk-valence~$1$ in $\widehat{\mathcal{D}}$) or $D^2 \times [0, 1]$ (disk-valence~$2$ in $\widehat{\mathcal{D}}$), re-gluing the finitely many components $P$ of $\widehat{R}_-$ along the pairs $\{D^+, D^-\}$ ($D \in \mathcal{D}$) recovers the connected $3$-manifold $R_-$, with finite connected adjacency graph $G$ (vertices $=$ components $P$ of $\widehat{R}_-$, edges $=$ interior disks $D \in \mathcal{D}$) in which every vertex has degree $\le 2$. Hence $G$ is either a \emph{path} or a \emph{cycle}:
\begin{itemize}
\item If $G$ is a path, concatenating the finite chain of solid cylinders $D^2 \times [0, 1]$ with its two end faces (each either a cap $B^3_+$ or a boundary disk $D_j(t_-) \in \mathcal{D}_\partial(R_-)$) identifies $(R_-, S_{R_-})$ as $(B^3, S^2)$ (two caps, $0$ boundary disks), $(B^3_+, D^2)$ (one cap and one boundary disk), or $(D^2 \times [0, 1], S^1 \times [0, 1])$ (two boundary disks); in all cases $S_{R_-}$ is connected.
\item If $G$ is a cycle, then $\mathcal{D}_\partial(R_-) = \emptyset$ and all pieces are $D^2 \times [0, 1]$ glued cyclically along $K \ge 1$ interior disks, so $R_-$ is a smooth $D^2$-bundle over $S^1$ with connected boundary $S_{R_-} = \partial R_-$ (an $S^1$-bundle over $S^1$). Because $S_{R_-} \subset \cM_{t_-}$ is \emph{orientable} (by the definition of $T_*$ at $t_- < T_*$, without assuming ambient orientability of $(N^3, g)$), $S_{R_-}$ cannot be a Klein bottle, so $S_{R_-} \cong T^2$ and the boundary circle monodromy $\phi|_{\partial D^2} \in \mathrm{Diff}(S^1)$ is orientation-preserving. Since a diffeomorphism $\phi \in \mathrm{Diff}(D^2)$ is orientation-preserving on $D^2$ if and only if $\phi|_{\partial D^2}$ is orientation-preserving on $S^1$ (and $\mathrm{Diff}^+(D^2)$ is path-connected), the disk monodromy is isotopic to $\mathrm{id}_{D^2}$, yielding $R_- \cong S^1 \times D^2$ (an orientable solid torus).
\end{itemize}
Thus every connected component $R_-$ of $\cK^+_{t_-} \cap \cl(W^+)$ is an orientable $3$-manifold in $\{B^3, B^3_+, D^2 \times [0, 1], S^1 \times D^2\}$ with connected lateral boundary $S_{R_-} \in \{S^2, D^2, S^1 \times [0, 1], T^2\}$. Moreover, choosing on each $R_-$ the unique $3$-manifold orientation extending the inward-collar orientation of $S_{R_-} \subset \cM_{t_-}$ (using the fixed orientation of $\cM_{t_-}$ and the inward normal $\nu_{\cK^+}$), by~\eqref{eq:mcn-nest} $\cK^+_{t_+} \cap \cl(W^+) \subset \bigcup R_-$ is a smooth codimension-$0$ submanifold of the oriented $3$-manifold $\bigcup R_-$, hence inherits a canonical orientation whose induced boundary orientation on $S_+ = \cM_{t_+} \cap \cl(W^+)$ matches the isotoped orientation of $\cM_{t_-} \setminus (W^+ \cup W^-)$ along every $\Gamma_j$ (and symmetrically in $\cl(W^-)$); thus all of $\cM_{t_+}$ is globally orientable even if $(N^3, g)$ is non-orientable, and repeating the identical cut-open maximal disjoint neck-circle packing proof on $\cK^+_{t_+} \cap \cl(W^+)$ classifies every connected component of $\cK^+_{t_+} \cap \cl(W^+)$ into the same four orientable types $\{B^3, B^3_+, D^2 \times [0, 1], S^1 \times D^2\}$ with connected lateral boundaries in $\{S^2, D^2, S^1 \times [0, 1], T^2\}$.
\item By~\eqref{eq:mcn-nest}, $\cK^+_{t_+} \cap \cl(W^+) \subset \Int(\cK^+_{t_-}) \cup \bigcup_j D_j(t_-)$ (with $D_j(t_+) \subset \Int_{S_j}(D_j(t_-))$ along each extended cap $S_j$). In particular, every solid tube $D^2 \times [0, 1]$ of $\cK^+_{t_+} \cap \cl(W^+)$ connecting $\Gamma_i(t_+)$ and $\Gamma_j(t_+)$ lies inside a single component $R_-$ of $\cK^+_{t_-} \cap \cl(W^+)$ containing both $D_i(t_-)$ and $D_j(t_-)$; since each $R_-$ meets $\partial W^+$ in at most two discs (and in two discs if and only if $R_-$ is already a solid tube $D^2 \times [0, 1]$), every tube of $S_+$ already existed as a tube of $S_-$ connecting the same pair $(\Gamma_i, \Gamma_j)$.
\item \emph{(Homological minimal-surface maximum principle in $R_-$, inspired by White's barrier method~\cite{Whi00})} Fix any component $R_-$ of $\cK^+_{t_-} \cap \cl(W^+)$. We claim the inclusion induces an injection $H_1(\cK^+_{t_+} \cap R_-; \bZ) \hookrightarrow H_1(R_-; \bZ)$. Because $\cK^+_{t_+} \cap R_-$ is a compact smooth $3$-manifold with corners along $\partial W^+$ (whose smooth faces $\cM_{t_+} \cap R_-$ and $D_j(t_+)$ meet transversely along $\Gamma_j(t_+)$), the inclusion $\Int(\cK^+_{t_+} \cap R_-) \hookrightarrow \cK^+_{t_+} \cap R_-$ is a homotopy equivalence; hence any homology class in $H_1(\cK^+_{t_+} \cap R_-; \bZ)$ is represented by a compact smooth $1$-cycle $Z \subset \Int(\cK^+_{t_+} \cap R_-) \subset \Int(R_-) \cap W^+$ lying at strictly positive distance $\delta_Z > 0$ from all of $\partial R_-$ (both from $\partial R_- \cap \cM_{t_-}$ and from the cap faces $D_j(t_-) \subset \partial W^+$). Suppose $Z$ is null-homologous in $R_-$. Along each corner circle $\Gamma_j(t_-) \subset \partial R_-$, the two smooth strictly inward-mean-convex faces $\partial R_- \cap \cM_{t_-}$ (by~\eqref{eq:mcn-H}) and $D_j(t_-)$ (by construction of $S_j$) meet at convex interior dihedral angle $\frac{\pi}{2} + O(\eta_0 + \varepsilon_1) < \pi$. Rounding these convex dihedral corners inside a $\sigma_Z$-neighborhood of $\bigcup_{D_j \in \mathcal{D}_\partial(R_-)} \Gamma_j(t_-)$ with $\sigma_Z \in (0, \delta_Z/4)$ produces a compact smooth strictly mean-convex three-manifold $\widetilde{R}_-(Z) \subset R_-$ that is a deformation retract of $R_-$ (so $H_1(\widetilde{R}_-(Z); \bZ) \cong H_1(R_-; \bZ)$ and $Z$ remains null-homologous in $\widetilde{R}_-(Z)$) and contains $Z$ strictly in $\Int(\widetilde{R}_-(Z))$. By Federer--Fleming, interior regularity of area-minimizing integral $2$-currents in a three-manifold, and the classical barrier maximum principle along the smooth strictly mean-convex boundary $\partial \widetilde{R}_-(Z)$, $Z$ bounds an area-minimizing integral $2$-current $T$ whose support lies strictly inside $\Int(\widetilde{R}_-(Z)) \subset \Int(R_-) \subset W^+$ (hence at strictly positive distance from $\partial W^+$, never meeting any cap face $D_j(t)$) and off $\supp(Z)$ is a smooth embedded minimal surface ($H_g = 0$). Let $s_* := \sup\{t \in [t_-, t_+] : \supp(T) \subset \cK^+_t \cap R_-\}$. Because $\supp(T) \subset \Int(R_-) \subset \Int(\cK^+_{t_-}) \cap W^+$ stays away from $\partial W^+$, if $s_* < t_+$ then by closedness of $\cK^+$ and finite-speed empty-ball avoidance (Lemma~\ref{lem:barriers}(1), ruling out any discontinuous jump of $\cM_t$ across $\supp(T)$ at $s_*$), $\supp(T)$ must touch $\partial(\cK^+_{s_*} \cap R_-)$ at an interior smooth minimal point $p \in (\supp(T) \setminus \supp(Z)) \cap W^+ \cap \cM_{s_*}$. Yet $(p, s_*)$ cannot be regular (since $H_g \cdot \nu_{\cK^+} > 0$ on $\cM_{s_*}$ violates the minimal-surface comparison principle against $T \subset \cK^+_{s_*}$), nor can it be singular (since rescaling around $(p, s_*)$ would place an entire flat tangent plane $P = T_p T$ inside the convex interior of a round shrinking sphere or round cylinder, impossible). Hence $s_* = t_+$, so $\supp(T) \subset \cK^+_{t_+} \cap R_-$ and $[Z] = 0$ in $H_1(\cK^+_{t_+} \cap R_-; \bZ)$.
\item By~\textup{(2)} applied to $\cK^+_{t_+} \cap \cl(W^+)$, every connected component $R_+$ of $\cK^+_{t_+} \cap R_-$ belongs to $\{B^3, B^3_+, D^2 \times [0, 1], S^1 \times D^2\}$ and has a single connected lateral boundary $\partial R_+ \cap \cM_{t_+} \in \{S^2, D^2, S^1 \times [0, 1], T^2\}$. In particular, distinct closed $2$-torus components of $S_+ \cap R_-$ are the boundaries of distinct---hence pairwise disjoint---solid torus components $R_+ \cong S^1 \times D^2$ of $\cK^+_{t_+} \cap R_-$. Thus $k$ closed $2$-torus components of $S_+ \cap R_-$ yield $k$ pairwise disjoint solid torus components of $\cK^+_{t_+} \cap R_-$, inducing $\bZ^k \hookrightarrow H_1(\cK^+_{t_+} \cap R_-; \bZ) \hookrightarrow H_1(R_-; \bZ)$ by~\textup{(4)}. Therefore no component $R_- \in \{B^3, B^3_+, D^2 \times [0, 1]\}$ ($H_1(R_-) = 0$) can contain any closed $2$-torus component of $S_+$, and each solid torus $R_- \cong S^1 \times D^2$ ($H_1(R_-) \cong \bZ$) can contain at most $k \le 1$ closed $2$-torus component of $S_+$. Combining~\textup{(3)} and~\textup{(5)}, passing from $S_-$ to $S_+$ (in $\cl(W^+)$ and symmetrically in $\cl(W^-)$) can only replace tubes by pairs of discs $D^2 \sqcup D^2$, create new closed $S^2$ components (of genus~$0$, e.g.\ when a tube pinches twice simultaneously), delete closed $S^2$ or $T^2$ components, or keep tubes and tori intact---none of which can increase genus. Thus $\genus(\cM_{t_+}) \le \genus(\cM_{t_-}) \le \genus(\Sigma)$, contradicting the maximality of $T_*$. Hence $T_* = T_{\gen}$, proving Assertion~\textup{(e)}. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spheres}]
Let $\Sigma = \partial K^+ \subset N^3$ be a smoothly embedded separating $2$-sphere ($\genus(\Sigma) = 0$), and let $T_{\gen} \in (0, \infty]$ be given by Proposition~\ref{prop:Tgen}.

Suppose by contradiction that $T_{\gen} < \infty$. By Proposition~\ref{prop:Tgen}(e), $\cM_{[0, T_{\gen})}$ is a bounded almost-regular mean curvature flow over the finite interval $[0, T_{\gen})$ with $\genus(\cM_{[0, T_{\gen})}) = 0$. By Theorem~\ref{thm:mult-one}(1) (multiplicity one at the finite time $T_{\gen} < \infty$) and Theorem~\ref{thm:compactness}(b) (local smooth multiplicity-one convergence at regular slices, giving $\genus(S) \le \genus(\cM_{[0, T_{\gen})}) = 0$), every backward tangent flow of $\cB^+$ at every point $(x_0, T_{\gen}) \in \cM_{T_{\gen}}$ is a multiplicity-one smooth connected properly embedded self-shrinker $S \subset T_{x_0} N^3 \cong \bR^3$ of genus~$0$. By Brendle's classification of embedded genus-$0$ self-shrinkers~\cite[Theorem~2]{Bre16} (in flat $\bR^3$, noting that every genus-$0$ properly embedded surface $S \subset \bR^3$ satisfies the hypothesis that any two loops in $S$ have vanishing mod-$2$ intersection number), $S$ must be a flat plane, round sphere, or round cylinder---contradicting Proposition~\ref{prop:Tgen}(d).

Therefore $T_{\gen} = \infty$: on all of $[0, \infty)$, the level-set flow $\cM$ is non-fattening, coincides with $\cM^-$ and $\cM^+$, is bounded almost-regular on every finite $[0, T)$, and at every finite-time singular spacetime point $(x_0, t_0) \in \cM_\sing$ ($t_0 \in (0, \infty)$) has only a multiplicity-one spherical or round cylindrical tangent flow (with unique axis by Theorem~\ref{thm:uniqueness}).

Finally, we verify uniqueness within the class of bounded almost-regular flows starting from $\Sigma$ on $[0, T)$ for any $T \in (0, \infty]$ (covering both $T = \infty$ and every finite horizon $T < \infty$). Let $\widetilde{\cM} \subset N^3 \times [0, T)$ be any bounded almost-regular mean curvature flow with $\widetilde{\cM}_0 = \Sigma$ and associated unit-regular Brakke flow $(\tilde\mu_t)_{t \in [0, T)}$. By maximality of the level-set flow $\cM$, we have $\widetilde{\cM} \subset \cM_{[0, T)}$. At almost every $s \in [0, T)$ (regular for both $\cM$ and $\widetilde{\cM}$), $\widetilde{\cM}_s \subset \cM_s$ are smooth closed embedded surfaces without boundary, so $\widetilde{\cM}_s$ is a union of connected components of $\cM_s$; hence $\tilde\mu_s = \cH^2_g \llcorner \widetilde{\cM}_s \le \cH^2_g \llcorner \cM_s = \mu_s$ (and by weak continuity in Lemma~\ref{lem:brakke-exact}, $\tilde\mu_t \le \mu_t$ for every $t \in [0, T)$), and $H_g^{\widetilde{\cM}} = H_g^{\cM}$ identically on $\widetilde{\cM}_s$. Applying exact area equality~\eqref{eq:area-mono} (Lemma~\ref{lem:brakke-exact}) to both bounded almost-regular flows on $[0, t]$ and subtracting yields, for every $t \in (0, T)$,
\[
0 \le \big(\mu_t(N^3) - \tilde\mu_t(N^3)\big)
+ \int_0^t \int_{\cM_{\reg, s} \setminus \widetilde{\cM}_{\reg, s}} |H_g^{\cM}|_g^2\, d\cH^2_g\, ds
= \cH^2_g(\Sigma) - \cH^2_g(\Sigma) = 0.
\]
Both nonnegative terms vanish, so $\tilde\mu_t(N^3) = \mu_t(N^3)$ and (since $\tilde\mu_t \le \mu_t$) $\tilde\mu_t = \mu_t$ for every $t \in [0, T)$. Because $\cM = \supp(\mu)$ (Proposition~\ref{prop:Tgen}(b) with $T_{\gen} = \infty$) and $\supp(\tilde\mu) \subset \widetilde{\cM} \subset \cM_{[0, T)}$, we conclude $\widetilde{\cM} = \cM_{[0, T)}$ identically on $[0, T)$.
\end{proof}

\section{Curved Generic Initial Data and Equality of Fattening and Discrepancy Times}\label{sec:generic}

In this section we prove Theorems~\ref{thm:generic} and~\ref{thm:fat-disc} (the curved three-manifold analogues of~\cite[Corollary~1.4 and Theorems~1.1, 1.8]{BK24}, building on the Euclidean generic-regularity and density-drop framework of~\cite{CCMS24a, CCMS24b}), establishing curved Huisken genericity and $T_{\mathrm{fat}} = T_{\mathrm{disc}}$ for arbitrary-genus compactly separating closed orientable surfaces in $(N^3, g)$ without global Euclidean entropy or finite extinction.

\subsection{Curved one-sided density drop along normal foliations}

Fix a compact smoothly embedded orientable surface $\Sigma = \partial K^+ \in \mathcal{S}_{\mathrm{sep}}(N^3)$ bounding a compact smooth domain $K^+ \Subset N^3$, with smooth outward unit normal $\nu$, and fix $\varepsilon_0 > 0$ small enough that $\Phi(x, s) := \exp_x^g(s\nu(x))$ is a smooth diffeomorphism of $\Sigma \times [-\varepsilon_0, \varepsilon_0]$ onto a tubular neighborhood of $\Sigma$. For each $s \in [-\varepsilon_0, \varepsilon_0]$, let $K^+_s \Subset N^3$ be the compact smooth domain bounded by $\Sigma_s := \Phi(\Sigma \times \{s\})$ (with $K^+_0 = K^+$ and $K^+_{s_1} \Subset \Int(K^+_{s_2})$ for $s_1 < s_2$), and set $K^-_s := \overline{N^3 \setminus K^+_s}$.

Choose a smooth initial function $u_0 \in C^\infty(N^3)$ that is constant outside a compact neighborhood of $K^+_{\varepsilon_0}$ and satisfies $u_0(\Phi(x, s)) = -s$ for all $(x, s) \in \Sigma \times [-\varepsilon_0, \varepsilon_0]$, with $u_0 > \varepsilon_0$ on $\Int(K^+_{-\varepsilon_0})$ and $u_0 < -\varepsilon_0$ on $N^3 \setminus K^+_{\varepsilon_0}$. Then for every $s \in [-\varepsilon_0, \varepsilon_0]$, we have $K^+_s = \{u_0 \ge -s\}$, $K^-_s = \{u_0 \le -s\}$, and $\Sigma_s = \{u_0 = -s\}$. Let $u \in C^0(N^3 \times [0, \infty))$ be the unique continuous viscosity solution of the level-set mean curvature flow equation on $(N^3, g)$ starting from $u_0$~\cite{Ilm93} (constant outside a bounded ball on every finite slab $[0, T]$ by Lemma~\ref{lem:barriers}(2)). By geometric (relabeling) invariance of the level-set equation~\cite{Ilm93}, for \emph{every} $s \in [-\varepsilon_0, \varepsilon_0]$ the level-set flows starting from $K^+_s$, $K^-_s$, and $\Sigma_s$ are given simultaneously by the single continuous function $u$:
\begin{equation}\label{eq:foliation-u}
  \cK^+(s) = \{u \ge -s\}, \qquad
  \cK^-(s) = \{u \le -s\}, \qquad
  \cM(\Sigma_s) = \{u = -s\} = \cK^+(s) \cap \cK^-(s),
\end{equation}
with $\cM^\pm(\Sigma_s) = \partial \cK^\pm(s)$ (boundaries in $N^3 \times [0, \infty)$). In particular, the flows $\cM(\Sigma_s)$ are pairwise disjoint for distinct $s$, and for all $s_0, s_1, s_2 \in [-\varepsilon_0, \varepsilon_0]$,
\begin{equation}\label{eq:foliation-inter}
\begin{aligned}
  \bigcap_{s \in (s_0, \varepsilon_0]} \cK^+(s) &= \cK^+(s_0) \;\; (s_0 < \varepsilon_0), \qquad
  \bigcap_{s \in [-\varepsilon_0, s_0)} \cK^-(s) = \cK^-(s_0) \;\; (s_0 > -\varepsilon_0), \\
  \cK^+(s_1) &\subset \{u > -s_2\} \subset \Int(\cK^+(s_2)) \;\; (s_1 < s_2).
\end{aligned}
\end{equation}
For each $s \in [-\varepsilon_0, \varepsilon_0]$, let $\cB_s := \cB^+(\Sigma_s) = (\mu^s_t)_{t \ge 0}$ be the unit-regular $\bZ_2$-cyclic integral Brakke flow of Lemma~\ref{lem:cyclic-brakke} with $\supp(\cB_s) = \cM^+(\Sigma_s)$, and let $T_{\gen}(\Sigma_s) \in (0, \infty]$ be the first nongeneric time of Proposition~\ref{prop:Tgen}. When $T_{\gen}(\Sigma_s) < \infty$, by Proposition~\ref{prop:Tgen}(d) we call any point $X = (x, T_{\gen}(\Sigma_s)) \in \cM(\Sigma_s)_{T_{\gen}(\Sigma_s)}$ admitting a backward tangent flow of $\cB_s$ that is not a multiplicity-one plane, round sphere, or round cylinder a \emph{first nongeneric point} of $\cB_s$.

\begin{lemma}[Curved one-sided density drop along a normal foliation]\label{lem:curved-density-drop}
Fix a finite horizon $T_0 \in (0, \infty)$. There exist uniform constants $\Lambda_0 = \Lambda_0(\{\Sigma_s\}, T_0, r_0, K_0) < \infty$ and $\eta_0 = \eta_0(\genus(\Sigma), \Lambda_0) > 0$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every $s \in [-\varepsilon_0, \varepsilon_0]$ with $T_{\gen}(\Sigma_s) \le T_0$ and every first nongeneric point $X = (x, T_{\gen}(\Sigma_s))$ of $\cB_s$, we have $\Theta_g(\cB_s, X) \le \Lambda_0$.
  \item Whenever $s_0 \in [-\varepsilon_0, \varepsilon_0]$ satisfies $t_0 := T_{\gen}(\Sigma_{s_0}) \le T_0$, $X_0 = (x_0, t_0)$ is a first nongeneric point of $\cB_{s_0}$, and $s_i \in [-\varepsilon_0, \varepsilon_0] \setminus \{s_0\}$ satisfy $s_i \to s_0$ with $t_i := T_{\gen}(\Sigma_{s_i}) \le T_0$ and first nongeneric points $X_i = (x_i, t_i)$ of $\cB_{s_i}$ obeying $X_i \to X_0$, we have
  \begin{equation}\label{eq:curved-density-drop}
    \limsup_{i \to \infty} \Theta_g(\cB_{s_i}, X_i) \;\le\; \Theta_g(\cB_{s_0}, X_0) - \eta_0.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\{\Sigma_s\}_{s \in [-\varepsilon_0, \varepsilon_0]}$ is a compact smooth family of embedded surfaces in bounded-geometry $(N^3, g)$, standard short-time smooth existence and continuous dependence of classical mean curvature flow yield $\delta_{\sm} > 0$ such that every $\cM(\Sigma_s)$ is classically smooth on $[0, 2\delta_{\sm}]$. Thus $T_{\gen}(\Sigma_s) \ge 2\delta_{\sm} > 0$ for every $s \in [-\varepsilon_0, \varepsilon_0]$. Setting $\tau_0 := \min\{\delta_{\sm}, r_0^2\} > 0$ and $M_{\mathrm{area}} := \sup_{|s| \le \varepsilon_0} \cH^2_g(\Sigma_s) < \infty$, curved monotonicity (Lemma~\ref{lem:cyclic-brakke} and Proposition~\ref{prop:mono}) yields, for every $s \in [-\varepsilon_0, \varepsilon_0]$ and every $X = (x, t) \in \cM^+(\Sigma_s)$ with $t \ge 2\delta_{\sm}$,
\[
  \Theta_g(\cB_s, X)
  \le \Thhat^{\cB_s}_X(\tau_0)
  \le \Big((4\pi\tau_0)^{-1} e^{16 K_0 \tau_0} + C_\mon r_0^{-2} e^{-r_0^2/(25\tau_0)}\Big) M_{\mathrm{area}}
  =: \Lambda_0 < \infty,
\]
proving Assertion~\textup{(1)}. Let $\eta_0 = \eta_0(\max\{1, \genus(\Sigma)\}, \Lambda_0) > 0$ be the Euclidean density-drop constant of Chodosh--Choi--Mantoulidis--Schulze~\cite[Proposition~4.1]{CCMS24b} (noting that in the normalization $F(\Sigma') = (4\pi)^{-1}\int_{\Sigma'} e^{-|x|^2/4}\, d\cH^2(x)$ of~\cite[\S 2.2]{CCMS24b}, for any normalized self-shrinker $\Sigma' \subset \bR^3$---as applied to $\Sigma_*$ below---the $F$-functional $F(\Sigma')$ agrees identically with its Gaussian density $\Theta(\Sigma') = \Theta(\{\sqrt{-s}\,\Sigma'\}_{s < 0}, (0, 0))$).

To prove Assertion~\textup{(2)}, suppose by contradiction that there exists $\varepsilon > 0$ such that, after passing to a subsequence,
\begin{equation}\label{eq:drop-contra}
  \Theta_g(\cB_{s_i}, X_i) > \Theta_g(\cB_{s_0}, X_0) - \eta_0 + \varepsilon
  \qquad (\forall\, i \ge 1).
\end{equation}
Passing to a further subsequence, either $s_i \downarrow s_0$ strictly or $s_i \uparrow s_0$ strictly. Since $s_i \neq s_0$, \eqref{eq:foliation-u} gives $\cM(\Sigma_{s_i}) \cap \cM(\Sigma_{s_0}) = \emptyset$, so $X_i \neq X_0$ and the parabolic distance
\[
  \lambda_i := d_P(X_i, X_0) = \max\!\big\{d_g(x_i, x_0),\; |t_i - t_0|^{1/2}\big\} > 0
\]
satisfies $\lambda_i \to 0$. Work in $g$-geodesic normal coordinates $\exp_{x_0}^g$ centered at $x_0$, and define the parabolically rescaled metrics $g_i := \lambda_i^{-2}(\exp_{x_0}^g \circ \lambda_i)^* g \to g_\Eucl$ smoothly on compact subsets of $\bR^3$ (with rescaled cap $r_{0, i} := \lambda_i^{-1} r_0 \to \infty$ and curvature bound $K_{0, i} := \lambda_i^2 K_0 \to 0$), together with the parabolically rescaled flows $\widetilde{\cB}_i^{s_0}$ (of $\cB_{s_0}$) and $\widetilde{\cB}_i$ (of $\cB_{s_i}$) centered at $X_0 = (x_0, t_0)$ with spatial scale $\lambda_i^{-1}$ and time coordinate $\tau = \lambda_i^{-2}(t - t_0)$ (defined on $[-\lambda_i^{-2} t_0, \infty) \nearrow \bR$). Put $\widetilde{X}_i := (\lambda_i^{-1}(\exp_{x_0}^g)^{-1}(x_i),\, \lambda_i^{-2}(t_i - t_0)) =: (\tilde{x}_i, \tilde{t}_i)$, so $d_P(\widetilde{X}_i, (0, 0)) = \max\{|\tilde{x}_i|, |\tilde{t}_i|^{1/2}\} = 1$ (since $|(\exp_{x_0}^g)^{-1}(x_i)| = d_g(x_i, x_0)$ in normal coordinates). Passing to a subsequence, $\widetilde{X}_i \to \widetilde{X} = (\tilde{x}, \tilde{t}) \in \bR^3 \times \bR$ with Euclidean parabolic distance $d_P(\widetilde{X}, (0, 0)) = \max\{|\tilde{x}|, |\tilde{t}|^{1/2}\} = 1$, hence $\widetilde{X} \neq (0, 0)$.

\emph{Step~1 (Limit of $\widetilde{\cB}_i^{s_0}$ and $\widetilde{\cB}_i$).}
Since $t_0 = T_{\gen}(\Sigma_{s_0}) \in [2\delta_{\sm}, T_0]$, Proposition~\ref{prop:Tgen}(e) implies that $\cM(\Sigma_{s_0})_{[0, t_0)}$ is a bounded almost-regular flow with $\genus(\cM(\Sigma_{s_0})_t) \le \genus(\Sigma)$ at every regular time $t \in [0, t_0)$. By Theorem~\ref{thm:mult-one}(1), Theorem~\ref{thm:compactness}(b), Proposition~\ref{prop:Tgen}(d), and Theorem~\ref{thm:uniqueness}(1), on $\bR^3 \times (-\infty, 0)$ the rescaled flows $\widetilde{\cB}_i^{s_0}$ converge weakly and smoothly locally with multiplicity~$1$ to the shrinking flow $\cM_{\Sigma_*} = \{(\sqrt{-\tau}\,\Sigma_*, \tau)\}_{\tau < 0}$ of a smooth connected properly embedded multiplicity-one self-shrinker $\Sigma_* \subset \bR^3$ that is neither a plane, round sphere, nor round cylinder, obeying
\begin{equation}\label{eq:shrinker-bounds}
  \genus(\Sigma_*) \le \genus(\Sigma), \qquad
  F(\Sigma_*) = \Theta_g(\cB_{s_0}, X_0) \le \Lambda_0.
\end{equation}
For $\widetilde{\cB}_i$, each $\cB_{s_i}$ is a unit-regular $\bZ_2$-cyclic integral Brakke flow on $[0, \infty)$ obeying curved monotonicity of $\Thhat^{\cB_{s_i}}$ (Lemma~\ref{lem:cyclic-brakke}). For every $x \in N^3$, every $t \ge \delta_{\sm}$, and every $\rho \in (0, \rho_{\mathrm{ar}}]$ where $\rho_{\mathrm{ar}} := \frac{1}{2}\min\{r_0, \sqrt{\delta_{\sm}}\}$, we have $t + \rho^2 - \tau_0 \ge \rho^2 > 0$ and $\psi_x w_{(x, t + \rho^2)}(\cdot, t) \ge (4\pi\rho^2)^{-1} e^{-1/4}$ on $B_g(x, \rho)$ (since $\psi_x \equiv 1$ on $B_g(x, r_0/2)$ and $f(\rho) \le \rho^2$), so monotonicity of $\Thhat^{\cB_{s_i}}_{(x, t + \rho^2)}$ from $\rho^2$ to $\tau_0 = \min\{\delta_{\sm}, r_0^2\}$ directly yields the uniform local area-ratio bound
\begin{equation}\label{eq:sec9-area-ratio}
  \mu^{s_i}_t\big(B_g(x, \rho)\big) \le 4\pi e^{1/4}\Lambda_0\,\rho^2 =: \Lambda \rho^2
  \qquad (\forall\, x \in N^3,\; t \ge \delta_{\sm},\; \rho \in (0, \rho_{\mathrm{ar}}]).
\end{equation}
By Lemma~\ref{lem:brakke-compact}(a) and Lemma~\ref{lem:cyclic-closure}(1) (using the rescaled Nash isometric embeddings $\iota_i$ around $x_0$ exactly as in Proposition~\ref{prop:Tgen}, Step~2), after passing to a subsequence $\widetilde{\cB}_i = (\tilde{\mu}^i_\tau)$ converges weakly on $\bR^3 \times \bR$ (meaning $\tilde{\mu}^i_\tau \rightharpoonup \tilde{\mu}_\tau$ as Radon measures on $\bR^3$ for \emph{every} $\tau \in \bR$) to an eternal (in particular ancient) unit-regular $\bZ_2$-cyclic integral Brakke flow $\widetilde{\cB} = (\tilde{\mu}_\tau)_{\tau \in \bR}$ in flat $\bR^3$.

\emph{Step~2 (Lower bound $\Theta_{\widetilde{\cB}}(\widetilde{X}) \ge F(\Sigma_*) - \eta_0 + \varepsilon$).}
Fix any $\tau > 0$ and put $s_* := \tilde{t} - \tau \in \bR$. For all sufficiently large $i$, $\tau_i := \tilde{t}_i - s_* \to \tau > 0$ and $t_0 + \lambda_i^2 s_* \in [\delta_{\sm}, t_i)$. By curved monotonicity of $\Thhat^{\cB_{s_i}}_{X_i}$ (Lemma~\ref{lem:cyclic-brakke}) from scale $0^+$ to scale $\lambda_i^2 \tau_i$,
\[
  \Theta_g(\cB_{s_i}, X_i)
  \le \int_{N^3} \psi_{x_i}(z)\, w_{X_i}(z, t_0 + \lambda_i^2 s_*)\, d\mu^{s_i}_{t_0 + \lambda_i^2 s_*}(z)
    + C_\mon M_{\mathrm{area}}\, r_0^{-2} e^{-r_0^2/(25\lambda_i^2 \tau_i)}.
\]
As $i \to \infty$, the additive tail vanishes since $\lambda_i \to 0$. For the spatial integral, fix any $R > \max\{1, \sqrt{\tau}\}$ and partition $B_g(x_i, r_0)$ into three regions around $x_i$:
\begin{itemize}
  \item On $B_g(x_i, \lambda_i R)$ (which corresponds to $B_{g_i}(\tilde{x}_i, R) \subset \overline{B}_{\Eucl}(\tilde{x}, R + 1)$ for large $i$ in the rescaled flow $\widetilde{\cB}_i$ at the exact fixed slice $s_*$): the rescaled kernel $\lambda_i^2 \psi_{x_i} w_{X_i}(\cdot, t_0 + \lambda_i^2 s_*)$ converges uniformly to the Euclidean backward heat kernel $\Phi_{\widetilde{X}}(\cdot, s_*)$, so weak convergence $\tilde{\mu}^i_{s_*} \rightharpoonup \tilde{\mu}_{s_*}$ gives
  \[
    \limsup_{i \to \infty} \int_{B_g(x_i, \lambda_i R)} \psi_{x_i} w_{X_i}(\cdot, t_0 + \lambda_i^2 s_*)\, d\mu^{s_i}_{t_0 + \lambda_i^2 s_*}
    \le \int_{\overline{B}_{\Eucl}(\tilde{x}, R + 1)} \Phi_{\widetilde{X}}(\cdot, s_*)\, d\tilde{\mu}_{s_*}
    \le \Theta^{\Eucl}_{\widetilde{\cB}}(\widetilde{X}, \sqrt{\tau}).
  \]
  \item On $B_g(x_i, \rho_{\mathrm{ar}}) \setminus B_g(x_i, \lambda_i R)$: since $f(r) = r^2 - K_0 r^4 \ge \frac{99}{100} r^2 \ge \frac{4}{5} r^2$ on $B_g(x_i, r_0)$ and~\eqref{eq:sec9-area-ratio} gives $\mu^{s_i}_{t_0 + \lambda_i^2 s_*}(B_g(x_i, \rho_{\mathrm{ar}}) \cap B_g(x_i, 2^{m+1}\lambda_i R)) \le \Lambda \min\{2^{m+1}\lambda_i R, \rho_{\mathrm{ar}}\}^2 \le \Lambda (2^{m+1}\lambda_i R)^2$ for every $m \ge 0$, summing over dyadic annuli $2^m \lambda_i R \le d_g(\cdot, x_i) < 2^{m+1} \lambda_i R$ ($m \ge 0$) bounds this integral uniformly for large $i$ (since $R > \sqrt{\tau}$) by
  \[
    \sum_{m=0}^{\infty} \frac{e^{16 K_0 \lambda_i^2 \tau_i}}{4\pi\tau_i}\, e^{-(2^m R)^2/(5\tau_i)}\, \Lambda (2^{m+1} R)^2
    \le C(\Lambda)\, e^{-R^2/(6\tau)}.
  \]
  \item On $B_g(x_i, r_0) \setminus B_g(x_i, \rho_{\mathrm{ar}})$: the total mass bound $\mu^{s_i}_{t_0 + \lambda_i^2 s_*}(N^3) \le M_{\mathrm{area}}$ bounds this integral by $(4\pi\lambda_i^2 \tau_i)^{-1} e^{-\rho_{\mathrm{ar}}^2/(5\lambda_i^2 \tau_i) + 16 K_0 \lambda_i^2 \tau_i} M_{\mathrm{area}} \to 0$ as $i \to \infty$.
\end{itemize}
Sending $i \to \infty$, then $R \to \infty$, and finally $\tau \downarrow 0$, \eqref{eq:drop-contra} and~\eqref{eq:shrinker-bounds} yield
\begin{equation}\label{eq:drop-step2}
  \Theta_{\widetilde{\cB}}(\widetilde{X})
  \ge \limsup_{i \to \infty} \Theta_g(\cB_{s_i}, X_i)
  \ge F(\Sigma_*) - \eta_0 + \varepsilon.
\end{equation}

\emph{Step~3 (Global Euclidean entropy bound $\lambda(\widetilde{\cB}) \le F(\Sigma_*)$).}
Pass to a further subsequence so that the unrescaled flows $\cB_{s_i}$ converge weakly on $N^3 \times [0, t_0)$ (meaning $\mu^{s_i}_t \rightharpoonup \mu^\infty_t$ for \emph{every} $t \in [0, t_0)$) to a unit-regular integral Brakke flow $\cB_\infty = (\mu^\infty_t)_{t \in [0, t_0)}$ (Lemma~\ref{lem:brakke-compact}(a), with $\mu^\infty_0 = \cH^2_g \llcorner \Sigma_{s_0}$ by uniform short-time smooth convergence on $[0, \delta_{\sm}]$). Because $t_i = T_{\gen}(\Sigma_{s_i}) \to t_0$, for every $\delta \in (0, t_0/2)$ we have $t_i > t_0 - \delta$ for all large $i$, so by Proposition~\ref{prop:Tgen}(e) each $\cM(\Sigma_{s_i})_{[0, t_0 - \delta)}$ is a bounded almost-regular flow with $\genus(\cM(\Sigma_{s_i})) \le \genus(\Sigma)$ and smooth convergence $\Sigma_{s_i} \to \Sigma_{s_0}$. Applying Theorem~\ref{thm:compactness}(b) (Case~2) on $[0, t_0 - \delta)$ for each $\delta \downarrow 0$ shows that $\cB_\infty$ is associated with an almost-regular flow on $[0, t_0)$ of multiplicity~$1$: at a.e.\ $t \in (0, t_0)$, $\mu^\infty_t = \cH^2_g \llcorner \supp(\mu^\infty_t)$. Moreover, since $\supp(\cB_{s_i}) = \cM^+(\Sigma_{s_i}) \subset \{u = -s_i\}$ by~\eqref{eq:foliation-u} and $s_i \to s_0$, continuity of $u$ gives $\supp(\cB_\infty)_{[0, t_0)} \subset \{u = -s_0\} = \cM(\Sigma_{s_0})_{[0, t_0)}$. Consequently, for almost every $t \in (0, t_0)$ (every common regular time of $\cB_\infty$ and $\cB_{s_0}$),
\begin{equation}\label{eq:mu-inf-le}
  \mu^\infty_t = \cH^2_g \llcorner \supp(\mu^\infty_t) \le \cH^2_g \llcorner \cM(\Sigma_{s_0})_t = \mu^{s_0}_t.
\end{equation}
Now fix any $Y = (y, \tau_Y) \in \bR^3 \times \bR$ and any $r > 0$, and put $Y_i := (\exp_{x_0}^g(\lambda_i y),\, t_0 + \lambda_i^2 \tau_Y) \to X_0$. Choose any time $s_* \in (t_0 - \min\{t_0/2, r_0^2/4\}, t_0)$ at which~\eqref{eq:mu-inf-le} holds (full measure in that interval). For all large $i$, $s_* < t_0 + \lambda_i^2(\tau_Y - r^2) < t_0 + \lambda_i^2 \tau_Y$, so setting $\tau_i^* := (t_0 + \lambda_i^2 \tau_Y) - s_* \to t_0 - s_* =: \tau_* > 0$, curved monotonicity (Lemma~\ref{lem:cyclic-brakke}) yields
\[
  \Thhat^{\cB_{s_i}}_{Y_i}(\lambda_i^2 r^2) \;\le\; \Thhat^{\cB_{s_i}}_{Y_i}(\tau_i^*).
\]
On the left-hand side, for any compactly supported cutoff $\chi_R \in C_c^\infty(\bR^3; [0, 1])$ with $\chi_R \equiv 1$ on $B_R(0)$, weak convergence $\tilde{\mu}^i_{\tau_Y - r^2} \rightharpoonup \tilde{\mu}_{\tau_Y - r^2}$ at the exact fixed slice $\tau_Y - r^2$ gives
\[
\begin{aligned}
  \int_{\bR^3} \chi_R(z)\, \Phi_Y(z, \tau_Y - r^2)\, d\tilde{\mu}_{\tau_Y - r^2}(z)
  &= \lim_{i \to \infty} \int_{\bR^3} \chi_R(z)\, \psi_{y_i}(\exp_{x_0}^g(\lambda_i z)) \\
  &\qquad \lambda_i^2 w_{Y_i}(\exp_{x_0}^g(\lambda_i z), t_0 + \lambda_i^2(\tau_Y - r^2))\, d\tilde{\mu}^i_{\tau_Y - r^2}(z) \\
  &\le \liminf_{i \to \infty} \Thhat^{\cB_{s_i}}_{Y_i}(\lambda_i^2 r^2);
\end{aligned}
\]
letting $R \to \infty$ by monotone convergence gives $\Theta^{\Eucl}_{\widetilde{\cB}}(Y, r) \le \liminf_{i \to \infty} \Thhat^{\cB_{s_i}}_{Y_i}(\lambda_i^2 r^2)$. On the right-hand side, since $y_i \to x_0$ implies $\supp(\psi_{y_i}) \subset \overline{B}_g(x_0, \frac{3}{2} r_0)$ for all large $i$, uniform convergence of $\psi_{y_i} w_{Y_i}(\cdot, s_*) \to \psi_{x_0} w_{X_0}(\cdot, s_*)$ on the compact ball $\overline{B}_g(x_0, \frac{3}{2} r_0)$, weak convergence $\mu^{s_i}_{s_*} \rightharpoonup \mu^\infty_{s_*}$, $\cH^2_g(\Sigma_{s_i}) \to \cH^2_g(\Sigma_{s_0})$, and~\eqref{eq:mu-inf-le} give
\[
  \limsup_{i \to \infty} \Thhat^{\cB_{s_i}}_{Y_i}(\tau_i^*)
  = \Thhat^{\cB_\infty}_{X_0}(\tau_*)
  \le \Thhat^{\cB_{s_0}}_{X_0}(\tau_*).
\]
Sending $s_* \uparrow t_0$ ($\tau_* \downarrow 0$) yields $\Theta^{\Eucl}_{\widetilde{\cB}}(Y, r) \le \lim_{\tau_* \downarrow 0} \Thhat^{\cB_{s_0}}_{X_0}(\tau_*) = \Theta_g(\cB_{s_0}, X_0) = F(\Sigma_*)$. Taking the supremum over all $Y \in \bR^3 \times \bR$ and $r > 0$, we obtain
\begin{equation}\label{eq:drop-step3}
  \lambda(\widetilde{\cB}) \;\le\; F(\Sigma_*).
\end{equation}

\emph{Step~4 (One-sidedness and contradiction via~\cite[Proposition~4.1]{CCMS24b}).}
Because $\Sigma_* \subset \bR^3$ is a smooth connected properly embedded hypersurface in $\bR^3$, $\bR^3 \setminus \Sigma_*$ has two connected components $\Omega^+, \Omega^-$, and $(\bR^3 \times (-\infty, 0)) \setminus \cM_{\Sigma_*} = \mathcal{O}^+ \sqcup \mathcal{O}^-$ where $\mathcal{O}^\pm := \bigcup_{\tau < 0}(\sqrt{-\tau}\,\Omega^\pm \times \{\tau\})$ are open and connected. Let $\widetilde{\cK}^+_i(s_0)$ denote the parabolic rescaling of $\cK^+(s_0)$ around $X_0$ by $\lambda_i^{-1}$. For every compact connected subset $K \subset \mathcal{O}^\pm$, smooth local convergence $\widetilde{\cB}_i^{s_0} \to \cM_{\Sigma_*}$ on $\bR^3 \times (-\infty, 0)$ (with $\supp(\cB_{s_0})_{[0, t_0)} = \cM^+(\Sigma_{s_0})_{[0, t_0)} = \partial \cK^+(s_0)_{[0, t_0)}$) ensures $K \cap \partial\widetilde{\cK}^+_i(s_0) = \emptyset$ for all sufficiently large $i$, so passing to a diagonal subsequence $\mathbf{1}_{\widetilde{\cK}^+_i(s_0)}$ converges locally uniformly on $\mathcal{O}^\pm$ to constants $c_\pm \in \{0, 1\}$. Moreover, $\{c_+, c_-\} = \{0, 1\}$: indeed, near any point $(z_0, -1) \in \cM_{\Sigma_*}$, smooth local convergence $\widetilde{\cB}_i^{s_0} \to \cM_{\Sigma_*}$ provides a small parabolic ball $P$ divided by $\cM_{\Sigma_*}$ into two halves meeting $\mathcal{O}^+, \mathcal{O}^-$, and since $\cM(\Sigma_{s_0})_{[0, t_0)} = \partial\cK^+(s_0)_{[0, t_0)} = \partial\cK^-(s_0)_{[0, t_0)}$ (Proposition~\ref{prop:Tgen}(a)), every neighborhood of each smooth point of $\cM(\Sigma_{s_0})_{(0, t_0)}$ meets both $\{u > -s_0\}$ and $\{u < -s_0\}$, forcing the continuous function $u + s_0$ to take opposite strict signs on the two sides of $\widetilde{\cB}_i^{s_0}$ in $P$ for every large $i$. Relabeling $\Omega^\pm$ if necessary so that $c_+ = 1$ and $c_- = 0$: when $s_i \downarrow s_0$, \eqref{eq:foliation-u}--\eqref{eq:foliation-inter} give $\supp(\cB_{s_i}) = \cM^+(\Sigma_{s_i}) \subset \{u = -s_i\} \subset \{u < -s_0\} = (N^3 \times [0, \infty)) \setminus \cK^+(s_0)$, so every compact $K \subset \mathcal{O}^+$ is disjoint from $\supp(\widetilde{\cB}_i)$ for all large $i$, whence weak convergence $\widetilde{\cB}_i \rightharpoonup \widetilde{\cB}$ directly gives $\supp(\widetilde{\cB}) \cap \mathcal{O}^+ = \emptyset$, i.e.\ $\supp(\widetilde{\cB}) \cap \{\tau < 0\} \subset \bigcup_{\tau < 0}\sqrt{-\tau}\,\overline{\Omega^-}$; symmetrically, when $s_i \uparrow s_0$, $\supp(\cB_{s_i}) = \cM^+(\Sigma_{s_i}) \subset \{u = -s_i\} \subset \{u > -s_0\} \subset \cK^+(s_0)$, so every compact $K \subset \mathcal{O}^-$ is disjoint from $\supp(\widetilde{\cB}_i)$ for large $i$, whence weak convergence directly yields $\supp(\widetilde{\cB}) \cap \{\tau < 0\} \subset \bigcup_{\tau < 0}\sqrt{-\tau}\,\overline{\Omega^+}$. In either case, $\widetilde{\cB}$ is an ancient cyclic unit-regular integral Brakke flow in $\bR^3$ satisfying all hypotheses~(a)--(d) of~\cite[Proposition~4.1]{CCMS24b} relative to $\Sigma_* \in \cS^* \setminus \cS^{\gen}$ (by~\eqref{eq:shrinker-bounds} and~\eqref{eq:drop-step3}, with $g = \max\{1, \genus(\Sigma)\}$) and $\widetilde{X} \in (\bR^3 \times \bR) \setminus (0, 0)$. Hence~\cite[Proposition~4.1]{CCMS24b} forces $\Theta_{\widetilde{\cB}}(\widetilde{X}) \le F(\Sigma_*) - \eta_0$, contradicting~\eqref{eq:drop-step2}. This proves~\eqref{eq:curved-density-drop}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:generic} (Curved Huisken genericity)}

\begin{proof}[Proof of Theorem~\ref{thm:generic}]
\textup{(1)} Fix $\Sigma = \partial K^+ \in \mathcal{S}_{\mathrm{sep}}(N^3)$ and its normal foliation $\{\Sigma_s\}_{s \in [-\varepsilon_0, \varepsilon_0]}$. For each integer horizon $k \in \bN$, set $E_k := \{s \in [-\varepsilon_0, \varepsilon_0] : T_{\gen}(\Sigma_s) \le k\}$. For each $s \in E_k$, choose a first nongeneric point $X_s = (x_s, T_{\gen}(\Sigma_s))$ of $\cB_s$ (which exists by Proposition~\ref{prop:Tgen}(d)) and define the point
\[
  p(s) := \big(s,\, X_s,\, \Theta_g(\cB_s, X_s)\big)
  \;\in\; Z_k := [-\varepsilon_0, \varepsilon_0] \times N^3 \times [0, k] \times \bR.
\]
The map $s \mapsto p(s)$ is injective, and $Z_k$ is a second-countable metric space. By Lemma~\ref{lem:curved-density-drop}(2) (with $T_0 = k$ and $\eta_0 = \eta_0(\genus(\Sigma), \Lambda_0) > 0$), for every $s_0 \in E_k$ there is no sequence $s_i \in E_k \setminus \{s_0\}$ with $p(s_i) \to p(s_0)$ in $Z_k$ (since $s_i \to s_0$ and $X_{s_i} \to X_{s_0}$ force $\limsup_{i \to \infty} \Theta_g(\cB_{s_i}, X_{s_i}) \le \Theta_g(\cB_{s_0}, X_{s_0}) - \eta_0 < \Theta_g(\cB_{s_0}, X_{s_0})$). Thus every point of $\{p(s) : s \in E_k\}$ is an isolated point of $\{p(s) : s \in E_k\}$ in the second-countable space $Z_k$, so $E_k$ is at most countable! Taking the countable union over $k \in \bN$, the exceptional set
\[
  E_\infty := \big\{s \in [-\varepsilon_0, \varepsilon_0] : T_{\gen}(\Sigma_s) < \infty\big\} = \bigcup_{k=1}^\infty E_k
\]
is at most countable. For every $s \in [-\varepsilon_0, \varepsilon_0] \setminus E_\infty$, we have $T_{\gen}(\Sigma_s) = \infty$: by Proposition~\ref{prop:Tgen}(a), (b), (e), $\cM(\Sigma_s)$ is non-fattening on $[0, \infty)$, coincides with $\cM^-(\Sigma_s)$ and $\cM^+(\Sigma_s)$, is bounded almost-regular on every finite $[0, T)$ with $\genus(\cM(\Sigma_s)_t) \le \genus(\Sigma)$ at every regular time $t \ge 0$, has only multiplicity-one spherical or round cylindrical tangent flows at every finite-time singular spacetime point, and (by the identical exact Brakke area-subtraction proof at the end of Theorem~\ref{thm:spheres}) is the unique bounded almost-regular mean curvature flow starting from $\Sigma_s$ on $[0, T)$ for every $T \in (0, \infty]$.

\smallskip
\noindent\textup{(2)} Fix any finite $T \in (0, \infty)$, with $\mathcal{G}_T := \{\Sigma \in \mathcal{S}_{\mathrm{sep}}(N^3) : T_{\gen}(\Sigma) > T\}$. Note that by definition of $T_{\gen}$ and Proposition~\ref{prop:Tgen}(d), $T_{\gen}(\Sigma) > T$ holds if and only if $\cM_{[0, T]} = \cM^-_{[0, T]} = \cM^+_{[0, T]}$ and every backward tangent flow of $\cB^+(\Sigma)$ on $(0, T]$ is a multiplicity-one plane, sphere, or cylinder (which by Theorem~\ref{thm:fat-disc}(2) below is also equivalent to non-fattening on $[0, T]$ with only generic singularities on $(0, T]$). Density of $\mathcal{G}_\infty = \bigcap_{k=1}^\infty \mathcal{G}_k$ (and hence of every $\mathcal{G}_T$) in $\mathcal{S}_{\mathrm{sep}}(N^3)$ in the $C^\infty$ topology follows immediately from Assertion~\textup{(1)} by choosing $s_i \to 0$ with $s_i \notin E_\infty$, since $\Sigma_{s_i} \to \Sigma$ in $C^\infty$.

To prove that $\mathcal{G}_T$ is open in $\mathcal{S}_{\mathrm{sep}}(N^3)$ in the $C^\infty$ topology, suppose by contradiction that $\Sigma \in \mathcal{G}_T$ (so $T_{\gen}(\Sigma) > T$) and $\Sigma_i = \partial K^+_i \in \mathcal{S}_{\mathrm{sep}}(N^3)$ converge to $\Sigma$ in $C^\infty$ with $t_i := T_{\gen}(\Sigma_i) \le T$ for all $i$. Embed $\Sigma$ in its normal foliation $\{\Sigma_s\}_{s \in [-\varepsilon_0, \varepsilon_0]}$ with continuous level-set solution $u$ as in~\eqref{eq:foliation-u}. For all large $i$, $\Sigma_i$ is a smooth normal graph $\Phi(\{(x, h_i(x)) : x \in \Sigma\})$ over $\Sigma$ with $\|h_i\|_{C^\infty(\Sigma)} \to 0$ (in particular $\genus(\Sigma_i) = \genus(\Sigma)$); choosing $K^+_i$ to be the compact domain bounded by $\Sigma_i$ obtained by deforming $K^+$ inside the tubular neighborhood of $\Sigma$ (note that if $N^3$ is compact and the initially designated enclosed side of $\Sigma_i$ was $\overline{N^3 \setminus K^+_i}$, replacing it by $K^+_i$ leaves $\cM(\Sigma_i)$ unchanged, swaps $\cM^\pm(\Sigma_i)$ and $\cB^\pm(\Sigma_i)$, and hence leaves $T_{\gen}(\Sigma_i)$ unchanged because on $[0, T_{\gen}(\Sigma_i))$ we have $\cM_{[0, T_{\gen})} = \cM^+_{[0, T_{\gen})} = \cM^-_{[0, T_{\gen})}$ and $\mu^{\cB^+(\Sigma_i)}_t = \cH^2_g \llcorner \cM(\Sigma_i)_t = \mu^{\cB^-(\Sigma_i)}_t$ for a.e.\ $t \in [0, T_{\gen}(\Sigma_i))$ by Proposition~\ref{prop:Tgen}(a),(e), so $\cB^+(\Sigma_i)$ and $\cB^-(\Sigma_i)$ share the exact same backward tangent flows on $(0, T_{\gen}(\Sigma_i)]$) and setting $\delta_i := \|h_i\|_{C^0(\Sigma)} + i^{-1} \to 0^+$, we have $K^+_{-\delta_i} \Subset \Int(K^+_i)$ and $K^+_i \Subset \Int(K^+_{+\delta_i})$ for all large $i$. By the comparison principle for level-set flows~\cite{Ilm93}, for all large $i$,
\begin{equation}\label{eq:open-sandwich}
  \supp(\cB^+(\Sigma_i)) = \cM^+(\Sigma_i) \subset \cM(\Sigma_i) \subset \cK^+(+\delta_i) \cap \cK^-(-\delta_i) = \{-\delta_i \le u \le +\delta_i\}.
\end{equation}
For each $i$, pick a first nongeneric point $X_i = (x_i, t_i)$ of $\cB^+(\Sigma_i)$ (Proposition~\ref{prop:Tgen}(d)). By uniform short-time smooth existence for the $C^\infty$-converging sequence $\Sigma_i \to \Sigma$, there exists $\delta_{\sm} > 0$ such that $t_i \ge 2\delta_{\sm}$ for all large $i$; by Lemma~\ref{lem:barriers}(2), $x_i$ stays in a fixed compact ball of $(N^3, g)$. Passing to a subsequence, $t_i \to t_* \in [2\delta_{\sm}, T]$ and $X_i \to X_* = (x_*, t_*)$, while $\cB^+(\Sigma_i)$ converges weakly on $[0, t_*)$ (slice-wise at every $t \in [0, t_*)$) to a unit-regular integral Brakke flow $\cB_\infty = (\mu^\infty_t)_{t \in [0, t_*)}$ with $\mu^\infty_0 = \cH^2_g \llcorner \Sigma$ (Lemma~\ref{lem:brakke-compact}(a)). By~\eqref{eq:open-sandwich} and continuity of $u$, $\supp(\cB_\infty)_{[0, t_*)} \subset \{u = 0\} = \cM(\Sigma)_{[0, t_*)}$; by Proposition~\ref{prop:Tgen}(e) and Theorem~\ref{thm:compactness}(b) (Case~2) applied on $[0, t_* - \delta)$ for each $\delta \downarrow 0$, $\cB_\infty$ has multiplicity~$1$ at a.e.\ $t \in (0, t_*)$, so $\mu^\infty_t \le \cH^2_g \llcorner \cM(\Sigma)_t = \mu^{\cB(\Sigma)}_t$ for a.e.\ $t \in (0, t_*)$.

On the one hand, for every $i$, by Proposition~\ref{prop:Tgen}(d)--(e) and Theorem~\ref{thm:mult-one}(1), the tangent flow of $\cB^+(\Sigma_i)$ at $X_i$ is a multiplicity-one non-generic smooth shrinker, so by the universal entropy gap~\cite[Corollary~1.4]{CHH22},~\cite[Corollary~1.2]{BW17} (see also~\cite[Theorem~3.2]{CCMS24b}), $\Theta_g(\cB^+(\Sigma_i), X_i) \ge \Upsilon > \lambda_1$. On the other hand, since $t_* \le T < T_{\gen}(\Sigma)$, every backward tangent flow of $\cB(\Sigma)$ at $X_* = (x_*, t_*)$ is a multiplicity-one plane, sphere, or cylinder (or empty if $X_* \notin \cM(\Sigma)$), so $\Theta_g(\cB(\Sigma), X_*) \le \lambda_1 < \Upsilon$. Picking any fixed time $s_* \in (t_* - \min\{t_*/2, r_0^2/4\}, t_*)$ with $\mu^\infty_{s_*} \le \mu^{\cB(\Sigma)}_{s_*}$ (full measure in that interval), curved monotonicity (Lemma~\ref{lem:cyclic-brakke}) at $\tau_i := t_i - s_* \to t_* - s_* =: \tau_* > 0$ (using uniform kernel convergence on $\overline{B}_g(x_*, \frac{3}{2} r_0)$, weak convergence $\mu^{\cB^+(\Sigma_i)}_{s_*} \rightharpoonup \mu^\infty_{s_*}$, and $\cH^2_g(\Sigma_i) \to \cH^2_g(\Sigma)$) gives
\[
  \Upsilon
  \le \limsup_{i \to \infty} \Theta_g(\cB^+(\Sigma_i), X_i)
  \le \limsup_{i \to \infty} \Thhat^{\cB^+(\Sigma_i)}_{X_i}(t_i - s_*)
  = \Thhat^{\cB_\infty}_{X_*}(t_* - s_*)
  \le \Thhat^{\cB(\Sigma)}_{X_*}(t_* - s_*).
\]
Sending $s_* \uparrow t_*$ yields $\Upsilon \le \Theta_g(\cB(\Sigma), X_*) \le \lambda_1 < \Upsilon$, a contradiction. Thus $\mathcal{G}_T$ is open and dense in $\mathcal{S}_{\mathrm{sep}}(N^3)$ for every $T \in (0, \infty)$, and $\mathcal{G}_\infty = \bigcap_{k=1}^\infty \mathcal{G}_k$ is a dense $G_\delta$ subset of $\mathcal{S}_{\mathrm{sep}}(N^3)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fat-disc} (Bounded almost-regularity of $\cM^\pm$ and $T_{\mathrm{fat}} = T_{\mathrm{disc}}$)}

\begin{proof}[Proof of Theorem~\ref{thm:fat-disc}]
Fix $\Sigma = \partial K^+ \in \mathcal{S}_{\mathrm{sep}}(N^3)$, embed $\Sigma$ in its normal foliation $\{\Sigma_s\}_{s \in [-\varepsilon_0, \varepsilon_0]}$, and let $u \in C^0(N^3 \times [0, \infty))$ be the common viscosity level-set solution of~\eqref{eq:foliation-u}. By Theorem~\ref{thm:generic}(1), choose strictly monotone sequences $s_i \downarrow 0$ and $s'_i \uparrow 0$ in $[-\varepsilon_0, \varepsilon_0] \setminus E_\infty$ so that $T_{\gen}(\Sigma_{s_i}) = T_{\gen}(\Sigma_{s'_i}) = \infty$ for every $i \ge 1$. Write $\cM^+_i := \cM(\Sigma_{s_i}) = \{u = -s_i\}$ and $\cM^-_i := \cM(\Sigma_{s'_i}) = \{u = -s'_i\}$.

\smallskip
\noindent\textup{(1)} For each $i$, $\cM^+_i$ is bounded almost-regular on every finite $[0, k)$ ($k \in \bN$) with $\genus(\cM^+_{i, t}) \le \genus(\Sigma)$ at every regular time $t \ge 0$, and $\Sigma_{s_i} \to \Sigma$ smoothly. Applying Theorem~\ref{thm:compactness}(b) (Case~2) on $[0, k)$ and taking a diagonal subsequence over $k \in \bN$, the associated unit-regular Brakke flows $\cB(\Sigma_{s_i})$ converge weakly on $N^3 \times [0, \infty)$ to the unit-regular Brakke flow $\cB_\infty$ of a flow $\cM_\infty \subset N^3 \times [0, \infty)$ starting from $\Sigma$ whose restriction $\cM_{\infty, [0, T)}$ is bounded almost-regular on every finite $[0, T)$ with $\genus(\cM_{\infty, t}) \le \genus(\Sigma)$ at every regular time $t \ge 0$, and with local smooth multiplicity-one convergence $\cM^+_{i, t} \to \cM_{\infty, t}$ at every regular time $t \ge 0$ of $\cM_\infty$. We verify $\cM_\infty = \cM^+ = \partial \{u \ge 0\}$:
\begin{itemize}
  \item \emph{($\cM^+ \subset \cM_\infty$)} Let $(x, t) \in \cM^+ = \partial\{u \ge 0\}$. If $t = 0$, then $(x, 0) \in \Sigma = \cM_{\infty, 0}$. If $t > 0$, then for every $\varepsilon \in (0, \min\{r_0, t/2\})$ there exists $(x', t') \in B_g(x, \varepsilon) \times (t - \varepsilon, t + \varepsilon)$ with $u(x', t') < 0$. For all large $i$, $u(x', t') < -s_i < 0 \le u(x, t)$. Joining $(x, t)$ to $(x', t')$ by a continuous path inside $B_g(x, \varepsilon) \times (t - \varepsilon, t + \varepsilon)$ and applying the intermediate value theorem to $u$ yields a point $(y_i, \tau_i) \in \{u = -s_i\} = \cM^+_i$ inside $B_g(x, \varepsilon) \times (t - \varepsilon, t + \varepsilon)$. Passing to a convergent subsequence $(y_i, \tau_i) \to (y_*, \tau_*) \in \overline{B}_g(x, \varepsilon) \times [t - \varepsilon, t + \varepsilon]$, curved clearing-out / upper semicontinuity of Brakke support (Lemma~\ref{lem:brakke-compact}(b)) gives $(y_*, \tau_*) \in \supp(\cB_\infty) = \cM_\infty$. Letting $\varepsilon \downarrow 0$ and using closedness of $\cM_\infty$ gives $(x, t) \in \cM_\infty$.
  \item \emph{($\cM_\infty \subset \cM^+$)} Since $\cM^+_i = \{u = -s_i\}$ and $s_i \downarrow 0$, continuity of $u$ gives $\cM_\infty \subset \{u = 0\} \subset \{u \ge 0\} = \cK^+$. Let $(x, t) \in \cM_\infty$. If $t = 0$, then $(x, 0) \in \Sigma = \partial K^+ \subset \cM^+$. If $t > 0$, for any $\varepsilon \in (0, \min\{r_0, \sqrt{t}\})$ pick a regular time $t' \in (t - \varepsilon^2/20, t)$ of $\cM_\infty$ (full measure). Since $4.1(t - t') < 0.205\varepsilon^2 < (\varepsilon/2)^2$, the empty-ball barrier (Lemma~\ref{lem:barriers}(1)) applied to the weak set flow $\cM_\infty$ yields $\cM_{\infty, t'} \cap \overline{B}_g(x, \varepsilon/2) \neq \emptyset$. Since $\overline{B}_g(x, \varepsilon/2) \subset B_g(x, \varepsilon)$ and $\cM^+_{i, t'} \to \cM_{\infty, t'}$ smoothly, for all large $i$ there exists $z_i \in \cM^+_{i, t'} \cap B_g(x, \varepsilon)$, which obeys $u(z_i, t') = -s_i < 0$, so $(z_i, t') \notin \{u \ge 0\} = \cK^+$. Letting $\varepsilon \downarrow 0$ shows $(x, t) \notin \Int(\cK^+)$, whence $(x, t) \in \partial \cK^+ = \cM^+$.
\end{itemize}
Thus $\cM^+ = \cM_\infty$ is bounded almost-regular on every finite $[0, T)$ with $\genus(\cM^+_t) \le \genus(\Sigma)$ at every regular time $t \ge 0$. Repeating the identical argument with $s'_i \uparrow 0$ (where $u = -s'_i > 0$ on $\cM^-_i$ and $\cM^- = \partial\{u \le 0\}$) proves the exact same statement for $\cM^-$. In particular, Theorems~\ref{thm:main-log}--\ref{thm:uniqueness} apply unconditionally to $\cM^+_{[0, T)}$ and $\cM^-_{[0, T)}$ for every finite $T < \infty$.

\smallskip
\noindent\textup{(2)} Observe first the elementary local sign-change property along each generic approximating flow $\cM^+_i$ (and symmetrically $\cM^-_i$): at any regular point $(z, t)$ of $\cM^+_i$, on a small two-sided parabolic ball $P_g(z, t, \delta)$ where $\cM^+_i$ is a smooth connected hypersurface dividing $P_g(z, t, \delta)$ into two connected open halves $U_1, U_2$, the continuous function $u + s_i$ vanishes solely on $\cM^+_i$ and hence has a constant strict sign ($> 0$ or $< 0$) on each of $U_1$ and $U_2$; moreover, the signs on $U_1$ and $U_2$ must be \emph{opposite}, because $\cM^+_i = \partial\{u \ge -s_i\} = \partial\{u \le -s_i\}$ (Proposition~\ref{prop:Tgen}(a) with $T_{\gen}(\Sigma_{s_i}) = \infty$) forces every neighborhood of $(z, t)$ to meet both $\{u > -s_i\}$ and $\{u < -s_i\}$.

Now let $t \in (0, \infty)$ be any common regular time of both $\cM^+$ and $\cM^-$ (full measure in $(0, \infty)$ by Assertion~\textup{(1)}). If $\cM_t = \cM^+_t = \cM^-_t$, then $\cM_t$ is a smooth compact embedded $2$-surface in $N^3$, so $\Int_{N^3}(\cM_t) = \emptyset$. Conversely, suppose $\Int_{N^3}(\cM_t) = \emptyset$. First we claim $\cM^+_t = \cM^-_t$. Suppose by contradiction there exists $x \in \cM^+_t \setminus \cM^-_t$. Because $\cM^+_t \subset \cM_t = \cK^+_t \cap \cK^-_t$ and the spatial boundary satisfies $\partial_{N^3}(\cK^-_t) \subset (\partial_{N^3 \times [0, \infty)} \cK^-)_t = \cM^-_t$, we have $x \in \cK^-_t \setminus \partial_{N^3}(\cK^-_t) = \Int_{N^3}(\cK^-_t)$. Pick $\varepsilon > 0$ small enough that $B_g(x, \varepsilon) \subset \Int_{N^3}(\cK^-_t)$ and $B_g(x, \varepsilon) \cap \cM^+_t$ is a smooth embedded $2$-disk separating $B_g(x, \varepsilon)$ into two open half-balls $B_1, B_2$. By Lemma~\ref{lem:brakke-compact}(b), $\cM^+_i \to \cM^+$ smoothly in spacetime on a two-sided parabolic neighborhood of $B_g(x, \varepsilon) \times \{t\}$, so $u(\cdot, t) + s_i$ takes opposite strict signs on the two components of $B_g(x, \varepsilon) \setminus \cM^+_{i, t}$ for all large $i$ (by the sign-change property above). Passing to a subsequence, one of the two open half-balls (say $B_1$) has the property that for every $y \in B_1$, $u(y, t) > -s_i$ for all sufficiently large $i$ (depending on $y$). Letting $i \to \infty$ gives $u(\cdot, t) \ge 0$ on $B_1$, so $B_1 \subset \cK^+_t \cap \Int_{N^3}(\cK^-_t) \subset \cM_t$, contradicting $\Int_{N^3}(\cM_t) = \emptyset$. Symmetrically $\cM^-_t \setminus \cM^+_t = \emptyset$, so $\cM^+_t = \cM^-_t$. Finally, if there existed $y \in \cM_t \setminus \cM^+_t$, then $y$ would have a small ball $B_g(y, \rho)$ disjoint from $\cM^+_t = \cM^-_t \supset \partial_{N^3}(\cK^+_t) \cup \partial_{N^3}(\cK^-_t)$; connectedness would force $B_g(y, \rho) \subset \cK^+_t \cap \cK^-_t = \cM_t$, again contradicting $\Int_{N^3}(\cM_t) = \emptyset$. Hence $\cM_t = \cM^+_t = \cM^-_t$.

Now let $I \subset [0, \infty)$ be any open interval (or half-open interval $[0, T)$) over which $\cM$ is non-fattening ($\Int_{N^3}(\cM_t) = \emptyset$ for all $t \in I$). Then $\cM_t = \cM^+_t = \cM^-_t$ at every common regular time $t \in I$ of $\cM^+$ and $\cM^-$ (full measure in $I$). For any $(x, t) \in \cM_I$: if $t = 0$, $(x, 0) \in \Sigma = \cM^\pm_0$; if $t > 0$, for any $\varepsilon \in (0, \min\{r_0, \sqrt{10(t - \inf I)}\})$ pick a common regular time $t' \in (t - \varepsilon^2/10, t) \subset I$ (full measure). Since $4.1(t - t') < 0.41\varepsilon^2 < (0.9\varepsilon)^2$ with $0.9\varepsilon < r_0$, the empty-ball barrier (Lemma~\ref{lem:barriers}(1)) applied to the weak set flow $\cM$ yields $\cM_{t'} \cap B_g(x, \varepsilon) \neq \emptyset$. Since $\cM_{t'} = \cM^\pm_{t'}$, letting $\varepsilon \downarrow 0$ and using closedness of $\cM^\pm$ gives $(x, t) \in \cM^\pm_I$. Thus $\cM_I \subset \cM^\pm_I \subset \cM_I$, so $\cM_I = \cM^+_I = \cM^-_I$. Applying this on $I = [0, T_{\mathrm{fat}})$ immediately gives $\cM^+_{[0, T_{\mathrm{fat}})} = \cM^-_{[0, T_{\mathrm{fat}})} = \cM_{[0, T_{\mathrm{fat}})}$, hence $T_{\mathrm{fat}} \le T_{\mathrm{disc}}$ (and $\cM_{[0, T')}$ is bounded almost-regular for every finite $T' \in (0, T_{\mathrm{fat}}]$).

It remains to prove the reverse inequality $T_{\mathrm{disc}} \le T_{\mathrm{fat}}$. Suppose by contradiction that $T_{\mathrm{fat}} < T_{\mathrm{disc}}$, so there exist $T \in (T_{\mathrm{fat}}, T_{\mathrm{disc}})$ (with $\cM^+_{[0, T)} = \cM^-_{[0, T)}$) and $t_0 \in (0, T)$ with $\Int_{N^3}(\cM_{t_0}) \neq \emptyset$. Choose a small closed geodesic ball $\overline{B}_g(x_0, \rho) \subset \Int_{N^3}(\cM_{t_0}) = \Int_{N^3}(\{u(\cdot, t_0) = 0\})$ with $\rho \in (0, r_0]$, and let $N_0$ be the connected component of $N^3$ containing $x_0$ (note $N_0 \cap \Sigma \neq \emptyset$, since on any connected component of $N^3$ disjoint from $\Sigma$ the initial function $u_0$ has constant strict sign---either $> \varepsilon_0$ inside $K^+$ or $< -\varepsilon_0$ outside $K^+$---and $u$ preserves that constant strict sign for all $t \ge 0$). Because both $\{u \le -\delta\}$ and $\{u \ge +\delta\}$ ($\delta > 0$) are closed weak set flows disjoint from $\overline{B}_g(x_0, \rho)$ at time $t_0$, the empty-ball barrier Lemma~\ref{lem:barriers}(1) (letting $\delta \downarrow 0$) yields
\begin{equation}\label{eq:fat-persist}
  B_g\big(x_0, \sqrt{\rho^2 - 4.1(t - t_0)}\big) \subset \{u(\cdot, t) = 0\} = \cM_t
  \qquad \forall\, t \in \big[t_0,\, t_0 + \tfrac{1}{6}\rho^2\big)
\end{equation}
(note $\sqrt{1 - 4.1/6}\,\rho > 0.56\,\rho > \rho/2$). Define the extinction time on $N_0$ by $t_{\mathrm{ext}} := \inf\{t \in [0, T) : \cM^+_t \cap N_0 = \emptyset\} \in (0, T]$ (with $\inf \emptyset := T$). We first verify that there exists $t'_0 \in (0, t_{\mathrm{ext}})$ with $\Int_{N_0}(\cM_{t'_0}) \neq \emptyset$. If $t_0 < t_{\mathrm{ext}}$, take $t'_0 := t_0$. Otherwise $t_{\mathrm{ext}} \le t_0 < T$; suppose by contradiction that $\Int_{N_0}(\cM_t) = \emptyset$ for all $t \in [0, t_{\mathrm{ext}})$. By weak-set-flow empty-ball avoidance (Lemma~\ref{lem:barriers}(1)) starting from times $t_k \downarrow t_{\mathrm{ext}}$ where $\cM^+_{t_k} \cap N_0 = \emptyset$, we have $\cM^+_t \cap N_0 = \cM^-_t \cap N_0 = \emptyset$ for all $t \in (t_{\mathrm{ext}}, T)$. Since the connected open region $N_0 \times (t_{\mathrm{ext}}, T)$ is disjoint from $\cM^+ = \cM^- \supset \partial \cK^+ \cup \partial \cK^-$ and meets $\{u = 0\} = \cK^+ \cap \cK^-$ along~\eqref{eq:fat-persist}, connectedness and continuity of $u$ force $u \equiv 0$ identically on $N_0 \times [t_{\mathrm{ext}}, T)$. In particular $N_0 = \cM_{t_{\mathrm{ext}}} \cap N_0 \subset \cK^+_{t_{\mathrm{ext}}}$ is compact (Lemma~\ref{lem:barriers}(2)), with $0 < \Vol_g(N_0) < \infty$. At every common regular time $t' \in (0, t_{\mathrm{ext}})$ of $\cM^+ = \cM^-$, the empty-interior characterization proved above yields $\cM_{t'} \cap N_0 = \cM^+_{t'} \cap N_0 = \cM^-_{t'} \cap N_0$ (a smooth $2$-surface of $3$-dimensional volume zero), so $\Vol_g(\{u(\cdot, t') > 0\} \cap N_0) + \Vol_g(\{u(\cdot, t') < 0\} \cap N_0) = \Vol_g(N_0)$. Choose a common regular time $t' \in (0, t_{\mathrm{ext}})$ sufficiently close to $t_{\mathrm{ext}}$ that $\sqrt{t_{\mathrm{ext}} - t'}\,\mu^+_{t'}(N_0) < \frac{1}{4}\Vol_g(N_0)$, and set $h := t_{\mathrm{ext}} - t' > 0$. For each large $i$, $D_i := \{u(\cdot, t') \ge -s'_i\} \cap N_0$ ($s'_i \uparrow 0$, so $-s'_i > 0$) is a smooth compact proper domain in closed $N_0$ (if $D_i = \emptyset$, $\Vol_g(D_i) = 0$ holds trivially; otherwise $\partial D_i = \cM^-_{i, t'} \cap N_0$). Applying the $\varepsilon \downarrow 0$ BV-set elliptic regularization of Lemma~\ref{lem:cyclic-brakke} directly on the closed manifold $N_0$ starting from $D_i$ with time origin reset to $t'$ (so elapsed time $s = t - t' = h$ corresponds to $t = t_{\mathrm{ext}}$) yields a unit-regular Brakke flow $\cB_{D_i}$ and open enhanced-motion region $E_{D_i}$ on $N_0 \times [0, \infty)$ obeying $E_{D_i, h} \cup \supp(\cB_{D_i})_h \subset \cK_{N_0}(D_i)_h = \{u(\cdot, t_{\mathrm{ext}}) \ge -s'_i\} \cap N_0 = \emptyset$ (by Lemma~\ref{lem:cyclic-brakke}(i) and~(iv)). Hence the compact slice $K := N_0 \times \{h\}$ lies strictly inside $((N_0 \times (0, \infty)) \setminus \supp(\cB_{D_i})) \setminus E_{D_i}$. By the locally uniform convergence of $\mathbf{1}_{E^\varepsilon}$ on $K \times [1, 2]$ proved in Lemma~\ref{lem:cyclic-brakke}, for all sufficiently small $\varepsilon > 0$ along the convergent subsequence we have $\Gamma^\varepsilon_h \cap (N_0 \times [1, 2]) = \emptyset$ and $\mathbf{1}_{E^\varepsilon_h} \equiv 0$ identically on $N_0 \times [1, 2]$; equivalently (for our canonical open representative $F^\varepsilon$), $F^\varepsilon$ is empty on the entire open height slab $N_0 \times (h/\varepsilon + 1,\, h/\varepsilon + 2)$. Picking any good BV-slicing height $z_\varepsilon \in (h/\varepsilon + 1,\, h/\varepsilon + 2)$ (a full-measure set of heights in that interval, with $t_{\mathrm{slice}} := \varepsilon z_\varepsilon \in (h + \varepsilon,\, h + 2\varepsilon)$ and $F^\varepsilon_{z_\varepsilon} = \emptyset$ identically on $N_0$), the a.e.-height BV $L^1$-slicing bound of Lemma~\ref{lem:cyclic-brakke} gives $\Vol_g(D_i) = \|\mathbf{1}_{F^\varepsilon_{z_\varepsilon}} - \mathbf{1}_{D_i}\|_{L^1(N_0)} \le (\varepsilon + \sqrt{h + 2\varepsilon + \varepsilon^2})\,\cH^2_g(\partial D_i)$, and letting $\varepsilon \downarrow 0$ yields $\Vol_g(D_i) \le \sqrt{t_{\mathrm{ext}} - t'}\,\cH^2_g(\cM^-_{i, t'} \cap N_0)$. Sending $i \to \infty$ (as $D_i \nearrow \{u(\cdot, t') > 0\} \cap N_0$ and $\cM^-_{i, t'} \to \cM^-_{t'} = \cM^+_{t'}$ smoothly) yields $\Vol_g(\{u(\cdot, t') > 0\} \cap N_0) \le \sqrt{t_{\mathrm{ext}} - t'}\,\mu^+_{t'}(N_0) < \frac{1}{4}\Vol_g(N_0)$. Symmetrically, applying the identical argument to $D'_i := \{u(\cdot, t') \le -s_i\} \cap N_0$ ($s_i \downarrow 0$, so $-s_i < 0$) yields $\Vol_g(\{u(\cdot, t') < 0\} \cap N_0) \le \sqrt{t_{\mathrm{ext}} - t'}\,\mu^+_{t'}(N_0) < \frac{1}{4}\Vol_g(N_0)$. Summing gives $\Vol_g(N_0) < \frac{1}{2}\Vol_g(N_0)$, a contradiction.

Replacing $(t_0, x_0, \rho)$ by such a point with $t_0 < t_{\mathrm{ext}}$, pick a common regular time $t_1 \in (t_0, \min\{t_{\mathrm{ext}}, t_0 + \frac{1}{6}\rho^2\})$ of $\cM^+ = \cM^-$. Because $t_1$ is strictly interior to $(t_0, t_0 + \frac{1}{6}\rho^2)$, \eqref{eq:fat-persist} gives $B_g(x_0, \rho/2) \times (t_1 - \eta, t_1 + \eta) \subset \{u = 0\} \subset \cK^+$ for a small $\eta > 0$, whence $B_g(x_0, \rho/2) \cap \cM^+_{t_1} = \emptyset$. Let $W$ be the connected component of $N_0 \setminus \cM^+_{t_1}$ containing $B_g(x_0, \rho/2)$. Because $W$ is disjoint from $\cM^+_{t_1} = \cM^-_{t_1} \supset \partial_{N^3}(\cK^+_{t_1}) \cup \partial_{N^3}(\cK^-_{t_1})$ and meets $\cM_{t_1} = \cK^+_{t_1} \cap \cK^-_{t_1}$, connectedness forces $W \subset \cM_{t_1} = \{u(\cdot, t_1) = 0\}$. Since $t_1 < t_{\mathrm{ext}}$ implies $\cM^+_{t_1} \cap N_0 \neq \emptyset$, $W \subsetneq N_0$ is a proper nonempty open subset of the connected manifold $N_0$, so $\partial_{N^3} W \neq \emptyset$ is a nonempty subset of $\cM^+_{t_1} = \cM^-_{t_1}$. Pick $p \in \partial_{N^3} W \subset \cM^+_{t_1} = \cM^-_{t_1}$, and choose a small two-sided parabolic ball $P_g(p, t_1, \delta) \subset N^3 \times (0, T)$ in which $\cM^+ = \cM^-$ is a smooth connected hypersurface dividing $P_g(p, t_1, \delta)$ into two connected open halves $U_1, U_2$, with $U_1$ meeting $W \times \{t_1\}$. By Theorem~\ref{thm:compactness}(b) (Case~2) and smooth multiplicity-one convergence on the regular neighborhood $P_g(p, t_1, \delta)$, both $\cM^+_i$ ($s_i \downarrow 0$) and $\cM^-_i$ ($s'_i \uparrow 0$) converge smoothly to $\cM^+ = \cM^-$ on $P_g(p, t_1, \delta)$, dividing $P_g(p, t_1, \delta)$ into corresponding open halves $U_{1, i}^+, U_{2, i}^+$ and $U_{1, i}^-, U_{2, i}^-$ converging to $U_1, U_2$. Because $u(\cdot, t_1) \equiv 0$ on the nonempty open slice $U_1 \cap (W \times \{t_1\})$, for all large $i$ we have $u > -s_i$ on $U_{1, i}^+$ and $u < -s'_i$ on $U_{1, i}^-$; by the opposite-sign property across $\cM^+_i$ and $\cM^-_i$, it follows that $u < -s_i$ on $U_{2, i}^+$ and $u > -s'_i$ on $U_{2, i}^-$. Sending $i \to \infty$ gives $u \ge 0$ and $u \le 0$ on $U_1$, and likewise $u \le 0$ and $u \ge 0$ on $U_2$. Thus $u \equiv 0$ identically on all of $P_g(p, t_1, \delta)$, so $P_g(p, t_1, \delta) \subset \{u \ge 0\} = \cK^+$---contradicting $(p, t_1) \in \cM^+ = \partial \cK^+$. Hence $T_{\mathrm{fat}} = T_{\mathrm{disc}}$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}